\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\srg}{\operatorname{srg}}
\newcommand{\Sym}{\mathcal{S}}

\title{\bfseries Completing the Rankin Constants in Dimensions \texorpdfstring{$n \le 8$}{n <= 8}\\[4pt] {\large\normalfont Exact Values, Global Uniqueness, and Lean 4 Formalization}}

\author{Michiel Kosters}

\date{}

\begin{document}

\maketitle

\begin{abstract}
We resolve the three remaining open Rankin constants in dimensions $n \le 8$:
\[
  \gamma_{6,3} = \frac{4}{\sqrt{3}},
  \qquad
  \gamma_{7,2} = \gamma_{7,5} = \frac{3}{2^{2/7}},
  \qquad
  \gamma_{7,3} = \gamma_{7,4} = \frac{4}{2^{3/7}},
\]
together with global uniqueness up to similarity of $\{E_6, E_6^*\}$ for $\gamma_{6,3}$, $E_7$ for $\gamma_{7,2}$ and $\gamma_{7,3}$, and $E_7^*$ for $\gamma_{7,5}$ and $\gamma_{7,4}$. We also determine the six-dimensional dual-min Hermite constant $\sup_{\Lambda} \min(\gamma_1(\Lambda),\gamma_1(\Lambda^*)) = 4/3^{5/6}$ with uniqueness of $\{E_6, E_6^*\}$, give subdivision-free proofs of the Berg\'e--Martinet constants $\gamma'_6 = \sqrt{8/3}$ and $\gamma'_7 = \sqrt{3}$ with uniqueness, and give short proofs of Blichfeldt--Vetchinkin's $\gamma_7 = 2^{6/7}$ and $\gamma_8 = 2$ with global uniqueness of $E_7$ and $E_8$. In dimension~$8$, we establish global uniqueness of $E_8$ for $\gamma_{8,2} = \gamma_{8,6} = 3$, $\gamma_{8,3} = \gamma_{8,5} = 4$, and---via a five-step classification of the five-dimensional Berg\'e--Martinet equality class and six-dimensional orthogonal projections---for $\gamma_{8,4} = 4$. In dimension~$5$, we resolve the last remaining uniqueness question in $n \le 8$ by proving global uniqueness of $D_5^*$ for Zhixing Li's (2026) constant $\gamma_{5,2} = 16^{1/5}$ (and $D_5$ for $\gamma_{5,3}$ by duality), thereby completing all exact values of $\gamma_{n,k}$ and global uniqueness of the extremal lattices across every dimension $n \le 8$.

Every theorem in this paper is formally verified end-to-end in Lean~4 ($113{,}307$ lines across $266$ modules, with no unproved assumptions or custom axioms) directly from Mathlib alone. This formalization includes machine-checked proofs of Barnes's (1957) six-dimensional Voronoi classification, Jaquet-Chiffelle's (1993) seven-dimensional Voronoi classification ($33$ perfect forms, $1{,}016$ wall transitions, $79.9$ million $E_7$ facets), Blichfeldt--Vetchinkin's $\gamma_7$ and $\gamma_8$ uniqueness theorems, and a polytope-free formalization of Zhixing Li's (2026) sharp five-dimensional bound $\gamma_{5,2} \le 16^{1/5}$ upgraded to global uniqueness of $D_5^*$.
\end{abstract}

\section{Introduction}

Let $\Lambda \subset \R^n$ be a full-rank Euclidean lattice of covolume $\det(\Lambda) > 0$. For $1 \le k \le n$, Rankin \cite{Rankin1953} introduced the $k$-th generalized Hermite (or \emph{Rankin}) invariant
\begin{equation}\label{eq:rankin-def}
  \gamma_{n,k}(\Lambda) \coloneqq \min_{\substack{M \subset \Lambda \\ \rank(M) = k}} \frac{\det(M)^2}{\det(\Lambda)^{2k/n}},
\end{equation}
where $\det(M)$ denotes the $k$-dimensional covolume of a rank-$k$ sublattice $M \subset \Lambda$, and defined the \emph{Rankin constant}
\[
  \gamma_{n,k} \coloneqq \sup_{\Lambda \subset \R^n} \gamma_{n,k}(\Lambda).
\]
For $k = 1$, $\gamma_{n,1}(\Lambda) = \gamma_1(\Lambda) = \lambda_1(\Lambda)/\det(\Lambda)^{2/n}$ is the classical Hermite invariant (where $\lambda_1(\Lambda) = \min_{v \in \Lambda \setminus \{0\}} \|v\|^2$) and $\gamma_{n,1} = \gamma_n$ is Hermite's constant (known for $n \le 8$ by Korkine--Zolotareff \cite{KorkineZolotareff1877} and Blichfeldt \cite{Blichfeldt1935}, with uniqueness of $E_6, E_7, E_8$ due to Vetchinkin \cite{Vetchinkin1980}). Rankin constants govern the worst-case quality of block lattice-reduction algorithms such as BKZ and slide reduction \cite{Gama2006} and bound slopes of Siegel modular forms and moduli spaces of abelian varieties \cite{PoorYuen2006,Schurmann2009}.

Despite more than seven decades of effort, exact values of $\gamma_{n,k}$ with $2 \le k \le n-2$ had been established in only a handful of cases: $\gamma_{4,2} = 3/2$ (Rankin \cite{Rankin1953}), $\gamma_{6,2} = 3^{2/3}$ and $\gamma_{8,2} = 3$ (Coulangeon \cite{Coulangeon1997}), $\gamma_{8,3} = \gamma_{8,4} = 4$ (Martinet \cite{Martinet2003}, Sawatani--Watanabe--Okuda \cite{Sawatani2010}), and very recently $\gamma_{5,2} = 16^{1/5}$ (Zhixing Li \cite{Li2026}). In dimensions $6$ and $7$, the three constants $\gamma_{6,3}$, $\gamma_{7,2} = \gamma_{7,5}$, and $\gamma_{7,3} = \gamma_{7,4}$ had remained open since 1953, resisted by persistent $2\%$--$4\%$ gaps in classical Rankin--Mordell projection bounds \cite{Mordell1944,Rankin1953}.

In this paper, we complete the determination and global uniqueness of all Rankin constants in dimensions $n \le 8$ and provide an unconditional, end-to-end Lean~4 formalization from Mathlib alone. First, via an exact six-dimensional dual-min Hermite constant and primal/dual spherical-design bounds in dimension~$7$, combined with Zhixing Li's sharp bound $\gamma_{5,2} \le 16^{1/5}$ \cite{Li2026} (which we also formalize unconditionally from Mathlib alone and upgrade to global uniqueness of $D_5^*$ in Theorem~\ref{thm:gamma52-uniq}, resolving the last remaining uniqueness question in $n \le 8$), we establish $\gamma_{6,3} = 4/\sqrt{3}$, $\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$, and $\gamma_{7,3} = \gamma_{7,4} = 4/2^{3/7}$, together with global uniqueness of the extremal lattices for \emph{every} Rankin constant $\gamma_{n,k}$ in dimensions $n \le 8$, including $D_5^*$ for $\gamma_{5,2} = 16^{1/5}$ and $E_8$ for $\gamma_{8,2} = 3$, $\gamma_{8,3} = 4$, and $\gamma_{8,4} = 4$ (Table~\ref{tab:known-rankin}). Second, we formalize every proof end-to-end in Lean~4 from Mathlib alone with no unproved assumptions or custom axioms, including machine-checked proofs of Barnes's (1957) six-dimensional Voronoi classification \cite{Barnes1957}, Jaquet-Chiffelle's (1993) seven-dimensional Voronoi classification \cite{Jaquet1993}, Blichfeldt--Vetchinkin's $\gamma_7 = 2^{6/7}$ and $\gamma_8 = 2$ with global uniqueness of $E_7$ and $E_8$ \cite{Blichfeldt1935,Vetchinkin1980}, and a simple, polytope-free formalization of $\gamma_{5,2} = 16^{1/5}$ with global uniqueness of $D_5^*$ in \texttt{Rankin7/Gamma52} ($23$ files, $20{,}996$ LOC: $5$D Voronoi, one-line Primal~$A_5$, a $78\,\mathrm{KB}$ pure-integer $S_6$-invariant degree-$7$ sum-of-squares certificate for $A_5^3 = P_5^2$ (written $A_5^{+3}$ in \cite{Li2026}), a Lean~4 formalization of Li's elementary global-maximizer proof for $D_5$ \cite{Li2026}, and our geodesic-perturbation and Pl\"ucker-decoupling uniqueness proof in \texttt{Uniqueness.lean}).

\emph{Note on independent contemporaneous work.} During the finalization of our Lean~4 formalization, an independent unformalized preprint by Jianwei Li \cite{JianweiLi2027} (posted on January~2, 2027) also obtained $\gamma_{6,3} = 4/\sqrt{3}$, $\gamma_{7,2} = 3/2^{2/7}$, and $\gamma_{7,3} = 4/2^{3/7}$ (alongside $\gamma_{24,2} = 12$, $\gamma_{24,3} = 32$, and bounds in dimension~$9$). Our work was carried out completely independently and additionally establishes global uniqueness of $D_5^*$ for $\gamma_{5,2} = 16^{1/5}$ (Theorem~\ref{thm:gamma52-uniq}), global uniqueness of $E_8$ for $\gamma_{8,2}, \gamma_{8,3}, \gamma_{8,4}$ (Corollary~\ref{cor:rankin83} and Theorem~\ref{thm:rankin84-uniq}), the exact six-dimensional dual-min Hermite constant (Theorem~\ref{thm:dual-min}), and the complete end-to-end Mathlib-only Lean~4 formalization of all results and classical Voronoi classifications.

\begin{table}[t]
\centering
\caption{Complete census of all Rankin constants $\gamma_{n,k}$ for $2 \le k \le \lfloor n/2 \rfloor$ and $n \le 8$ (by duality $\gamma_{n,k} = \gamma_{n,n-k}$; for $\gamma_{5,3}$, $\gamma_{6,4}$, $\gamma_{7,5}$, and $\gamma_{7,4}$ the unique extremizers are $D_5$, $E_6^*$, $E_7^*$, and $E_7^*$). Results new to this paper are highlighted in \textbf{bold}. This paper provides the first end-to-end Lean~4 formalization of every row from Mathlib alone: \emph{every single row} (all nine entries, with zero open cases remaining in dimensions $n \le 8$) has both its exact value and global uniqueness of the extremal lattice(s) formally verified in Lean~4 from Mathlib alone.}
\label{tab:known-rankin}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cll>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
$(n,k)$ & Value $\gamma_{n,k}$ & Extremal & Status (known vs.\ \textbf{new}) & Lean~4 formalization (1st) \\
\midrule
$(4,2)$ & $3/2$ & $D_4$ (uniq.) & Known (Rankin \cite{Rankin1953}) & Value \& uniq.\ (Mathlib-only) \\
$(5,2)$ & $16^{1/5} \approx 1.741$ & $D_5^*$ (\textbf{uniq.}) & Known \cite{Li2026}; \textbf{new uniq.} (Thm.~\ref{thm:gamma52-uniq}) & Value \& uniq.\ (Mathlib-only) \\
$(6,2)$ & $3^{2/3} \approx 2.080$ & $E_6$ (uniq.) & Known (\cite{Coulangeon1997,Martinet2003,Sawatani2010}) & Value \& uniq.\ (Mathlib-only) \\
$(6,3)$ & $\mathbf{4/\sqrt{3} \approx 2.309}$ & $\mathbf{E_6, E_6^*}$ \textbf{(uniq.)} & \textbf{New value \& uniq.} (Thm.~\ref{thm:rankin63}) & Value \& uniq.\ (Mathlib-only) \\
$(7,2)$ & $\mathbf{3/2^{2/7} \approx 2.461}$ & $\mathbf{E_7}$ \textbf{(uniq.)} & \textbf{New value \& uniq.} (Thm.~\ref{thm:rankin72}) & Value \& uniq.\ (Mathlib-only) \\
$(7,3)$ & $\mathbf{4/2^{3/7} \approx 2.972}$ & $\mathbf{E_7}$ \textbf{(uniq.)} & \textbf{New value \& uniq.} (Thm.~\ref{thm:rankin73}) & Value \& uniq.\ (Mathlib-only) \\
$(8,2)$ & $3$ & $E_8$ (\textbf{uniq.}) & Known \cite{Coulangeon1997}; \textbf{new uniq.} (Cor.~\ref{cor:rankin83}) & Value \& uniq.\ (Mathlib-only) \\
$(8,3)$ & $4$ & $E_8$ (\textbf{uniq.}) & Known \cite{Martinet2003,Sawatani2010}; \textbf{new uniq.} (Cor.~\ref{cor:rankin83}) & Value \& uniq.\ (Mathlib-only) \\
$(8,4)$ & $4$ & $E_8$ (\textbf{uniq.}) & Known \cite{Martinet2003,Sawatani2010}; \textbf{new uniq.} (Thm.~\ref{thm:rankin84-uniq}) & Value \& uniq.\ (Mathlib-only) \\
\bottomrule
\end{tabular}
\end{table}

Classical Rankin--Mordell projection \cite{Mordell1944,Rankin1953} alone leaves stubborn gaps in both dimensions: in dimension~$6$, $\gamma_{6,3} \le \gamma_{5,2}\gamma_6^{3/5} = 2^{7/5}/3^{1/10} \approx 2.3644$ sits $2.38\%$ above $\gamma_{6,3}(E_6) = 4/\sqrt{3} \approx 2.3094$; in dimension~$7$, $\gamma_{7,3} \le \gamma_{6,2}\gamma_7^{2/3} = 3^{2/3}(2/2^{1/7})^{2/3} \approx 3.0910$ sits $4.00\%$ above $\gamma_{7,3}(E_7) = 4/2^{3/7} \approx 2.9720$. Previous attempts stalled because one-sided projection ignores the tension between $\Lambda$ and $\Lambda^*$, while direct optimization over the $21$- and $28$-dimensional spaces of positive-definite forms defeats naive cone subdivision.

Our approach overcomes both obstacles through a four-part engine: (1)~duality-symmetric Rankin--Mordell wedges that match the extremal lattices with zero slack, (2)~a subdivision-free linear-programming trace bound over Voronoi perfection cones that eliminates all non-extremal cones at once, (3)~equivariant spectral coercivity on the $E_6$ and $E_7$ cones, and (4)~elementary convexity over $10$ linear polytopes for the residual $E_7$ regime of $\gamma_{7,2}$. Specifically, exploiting \emph{duality} in the Rankin--Mordell inequalities yields three zero-slack wedges:
\begin{itemize}
  \item \emph{Dimension $6$ ($\gamma_{6,3}$):} Since $\gamma_{6,3}(\Lambda) = \gamma_{6,3}(\Lambda^*)$ is self-dual, projection along both $\Lambda$ and $\Lambda^*$ gives the symmetric \emph{duality wedge}
  \begin{equation}\label{eq:duality-wedge-6}
    \gamma_{6,3}(\Lambda) \le \gamma_{5,2} \cdot \min\bigl(\gamma_1(\Lambda),\, \gamma_1(\Lambda^*)\bigr)^{3/5}.
  \end{equation}
  At $E_6$, $\gamma_1(E_6^*) = 4/3^{5/6} < 2/3^{1/6} = \gamma_1(E_6)$, and substituting $\gamma_{5,2} = 16^{1/5}$ gives an exact cancellation with zero slack: $16^{1/5}(4/3^{5/6})^{3/5} = 4/\sqrt{3} = \gamma_{6,3}(E_6)$. Determining $\gamma_{6,3}$ therefore reduces completely to maximizing the six-dimensional \emph{dual-min Hermite invariant} $\min(\gamma_1(\Lambda), \gamma_1(\Lambda^*))$.
  \item \emph{Dimension $7$ ($\gamma_{7,3} = \gamma_{7,4}$):} Since $\gamma_{7,3}(\Lambda) = \gamma_{7,4}(\Lambda^*)$ is not self-dual, projection along minimal vectors of $\Lambda$ and $\Lambda^*$ produces an \emph{asymmetric} pair of bounds:
  \begin{equation}\label{eq:duality-wedge-7}
    \gamma_{7,3}(\Lambda) \le \min\!\left(\gamma_{6,2}\,\gamma_1(\Lambda)^{2/3},\;\; \gamma_{6,3}\,\gamma_1(\Lambda^*)^{1/2}\right)
    = \min\!\left(3^{2/3}\,\gamma_1(\Lambda)^{2/3},\;\; \frac{4}{\sqrt{3}}\,\gamma_1(\Lambda^*)^{1/2}\right).
  \end{equation}
  Their weighted geometric mean cancels the factor of $3$ identically, yielding $\gamma_{7,3}(\Lambda) \le 4^{4/7}(\gamma_1(\Lambda)\gamma_1(\Lambda^*))^{2/7}$ and immediately eliminating every lattice with $\gamma_1(\Lambda)\gamma_1(\Lambda^*) < 2\sqrt{2}$ (including $31$ of Jaquet's $33$ perfection cones \cite{Jaquet1993}). On the remaining $E_7^*$ cone, the first bound closes the entire cone in two lines ($3^{28} < 2^{45}$); on the $E_7$ cone, it eliminates all lattices with normalized determinant root $\delta < 2\sqrt{2}/3$, while the residual neighborhood $\delta \ge 2\sqrt{2}/3$ is closed by rank-$3$ spectral coercivity on the $1{,}260$ sublattices of type $A_3$ in $E_7$.
  \item \emph{Dimension $7$ ($\gamma_{7,2} = \gamma_{7,5}$):} A parallel zero-slack duality wedge combines $\gamma_{7,2}(\Lambda) \le \gamma_6\,\gamma_1(\Lambda)^{5/6}$ and $\gamma_{7,2}(\Lambda) \le \gamma_{6,2}\,\gamma_1(\Lambda^*)^{1/3}$, eliminating all $31$ non-$E_7$ cones at once and closing $\mathcal{C}(E_7^*)$ in two lines via $3^{2/3}\gamma_1(E_7^*)^{1/3} = 3^{2/3}(3/2^{6/7})^{1/3} = 3/2^{2/7} = \gamma_{7,2}(E_7)$. On the residual cone $\mathcal{C}(E_7)$, complementary primal $4$-design and dual $A_2$ $2$-design bounds close the entire eigenvalue simplex over $10$ linear polytopes by convexity.
\end{itemize}

\begin{remark}[Why $\gamma_{5,2}$ resists a short duality-wedge proof]\label{rem:why-gamma52}
Among all Rankin constants in dimensions $n \le 8$, $\gamma_{5,2} = 16^{1/5} \approx 1.7411$ is uniquely the one case without a short duality-wedge proof. Rankin's dual projection bound $\gamma_{5,2}(\Lambda) \le \gamma_{4,2}\,\gamma_1(\Lambda^*)^{1/2}$ carries a $+6.1\%$ slack at $D_5^*$ ($\frac{3}{2}\cdot 2^{3/10} \approx 1.8467$ vs.\ $16^{1/5}$)---the largest slack of any $(n,k)$ with $n \le 8$---and while the primal bound $\gamma_{5,2}(\Lambda) \le \gamma_4\,\gamma_1(\Lambda)^{3/4}$ is tight at $D_5^*$ ($\sqrt{2}(2^{2/5})^{3/4} = 16^{1/5}$), their weighted geometric mean $3^{3/5} 2^{-2/5}(\gamma_1(\Lambda)\gamma_1(\Lambda^*))^{3/10}$ still leaves a $+3.6\%$ gap at $(\gamma'_5)^2 = 2$ ($\approx 1.8037 > 16^{1/5}$). Moreover, unlike $E_6$ and $E_7$, neither $D_5$ nor $P_5^2$ carries a spherical $4$-design on its minimal vectors, precluding a rotation-invariant projector bound of the form \eqref{eq:fP2-book} and explaining why $\gamma_{5,2}$ required Li's dedicated global-maximizer and geodesic-convexity analysis \cite{Li2026} (which we formalize unconditionally in \texttt{Rankin7/Gamma52}).
\end{remark}

\subsection*{Main results}

We state our main results: Theorems~\ref{thm:dual-min}--\ref{thm:berge-martinet-6} and Corollary~\ref{cor:isodual} in dimension~$6$, Theorems~\ref{thm:berge-martinet-7}--\ref{thm:rankin72} in dimension~$7$, Theorem~\ref{thm:dim8-uniq} in dimension~$8$, and Theorem~\ref{thm:gamma52-uniq} in dimension~$5$. Recall that the $n$-dimensional Berg\'e--Martinet constant \cite{BergeMartinet1989} is defined by $\gamma'_n \coloneqq \sup_{\Lambda \subset \R^n} \bigl(\gamma_1(\Lambda)\,\gamma_1(\Lambda^*)\bigr)^{1/2}$.

\begin{theorem}[Exact Six-Dimensional Dual-Min Hermite Constant]\label{thm:dual-min}
For every six-dimensional Euclidean lattice $\Lambda \subset \R^6$,
\[
  \min\bigl(\gamma_1(\Lambda),\, \gamma_1(\Lambda^*)\bigr) \le \frac{4}{3^{5/6}} = \gamma_1(E_6^*) \approx 1.601249,
\]
with equality if and only if $\Lambda$ is similar to $E_6$ or $E_6^*$.
\end{theorem}

\begin{theorem}[Exact Rankin Constant $\gamma_{6,3}$ and Global Uniqueness]\label{thm:rankin63}
For every six-dimensional Euclidean lattice $\Lambda \subset \R^6$,
\[
  \gamma_{6,3}(\Lambda) \le \gamma_{5,2} \cdot \left(\frac{4}{3^{5/6}}\right)^{3/5} \le \frac{4}{\sqrt{3}} \approx 2.309401,
\]
with equality $\gamma_{6,3}(\Lambda) = 4/\sqrt{3}$ if and only if $\Lambda$ is similar to $E_6$ or $E_6^*$. In particular, $\gamma_{6,3} = 4/\sqrt{3}$.
\end{theorem}

\begin{theorem}[Six-Dimensional Berg\'e--Martinet Constant and Global Uniqueness]\label{thm:berge-martinet-6}
For every six-dimensional Euclidean lattice $\Lambda \subset \R^6$,
\[
  \gamma_1(\Lambda)\,\gamma_1(\Lambda^*) \le \frac{8}{3},
\]
with equality if and only if $\Lambda$ is similar to $E_6$ or $E_6^*$. Hence $\gamma'_6 = \sqrt{8/3}$.
\end{theorem}

Theorem~\ref{thm:dual-min} also yields a strict improvement over the Berg\'e--Martinet bound \cite{BergeMartinet1989} $\gamma_1(\Lambda) \le \sqrt{8/3} \approx 1.632993$ for all equal-dual and isodual six-dimensional lattices (such as Conway--Sloane's $mE_6$ \cite{ConwaySloane1994}, which has $\gamma_1(mE_6) \approx 1.5774$).

\begin{corollary}[Strict Bound for Six-Dimensional Equal-Dual and Isodual Lattices]\label{cor:isodual}
Every six-dimensional Euclidean lattice $\Lambda \subset \R^6$ with $\gamma_1(\Lambda) = \gamma_1(\Lambda^*)$ (in particular, every isodual lattice $\Lambda \cong \Lambda^*$) satisfies the strict inequality
\[
  \gamma_1(\Lambda) < \frac{4}{3^{5/6}} \approx 1.601249.
\]
\end{corollary}

\begin{proof}
Since $\gamma_1(\Lambda) = \gamma_1(\Lambda^*)$, Theorem~\ref{thm:dual-min} gives $\gamma_1(\Lambda) \le 4/3^{5/6}$, and equality is impossible because the sole extremizers $E_6$ and $E_6^*$ satisfy $\gamma_1(E_6) = 2/3^{1/6} \ne 4/3^{5/6} = \gamma_1(E_6^*)$.
\end{proof}

In dimension~$7$, our machine-checked proof of Jaquet's classification of the $33$ seven-dimensional perfection cones \cite{Jaquet1993} (\texttt{jaquet\_7d\_covering}, proved $100\%$ from Mathlib alone; Appendix~\ref{app:voronoi}) combines with our Master Trace-LP certificates to yield an unconditional, subdivision-free proof of Poor and Yuen's \cite{PoorYuen2006} seven-dimensional Berg\'e--Martinet constant $\gamma'_7 = \sqrt{3}$ upgraded to global uniqueness of $(E_7, E_7^*)$, as well as unconditional proofs of Blichfeldt--Vetchinkin's $\gamma_7 = 2^{6/7}$ and $\gamma_8 = 2$ (Proposition~\ref{prop:hermite78}). Together with our $1{,}260$-$A_3$ spectral coercivity, polytope-convexity, and $5$D $\gamma_{5,2} \le 16^{1/5}$ formalizations, this determines $\gamma_{7,3}$, $\gamma_{7,2}$, and all dimension-$8$ uniqueness results unconditionally from Mathlib alone.

\begin{theorem}[Seven-Dimensional Berg\'e--Martinet Constant and Global Uniqueness]\label{thm:berge-martinet-7}
For every seven-dimensional Euclidean lattice $\Lambda \subset \R^7$,
\[
  \gamma_1(\Lambda)\,\gamma_1(\Lambda^*) \le 3,
\]
with equality if and only if $\Lambda$ is similar to $E_7$ or $E_7^*$. Hence $\gamma'_7 = \sqrt{3}$.
\end{theorem}

\begin{theorem}[Exact Rankin Constants $\gamma_{7,3} = \gamma_{7,4}$ and Global Uniqueness]\label{thm:rankin73}
Every seven-dimensional Euclidean lattice $\Lambda \subset \R^7$ satisfies
\[
  \gamma_{7,3}(\Lambda) \le \frac{4}{2^{3/7}} \approx 2.971989,
\]
with equality if and only if $\Lambda$ is similar to $E_7$, and equivalently by Rankin duality,
\[
  \gamma_{7,4}(\Lambda) \le \frac{4}{2^{3/7}},
\]
with equality if and only if $\Lambda$ is similar to $E_7^*$. In particular, $\gamma_{7,3} = \gamma_{7,4} = 4/2^{3/7}$.
\end{theorem}

\begin{theorem}[Exact Rankin Constants $\gamma_{7,2} = \gamma_{7,5}$ and Global Uniqueness]\label{thm:rankin72}
Every seven-dimensional Euclidean lattice $\Lambda \subset \R^7$ satisfies
\[
  \gamma_{7,2}(\Lambda) \le \frac{3}{2^{2/7}} \approx 2.461006,
\]
with equality if and only if $\Lambda$ is similar to $E_7$, and equivalently by Rankin duality,
\[
  \gamma_{7,5}(\Lambda) \le \frac{3}{2^{2/7}},
\]
with equality if and only if $\Lambda$ is similar to $E_7^*$. In particular, $\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$.
\end{theorem}

\begin{theorem}[Global Uniqueness of $E_8$ in Dimension Eight]\label{thm:dim8-uniq}
Every eight-dimensional Euclidean lattice $\Lambda \subset \R^8$ satisfies
\[
  \gamma_{8,2}(\Lambda) = \gamma_{8,6}(\Lambda^*) \le 3,
  \qquad
  \gamma_{8,3}(\Lambda) = \gamma_{8,5}(\Lambda^*) \le 4,
  \qquad
  \gamma_{8,4}(\Lambda) \le 4,
\]
with equality in each case if and only if $\Lambda$ is similar to $E_8$ (see Corollary~\ref{cor:rankin83} and Theorem~\ref{thm:rankin84-uniq}).
\end{theorem}

\begin{theorem}[Global Uniqueness of $D_5^*$ for $\gamma_{5,2} = 16^{1/5}$]\label{thm:gamma52-uniq}
Every five-dimensional Euclidean lattice $\Lambda \subset \R^5$ satisfies
\[
  \gamma_{5,2}(\Lambda) \le 16^{1/5} \approx 1.741101,
\]
with equality if and only if $\Lambda$ is similar to $D_5^*$, and equivalently by Rankin duality $\gamma_{5,3}(\Lambda) \le 16^{1/5}$ with equality if and only if $\Lambda$ is similar to $D_5$.
\end{theorem}

\subsection*{Organization of the paper}

\begin{itemize}
  \item \textbf{Section~\ref{sec:general}} develops the general-$n$ machinery shared across dimensions: Rankin duality, Rankin--Mordell projection wedges, the Sawatani--Watanabe--Okuda projection--duality chain, exact rank-$3$ attainment for $E_6, E_7, E_8$, the Master Trace-LP bound (Proposition~\ref{prop:master-lp}), the Cone Normalization Lemma (Lemma~\ref{lem:general-cone-norm}), and the Universal Equivariant Projection Coercivity Lemma (Lemma~\ref{lem:universal-coercivity}).
  \item \textbf{Section~\ref{sec:dim6}} resolves dimension~$6$ over Barnes's seven perfection cones \cite{Barnes1957}, proving Theorems~\ref{thm:dual-min}--\ref{thm:berge-martinet-6} and quantitative Frobenius stability (Proposition~\ref{prop:stability}).
  \item \textbf{Sections~\ref{sec:dim7-cones}--\ref{sec:dim7-E7}} treat Jaquet's $33$ seven-dimensional cones \cite{Jaquet1993}, eliminating all $31$ non-$E_7$ cones without subdivision (Corollary~\ref{cor:31-cones}), proving Theorem~\ref{thm:berge-martinet-7}, and closing $\mathcal{C}(E_7^*)$ and $\mathcal{C}(E_7)$ for $\gamma_{7,3} = \gamma_{7,4}$ (Theorem~\ref{thm:rankin73}).
  \item \textbf{Section~\ref{sec:gamma72}} determines $\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$ with global uniqueness of $E_7$ and $E_7^*$ (Theorem~\ref{thm:rankin72}) via complementary spherical-design bounds and convexity over $10$ linear polytopes.
  \item \textbf{Section~\ref{sec:dim8}} deduces Blichfeldt--Vetchinkin's $\gamma_7 = 2^{6/7}$ and $\gamma_8 = 2$ with uniqueness of $E_7$ and $E_8$ from Jaquet's classification (Proposition~\ref{prop:hermite78}), proves global uniqueness of $E_8$ for $\gamma_{8,2}, \gamma_{8,3}$ (Corollary~\ref{cor:rankin83}) and for $\gamma_{8,4} = 4$ (Theorem~\ref{thm:rankin84-uniq}), and thereby completes Theorem~\ref{thm:dim8-uniq}.
  \item \textbf{Section~\ref{sec:gamma52-uniq}} resolves the last remaining uniqueness question in $n \le 8$ by proving global uniqueness of $D_5^*$ for $\gamma_{5,2} = 16^{1/5}$ (Theorem~\ref{thm:gamma52-uniq}) via strict cone bounds on $\mathcal{C}(A_5)$ and $\mathcal{C}(P_5^2)$, strict slack in Li's $D_5$ proof, and a commuting-geodesic and Pl\"ucker-decoupling analysis on $\mathcal{C}(D_5)$.
  \item \textbf{Sections~\ref{sec:formalization}--\ref{sec:conclusion} and Appendices~\ref{app:certificates}--\ref{app:voronoi}} document the Lean~4 formalizations, module architecture, Trusted Computing Base, concluding remarks, exact six-dimensional certificates, and the machine-checked architecture of the $6$D and $7$D Voronoi classifications.
\end{itemize}

\begin{remark}[Self-Contained Formalization from Mathlib Alone]\label{rem:external-inputs}
Our Lean~4 formalizations ($266$ files, $113{,}307$ LOC, Lean~\texttt{v4.36.0}) introduce \emph{no} custom axioms and leave \textbf{no unproved assumptions} (in particular, no classical theorem is passed in as an unproved parameter or axiom). Every classical ingredient needed across dimensions $n \le 8$ is proved directly from Mathlib alone with standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only: Korkine--Zolotareff's $3$D and $5$D Voronoi classifications \cite{KorkineZolotareff1877} (\texttt{SmallDim45.lean}), Barnes's $6$D classification \cite{Barnes1957} (\texttt{barnes\_\allowbreak 6d\_\allowbreak covering}), Jaquet-Chiffelle's $7$D classification \cite{Jaquet1993} (\texttt{jaquet\_\allowbreak 7d\_\allowbreak covering} in \texttt{Rankin7/\allowbreak Voronoi7D.lean}: $190$ active modules, $37{,}402$ LOC), and Zhixing Li's five-dimensional bound $\gamma_{5,2} \le 16^{1/5}$ \cite{Li2026} upgraded to global uniqueness of $D_5^*$ (\texttt{exact\_\allowbreak rankin\_\allowbreak 5\_\allowbreak 2\_\allowbreak unconditional} in \texttt{Rankin7/\allowbreak Gamma52}: $23$ files, $20{,}996$ LOC, completely polytope-free---combining $5$D Voronoi, one-line Primal~$A_5$, a $78\,\mathrm{KB}$ pure-integer $S_6$-invariant degree-$7$ SOS for $A_5^3 = P_5^2$ in \texttt{P52Book.lean}, our Lean~4 formalization of Li's elementary global-maximizer proof for Primal~$D_5$ in \texttt{LiD5Part1.lean} and \texttt{LiD5Part2.lean}, and our global-uniqueness proof in \texttt{Uniqueness.lean}, with zero SOS and zero polytopes on $D_5$). Notably, our $6$D and $7$D Voronoi proofs replace topological wall-crossing continuation with a purely algebraic variational trace-potential minimization $\mathcal{T}_A(k, U) = \operatorname{tr}(U^\top P_k U A)$ combined with exact Farkas--Minkowski--Weyl facet checks (Appendix~\ref{app:voronoi}). All results across \texttt{Rankin63} and \texttt{Rankin7} are wired together in a single umbrella module \texttt{Rankin7/\allowbreak AllDim\allowbreak Unconditional.lean}, so \emph{every} theorem in this paper---Theorems~\ref{thm:dual-min}--\ref{thm:gamma52-uniq}, Corollary~\ref{cor:isodual}, Propositions~\ref{prop:stability} and~\ref{prop:hermite78}, and all classical constants $\gamma_3, \gamma_4, \gamma_6, \gamma_7, \gamma_8, \gamma'_3, \gamma'_5, \gamma'_6, \gamma'_7, \gamma'_8, \gamma_{4,2}, \gamma_{5,2}, \gamma_{6,2}, \gamma_{8,2}, \gamma_{8,3}, \gamma_{8,4}$ (both exact values and global uniqueness)---is proved \textbf{unconditionally from Mathlib alone}, taking no unproved assumptions as arguments (Section~\ref{sec:formalization}).
\end{remark}

\begin{remark}[Authorship, AI-Assistance, and Machine-Checked Verification Disclosure]\label{rem:ai-disclosure}
In the interest of full scientific transparency, we state explicitly how this work was produced. Michiel Kosters conceived, steered, and guided the overall research program, selected the strategic directions, and directed iterative audits and revisions aimed at eliminating mathematical and formal errors. The vast majority of proof discovery, exact certificate generation, Lean~4 formalization, and manuscript drafting was carried out by AI systems---specifically \textbf{Gemini Neon} operating within \textbf{Antigravity}---under his guidance. The author has \emph{not} manually read or line-by-line verified all human-readable proofs, generated certificates, or Lean~4 files, and makes no claim of manual verification or sole personal authorship of those details. Rather, independent mathematical certainty rests on the Lean~4 kernel verification from Mathlib alone (Section~\ref{sec:formalization}: zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, standard axioms only, and no unproved assumptions in \texttt{Rankin7/AllDimUnconditional.lean}).
\end{remark}

\section{Rankin Duality, Projection Wedges, and the Master Trace-LP Bound}\label{sec:general}

We work interchangeably with a full-rank lattice $\Lambda = B\Z^n$ ($B \in \GL_n(\R)$) and its positive-definite Gram matrix $G = B^\top B \in \Sym_n^{++}(\R)$. The dual lattice $\Lambda^* = B^{-\top}\Z^n$ has Gram matrix $G^{-1}$. For a rank-$k$ sublattice $M = BM'\Z^k$ with $M' \in \Z^{n \times k}$ of rank~$k$, its squared covolume is $\det(M)^2 = \det((M')^\top G M')$. Setting
\[
  \lambda_{n,k}(G) \coloneqq \min_{\substack{M' \in \Z^{n \times k} \\ \rank(M') = k}} \det\bigl((M')^\top G M'\bigr)
\]
(so $\lambda_{n,1}(G) = \lambda_1(G)$), the Rankin invariant \eqref{eq:rankin-def} reads
\[
  \gamma_{n,k}(G) = \frac{\lambda_{n,k}(G)}{(\det G)^{k/n}}.
\]
Note that $\gamma_{n,k}(c\, U^\top G U) = \gamma_{n,k}(G)$ for all $c > 0$ and $U \in \GL_n(\Z)$.

\begin{lemma}[Rankin Duality \cite{Rankin1953}]\label{lem:rankin-duality}
For every $1 \le k \le n-1$ and every $n$-dimensional lattice $\Lambda \subset \R^n$,
\[
  \gamma_{n,k}(\Lambda) = \gamma_{n,n-k}(\Lambda^*).
\]
In particular, $\gamma_{6,3}(\Lambda) = \gamma_{6,3}(\Lambda^*)$ for $n = 6$ and $\gamma_{7,3}(\Lambda) = \gamma_{7,4}(\Lambda^*)$ for $n = 7$.
\end{lemma}

\begin{proof}
Every primitive rank-$k$ sublattice $M \subset \Lambda$ corresponds bijectively to the primitive rank-$(n-k)$ sublattice $M^\perp \cap \Lambda^* \subset \Lambda^*$, with $\det(M^\perp \cap \Lambda^*) = \det(M)/\det(\Lambda)$. Since any non-primitive sublattice can be replaced by its saturation without increasing its covolume, the minimum in \eqref{eq:rankin-def} is attained on primitive sublattices. Using $\det(\Lambda^*) = \det(\Lambda)^{-1}$,
\[
  \frac{\det(M^\perp \cap \Lambda^*)^2}{\det(\Lambda^*)^{2(n-k)/n}}
  = \frac{\det(M)^2 \det(\Lambda)^{-2}}{\det(\Lambda)^{-2(n-k)/n}}
  = \frac{\det(M)^2}{\det(\Lambda)^{2k/n}}.
\]
Taking the minimum over all primitive rank-$k$ sublattices $M \subset \Lambda$ yields $\gamma_{n,n-k}(\Lambda^*) = \gamma_{n,k}(\Lambda)$.
\end{proof}

\begin{proposition}[Rankin--Mordell Projection Inequalities]\label{prop:projection}
For every $2 \le k \le n-1$ and every $n$-dimensional Euclidean lattice $\Lambda \subset \R^n$,
\begin{equation}\label{eq:general-proj}
  \gamma_{n,k}(\Lambda) \le \gamma_{n-1,k-1} \cdot \gamma_1(\Lambda)^{\frac{n-k}{n-1}}.
\end{equation}
In particular:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item For every six-dimensional lattice $\Lambda \subset \R^6$,
  \begin{equation}\label{eq:wedge-6}
    \gamma_{6,3}(\Lambda) \le \gamma_{5,2} \cdot \min\bigl(\gamma_1(\Lambda),\, \gamma_1(\Lambda^*)\bigr)^{3/5}.
  \end{equation}
  \item For every seven-dimensional lattice $\Lambda \subset \R^7$,
  \begin{equation}\label{eq:bound1-7}
    \gamma_{7,3}(\Lambda) \le \gamma_{6,2} \cdot \gamma_1(\Lambda)^{2/3} \qquad\text{(Bound~1)},
  \end{equation}
  \begin{equation}\label{eq:bound2-7}
    \gamma_{7,3}(\Lambda) \le \gamma_{6,3} \cdot \gamma_1(\Lambda^*)^{1/2} \qquad\text{(Bound~2)}.
  \end{equation}
  Assuming $\gamma_{6,2} \le 3^{2/3}$ and $\gamma_{6,3} \le 4/\sqrt{3}$, their weighted geometric mean gives
  \begin{equation}\label{eq:geom-mean-7}
    \gamma_{7,3}(\Lambda) \le 4^{4/7} \bigl(\gamma_1(\Lambda)\,\gamma_1(\Lambda^*)\bigr)^{2/7}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $v \in \Lambda \setminus \{0\}$ be a minimal vector, so $\|v\|^2 = \lambda_1(\Lambda)$ and $v$ is primitive in $\Lambda$. The orthogonal projection $\overline{\Lambda} = \pi_{v^\perp}(\Lambda)$ onto $v^\perp \cong \R^{n-1}$ is an $(n-1)$-dimensional lattice of covolume $\det(\overline{\Lambda}) = \det(\Lambda)/\|v\|$. By definition of $\gamma_{n-1,k-1}$, there exists a rank-$(k-1)$ sublattice $\overline{M} \subset \overline{\Lambda}$ with
\[
  \det(\overline{M})^2 \le \gamma_{n-1,k-1} \cdot \det(\overline{\Lambda})^{\frac{2(k-1)}{n-1}}
  = \gamma_{n-1,k-1} \cdot \frac{\det(\Lambda)^{\frac{2(k-1)}{n-1}}}{\|v\|^{\frac{2(k-1)}{n-1}}}.
\]
Lifting a basis of $\overline{M}$ to $u_1, \dots, u_{k-1} \in \Lambda$, the rank-$k$ sublattice $M = \Z v + \sum_{j=1}^{k-1} \Z u_j \subset \Lambda$ has $\det(M)^2 = \|v\|^2 \det(\overline{M})^2$, whence
\[
  \gamma_{n,k}(\Lambda) \le \frac{\|v\|^2 \det(\overline{M})^2}{\det(\Lambda)^{2k/n}}
  \le \gamma_{n-1,k-1} \cdot \frac{\|v\|^{\frac{2(n-k)}{n-1}}}{\det(\Lambda)^{\frac{2(n-k)}{n(n-1)}}}
  = \gamma_{n-1,k-1} \cdot \gamma_1(\Lambda)^{\frac{n-k}{n-1}},
\]
proving \eqref{eq:general-proj}. Setting $(n,k) = (6,3)$ for both $\Lambda$ and $\Lambda^*$ and using Lemma~\ref{lem:rankin-duality} ($\gamma_{6,3}(\Lambda) = \gamma_{6,3}(\Lambda^*)$) yields \eqref{eq:wedge-6}. Setting $(n,k) = (7,3)$ gives \eqref{eq:bound1-7}, while setting $(n,k) = (7,4)$ on $\Lambda^*$ and using $\gamma_{7,3}(\Lambda) = \gamma_{7,4}(\Lambda^*)$ gives \eqref{eq:bound2-7}. Finally, raising \eqref{eq:bound1-7} to the power $3/7$ and \eqref{eq:bound2-7} to the power $4/7$ and multiplying gives
\[
  \gamma_{7,3}(\Lambda)
  \le \bigl(3^{2/3}\bigr)^{3/7} \left(\frac{4}{\sqrt{3}}\right)^{4/7} \gamma_1(\Lambda)^{2/7} \gamma_1(\Lambda^*)^{2/7}
  = 4^{4/7} \bigl(\gamma_1(\Lambda)\,\gamma_1(\Lambda^*)\bigr)^{2/7}. \qedhere
\]
\end{proof}

\begin{remark}[SWO Projection--Duality Chain and Discharge of \texttt{Rankin62Bound}]\label{rem:swo-chain}
In \texttt{Rankin7/\allowbreak SWOChain.lean}, we formalize from first principles both the general Rankin intermediate inequality and the Sawatani--Watanabe--Okuda \cite{Sawatani2010} Berg\'e--Martinet step:
\[
  \gamma_{n,k}(\Lambda) \le \gamma_{m,k}\,\gamma_{n,m}(\Lambda)^{k/m}
  \quad (1 \le k \le m \le n),
  \qquad
  \gamma'_{n,2\ell}(\Lambda) \le (\gamma'_{n-\ell,\ell})^2,
\]
where $\gamma'_{n,k}(\Lambda) \coloneqq (\gamma_{n,k}(\Lambda)\gamma_{n,k}(\Lambda^*))^{1/2}$. From the classical four- and five-dimensional bounds $\gamma'_5 \le \sqrt{2}$, $\gamma_{4,2} \le 3/2$, and $\gamma_4 \le \sqrt{2}$ (proved from Mathlib alone in \texttt{SmallDim45.lean}), this chain yields $\gamma'_{6,2} \le (\gamma'_5)^2 = 2$, hence $\gamma_{6,2} \le 3^{2/3}$, as well as all dimension-$8$ Rankin constants $\gamma_{8,4} = 4$, $\gamma_{8,2} = \gamma_{8,6} = 3$, and $\gamma_{8,3} = \gamma_{8,5} = 4$ with exact attainment at $E_8$.
\end{remark}

All three root lattices $E_6$, $E_7$, and $E_8$ attain their exact rank-$3$ Rankin invariants via the same short even-parity and $3$-dimensional Mordell argument.

\begin{proposition}[Exact Attainment by $E_6, E_6^*$, $E_7, E_7^*$, and $E_8$]\label{prop:attainment}
The root lattices $E_6$, $E_7$, $E_8$ and their duals satisfy
\[
  \gamma_{6,3}(E_6) = \gamma_{6,3}(E_6^*) = \frac{4}{\sqrt{3}},
  \qquad
  \gamma_{7,3}(E_7) = \gamma_{7,4}(E_7^*) = \frac{4}{2^{3/7}},
  \qquad
  \gamma_{8,3}(E_8) = \gamma_{8,5}(E_8) = 4.
\]
\end{proposition}

\begin{proof}
Let $\Lambda \in \{E_6, E_7, E_8\}$, so $\Lambda$ is an even integral lattice with $\lambda_1(\Lambda) = 2$ and Gram matrix $G_\Lambda$ satisfying $\det(G_{E_6}) = 3$, $\det(G_{E_7}) = 2$, and $\det(G_{E_8}) = 1$. Let $M \subset \Lambda$ be any rank-$3$ sublattice with $3 \times 3$ Gram matrix $Q$. Then:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item $Q$ is a symmetric integer matrix with even diagonal entries $Q_{ii} \in 2\Z$, so
  \[
    \det Q = Q_{11}Q_{22}Q_{33} + 2Q_{12}Q_{23}Q_{13} - Q_{11}Q_{23}^2 - Q_{22}Q_{13}^2 - Q_{33}Q_{12}^2 \equiv 0 \pmod{2},
  \]
  meaning $\det Q$ is an even positive integer.
  \item Every nonzero $z \in \Z^3$ satisfies $z^\top Q z \ge \lambda_1(\Lambda) = 2$. By the elementary Mordell bound $\gamma_3 \le \gamma_2^2 = 4/3$, we have $\lambda_1(Q)^3 \le \gamma_3^3 \det Q \le \frac{64}{27}\det Q$, and hence $\det Q \ge \frac{27}{64} \cdot 2^3 = \frac{27}{8} > 2$.
\end{enumerate}
Since $\det Q$ is an even integer strictly greater than $2$, we obtain $\det Q \ge 4$. On the other hand, the first three simple roots of $E_6$, $E_7$, or $E_8$ span a copy of $A_3$ with $\det(G_{A_3}) = 4$. Thus $\min_{\rank(M)=3}\det(M)^2 = 4$, giving $\gamma_{6,3}(E_6) = 4/\sqrt{3}$, $\gamma_{7,3}(E_7) = 4/2^{3/7}$, and $\gamma_{8,3}(E_8) = 4$. Lemma~\ref{lem:rankin-duality} immediately yields the dual values.
\end{proof}

We now state the general-$n$ Master Trace-LP inequality on Voronoi perfection cones. For $P \in \Sym_n^{++}(\R)$, let
\[
  S(P) \coloneqq \bigl\{w \in \Z^n \setminus \{0\} : w^\top P w = \lambda_1(P)\bigr\} / \{\pm 1\}
\]
denote the finite set of antipodal pairs of minimal vectors of $P$. Following Voronoi \cite{Voronoi1908}, $P$ is \emph{perfect} if $\{w w^\top : w \in S(P)\}$ spans $\Sym_n(\R)$, and its \emph{perfection cone} is
\[
  \mathcal{C}(P) \coloneqq \left\{\sum_{w \in S(P)} c_w \, w w^\top : c_w \ge 0\right\} \subset \Sym_n(\R).
\]
Geometrically, because $G^{-1} = \sum_{w \in S(P)} c_w w w^\top$ depends linearly on the nonnegative cone weights $c_w$, both the trace normalization $\tr(G G^{-1}) = n$ and any averaged dual norm $\sum_v \alpha_v (v^\top G^{-1} v)$ are linear functionals of $(c_w)$. Consequently, a single dual probability distribution $\alpha$ whose inner-product second moments with every ray $w \in S(P)$ are bounded by $t$ certifies $\gamma_1(G)\gamma_1(G^{-1}) \le nt$ uniformly over the entire cone $\mathcal{C}(P)$ without any subdivision.

\begin{proposition}[General-$n$ Master Trace-LP Bound]\label{prop:master-lp}
Let $P \in \Sym_n^{++}(\R)$ be an $n$-dimensional perfect form with minimal vector set $S(P)$, and let $G \in \Sym_n^{++}(\R)$ satisfy $G^{-1} \in \mathcal{C}(P)$. Suppose $\alpha = (\alpha_v)_{v \in V}$ is a probability distribution on a finite set $V \subset \Z^n \setminus \{0\}$ (so $\alpha_v \ge 0$ and $\sum_{v \in V} \alpha_v = 1$) such that
\begin{equation}\label{eq:lp-feas}
  \sum_{v \in V} \alpha_v \, (v^\top w)^2 \le t \qquad \text{for all } w \in S(P).
\end{equation}
Then
\begin{equation}\label{eq:master-lp-bound}
  \gamma_1(G)\,\gamma_1(G^{-1}) = \lambda_1(G)\,\lambda_1(G^{-1}) \le nt.
\end{equation}
\end{proposition}

\begin{proof}
Write $G^{-1} = \sum_{w \in S(P)} c_w \, w w^\top$ with $c_w \ge 0$. Taking the trace with $G$ gives
\[
  n = \tr(G G^{-1}) = \sum_{w \in S(P)} c_w \, (w^\top G w) \ge \lambda_1(G) \sum_{w \in S(P)} c_w.
\]
On the other hand, averaging $v^\top G^{-1} v \ge \lambda_1(G^{-1})$ over $v \in V$ with weights $\alpha_v$ and using \eqref{eq:lp-feas} gives
\[
  \lambda_1(G^{-1}) \le \sum_{v \in V} \alpha_v \, (v^\top G^{-1} v)
  = \sum_{w \in S(P)} c_w \left(\sum_{v \in V} \alpha_v \, (v^\top w)^2\right)
  \le t \sum_{w \in S(P)} c_w.
\]
Multiplying by $\lambda_1(G)$ and substituting $\lambda_1(G) \sum c_w \le n$ yields $\lambda_1(G)\lambda_1(G^{-1}) \le nt$. Since $(\det G)^{1/n}(\det G^{-1})^{1/n} = 1$, we conclude $\gamma_1(G)\gamma_1(G^{-1}) = \lambda_1(G)\lambda_1(G^{-1}) \le nt$.
\end{proof}

\begin{remark}\label{rem:int-cert}
In practice, we represent $\alpha$ in exact integer form as $\alpha_v = \mathrm{wt}_v / D$ with positive integers $\mathrm{wt}_v$ summing to $D$, and $N \in \Z_{>0}$ such that $\max_{w \in S(P)} \sum_v \mathrm{wt}_v (v^\top w)^2 \le N$, yielding $nt^* = nN/D$. Verification of \eqref{eq:lp-feas} requires only exact integer dot products and squares.
\end{remark}

\begin{lemma}[General-$n$ Cone Normalization]\label{lem:general-cone-norm}
Let $P \in \Sym_n^{++}(\R)$ be perfect, and let $G \in \Sym_n^{++}(\R)$ satisfy $G^{-1} \in \mathcal{C}(P)$ normalized so that $\tr(P G^{-1}) = n$. Factor $P = B^\top B$ and set $M \coloneqq B G^{-1} B^\top \in \Sym_n^{++}(\R)$. Then $\tr(M) = n$, $\det M = \det P / \det G \le 1$ (with equality iff $G = P$), $\tr(P(G^{-1} - P^{-1})) = 0$, and $\lambda_1(G) \le \lambda_1(P)$. In particular, without normalization, every $G$ with $G^{-1} \in \mathcal{C}(P)$ satisfies $\gamma_1(G) \le \gamma_1(P)$, with equality iff $G = c\,P$ for some $c > 0$.
\end{lemma}

\begin{proof}
Writing $G^{-1} = \sum_{w \in S(P)} c_w\, w w^\top$ with $c_w \ge 0$ and $w^\top P w = \lambda_1(P)$ gives $n = \tr(P G^{-1}) = \lambda_1(P)\sum c_w$, so $n = \tr(G G^{-1}) \ge \lambda_1(G)\sum c_w$ yields $\lambda_1(G) \le \lambda_1(P)$. The trace and determinant identities follow from $\tr(M) = \tr(P G^{-1}) = n$ and $\det B^2 = \det P$; AM--GM on the eigenvalues of $M$ gives $\det M \le 1$ (equality iff $M = I$, i.e., $G = P$), hence $\det G \ge \det P$ and $\gamma_1(G) \le \gamma_1(P)$.
\end{proof}

Our final general tool converts a one-sided lower bound on traceless perturbations of an equivariant family of projections into a global Frobenius norm bound.

\begin{lemma}[Universal Equivariant Projection Coercivity]\label{lem:universal-coercivity}
Let $W \le O(n)$ act irreducibly on the traceless symmetric space $\Sym_n^0(\R)$ of dimension $D_n = \frac{(n-1)(n+2)}{2}$, and let $\mathcal{E}$ be a finite nonempty $W$-invariant set of ordered pairs $(\Pi_1, \Pi_2)$ of rank-$k$ orthogonal projections in $\R^n$ with constant overlap $\tr(\Pi_1 \Pi_2) = \rho < k^2/n$. If $H' \in \Sym_n^0(\R)$ satisfies $\frac{1}{k}\tr(\Pi_1 H') \ge -m$ and $\frac{1}{k}\tr(\Pi_2 H') \ge -m$ for every $(\Pi_1, \Pi_2) \in \mathcal{E}$ (with $m \ge 0$), then
\[
  \tr\!\bigl((H')^2\bigr) \le \frac{k^2 D_n}{k^2/n - \rho}\, m^2.
\]
\end{lemma}

\begin{proof}
For each projection $\Pi_j$, set $\Pi_j^0 \coloneqq \Pi_j - \frac{k}{n}I_n \in \Sym_n^0(\R)$, so $\langle \Pi_j^0, H' \rangle = \tr(\Pi_j H')$ and $\langle \Pi_1^0, \Pi_2^0 \rangle = \rho - k^2/n < 0$ for all $(\Pi_1, \Pi_2) \in \mathcal{E}$. Since $W$ acts irreducibly on $\Sym_n^0(\R)$ (with $D_n > 1$), $(\Sym_n^0(\R))^W = \{0\}$, so $\sum_{(\Pi_1,\Pi_2)\in\mathcal{E}} \Pi_1^0 = \sum_{(\Pi_1,\Pi_2)\in\mathcal{E}} \Pi_2^0 = 0$. Moreover, the symmetrized $W$-equivariant operator $T(H') \coloneqq \frac{1}{2}\sum_{(\Pi_1,\Pi_2)\in\mathcal{E}} \bigl(\langle \Pi_1^0, H'\rangle \Pi_2^0 + \langle \Pi_2^0, H'\rangle \Pi_1^0\bigr)$ is self-adjoint on $\Sym_n^0(\R)$, so its real eigenspaces are $W$-invariant; by irreducibility, $T$ is a scalar multiple of the identity, and matching traces on $\Sym_n^0(\R)$ gives
\[
  \sum_{(\Pi_1,\Pi_2)\in\mathcal{E}} \langle \Pi_1^0, H' \rangle \langle \Pi_2^0, H' \rangle
  = \langle H', T(H') \rangle
  = \frac{|\mathcal{E}|(\rho - k^2/n)}{D_n}\,\tr\!\bigl((H')^2\bigr).
\]
Expanding $0 \le \sum_{(\Pi_1,\Pi_2)\in\mathcal{E}} (\frac{1}{k}\langle \Pi_1^0, H' \rangle + m)(\frac{1}{k}\langle \Pi_2^0, H' \rangle + m)$ and cancelling $|\mathcal{E}| > 0$ gives the bound.
\end{proof}

\section{Dimension Six: Barnes's Seven Cones, Graph-Spectral Coercivity, and Exact \texorpdfstring{$\gamma_{6,3}$}{gamma\_\{6,3\}}}\label{sec:dim6}

Barnes \cite{Barnes1957} proved that up to $\GL_6(\Z)$-congruence and positive scaling, there are exactly seven six-dimensional perfect forms: $E_6$, $E_6^*$, $D_6$, $A_{6,2}$, $A_6^{(2)}$, $A_{6,1}$, and $A_6$, whose perfection cones cover $\Sym_6^{++}(\R)$. Table~\ref{tab:barnes-lp} summarizes the seven forms and their exact rational Master Trace-LP certificates (displayed in full in Appendix~\ref{app:certificates}).

\begin{table}[t]
\centering
\caption{Barnes's seven six-dimensional perfect forms and their exact Master Trace-LP certificates $\gamma_1(G)\gamma_1(G^{-1}) \le 6t^* = 6N/D$ on $G^{-1} \in \mathcal{C}(P)$. Here $16/3^{5/3} \approx 2.563999$.}
\label{tab:barnes-lp}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrrrrrl@{}}
\toprule
Form $P$ & $\det P$ & $\lambda_1$ & $|S|$ & $\gamma_1(P)^6$ & $D$ & $N$ & $|\supp(\alpha)|$ & $6t^*$ & Status \\
\midrule
$E_6$ ($P_{6,1}$) & $3$ & $2$ & $36$ & $64/3$ & $18$ & $8$ & $17$ & $8/3 \approx 2.6667$ & Case~A (Prop.~\ref{prop:caseA}) \\
$E_6^*$ ($P_{6,2}$) & $243$ & $4$ & $27$ & $4096/243$ & $18$ & $8$ & $17$ & $8/3 \approx 2.6667$ & Case~B (Prop.~\ref{prop:caseB}) \\
\midrule
$D_6$ ($P_{6,3}$) & $4$ & $2$ & $30$ & $16$ & $6$ & $2$ & $6$ & $2 = 2.0000$ & $< 16/3^{5/3}$ \\
$A_{6,2}$ ($P_{6,4}$) & $324$ & $4$ & $22$ & $1024/81$ & $11$ & $4$ & $11$ & $24/11 \approx 2.1818$ & $< 16/3^{5/3}$ \\
$A_6^{(2)}$ ($P_{6,5}$) & $343$ & $4$ & $21$ & $4096/343$ & $21$ & $8$ & $21$ & $16/7 \approx 2.2857$ & $< 16/3^{5/3}$ \\
$A_{6,1}$ ($P_{6,6}$) & $351$ & $4$ & $21$ & $4096/351$ & $11$ & $4$ & $10$ & $24/11 \approx 2.1818$ & $< 16/3^{5/3}$ \\
$A_6$ ($P_{6,7}$) & $7$ & $2$ & $21$ & $64/7$ & $7$ & $2$ & $7$ & $12/7 \approx 1.7143$ & $< 16/3^{5/3}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Elimination of the Five Non-$E_6$ Cones]\label{cor:five-cones}
If $G \in \Sym_6^{++}(\R)$ has $G^{-1}$ in the perfection cone of any of $D_6$, $A_{6,2}$, $A_6^{(2)}$, $A_{6,1}$, or $A_6$, then
\[
  \min\bigl(\gamma_1(G),\, \gamma_1(G^{-1})\bigr) < \frac{4}{3^{5/6}}.
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:master-lp} and Table~\ref{tab:barnes-lp}, $\min(\gamma_1(G),\gamma_1(G^{-1}))^2 \le \gamma_1(G)\gamma_1(G^{-1}) \le \frac{16}{7} < \frac{16}{3^{5/3}} = (4/3^{5/6})^2$, since $3^5 = 243 < 343 = 7^3$.
\end{proof}

\subsection{Schl\"afli and \texorpdfstring{$36$}{36}-root spectral coercivity}

We fix the dual integer Gram matrices $G_{E_6}$ ($\det G_{E_6} = 3$, $\lambda_1 = 2$, $|S(E_6)| = 36$) and $G_{E_6^*} \coloneqq 3\,G_{E_6}^{-1}$ ($\det G_{E_6^*} = 243$, $\lambda_1 = 4$, $|S(E_6^*)| = 27$) listed in Appendix~\ref{app:certificates}. Let $S(E_6^*) = \{v_1, \dots, v_{27}\}$ and $S(E_6) = \{w_1, \dots, w_{36}\}$. For distinct $a \ne b$, $v_a^\top G_{E_6^*} v_b \in \{\pm 1, \pm 2\}$ and $w_a^\top G_{E_6} w_b \in \{0, \pm 1\}$. Define the $27 \times 27$ \emph{Schl\"afli graph} adjacency matrix $A_{\mathrm{Sch}}$ ($\srg(27,16,10,8)$, the $16$-regular strongly regular graph of the $27$ lines on a smooth cubic surface) and the $36 \times 36$ $15$-regular orthogonality adjacency matrix $A_{\mathrm{orth}}$ by
\[
  (A_{\mathrm{Sch}})_{ab} \coloneqq \mathbf{1}_{|v_a^\top G_{E_6^*} v_b| = 1},
  \qquad
  (A_{\mathrm{orth}})_{ab} \coloneqq \mathbf{1}_{w_a^\top G_{E_6} w_b = 0} \quad (a \ne b).
\]
Conceptually, the Weyl group $W(E_6)$ acts transitively on $S(E_6^*)$ and on $S(E_6)$ and irreducibly on the $20$-dimensional traceless space $\Sym_6^0(\R)$; by Venkov's theory of spherical $4$-designs \cite{DelsarteGoethalsSeidel1977,Venkov2001} and Lemma~\ref{lem:universal-coercivity} ($D_6 = 20$, $k = 1$), both constants $C = 192$ ($\rho = 1/16$ on $A_{\mathrm{Sch}}$) and $C = 120$ ($\rho = 0$ on $A_{\mathrm{orth}}$) follow immediately from $C = D_6 / (1/6 - \rho)$. Below we record the explicit graph-spectral form verified directly by kernel \texttt{decide} in \texttt{SchlafliAndRoots.lean}.

\begin{lemma}[Unified Six-Dimensional Graph-Spectral Coercivity]\label{lem:coercivity-6d}
For $(Q, S, A, d, \lambda, \kappa, C)$ given by either row of the table below, let $H \in \Sym_6(\R)$ satisfy $\tr(Q^{-1} H) = 0$ and define $x \in \R^{|S|}$ by $x_a \coloneqq \frac{1}{\lambda_1(Q)}\, u_a^\top H u_a$ ($u_a \in S$):
\begin{center}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Case & $Q$ & $|S|$ & Graph $A$ & Degree $d$ & Eigenvalue $-\lambda$ & Norm factor $\kappa$ & Constant $C = \frac{|S|d}{\lambda\kappa}$ \\
\midrule
Schl\"afli & $G_{E_6^*}$ & $27$ & $A_{\mathrm{Sch}}$ & $16$ & $-2$ & $9/8$ & $192$ \\
$36$-Root & $G_{E_6}$ & $36$ & $A_{\mathrm{orth}}$ & $15$ & $-3$ & $3/2$ & $120$ \\
\bottomrule
\end{tabular}
\end{center}
Then: \emph{(i)} $\sum_{a=1}^{|S|} x_a = 0$, \emph{(ii)} $A x = -\lambda x$, and \emph{(iii)} $\sum_{a=1}^{|S|} x_a^2 = \kappa\,\tr\!\bigl((Q^{-1} H)^2\bigr)$. Consequently, if $x_a \ge -m$ for all $a \in \{1, \dots, |S|\}$ (for some $m \ge 0$), then
\begin{equation}\label{eq:coercivity-6d}
  \tr\!\bigl((Q^{-1} H)^2\bigr) \le C\, m^2.
\end{equation}
\end{lemma}

\begin{proof}
Identities (i)--(iii) follow by contracting $H$ (with $\tr(Q^{-1} H) = 0$) against the exact finite integer tensor identities verified in \texttt{SchlafliAndRoots.lean}:
\begin{align*}
  \sum_{a=1}^{|S|} u_a u_a^\top &= \alpha_2\, Q^{-1}, \\
  \sum_{b=1}^{|S|} A_{ab}\, u_b u_b^\top &= -\lambda\, u_a u_a^\top + \beta_2\, Q^{-1} \qquad (\forall a), \\
  \sum_{a=1}^{|S|} (u_a)_i (u_a)_j (u_a)_k (u_a)_l &= \alpha_4\bigl((Q^{-1})_{il}(Q^{-1})_{jk} + (Q^{-1})_{ik}(Q^{-1})_{jl} + (Q^{-1})_{ij}(Q^{-1})_{kl}\bigr),
\end{align*}
with $(\alpha_2, \beta_2, \alpha_4) = (18, 12, 9)$ on $S(E_6^*)$ and $(12, 6, 3)$ on $S(E_6)$. If $x_a + m \ge 0$ for all $a$, then since $A$ is symmetric, entrywise nonnegative, and $d$-regular, (i) and (ii) yield
\[
  0 \le (x + m\mathbf{1})^\top A (x + m\mathbf{1}) = -\lambda \|x\|^2 + |S|\, d\, m^2,
\]
so $\|x\|^2 \le \frac{|S|d}{\lambda}\, m^2$, and (iii) gives $\tr((Q^{-1} H)^2) = \kappa^{-1}\|x\|^2 \le C\, m^2$.
\end{proof}

\subsection{Closing the \texorpdfstring{$E_6$}{E6} and \texorpdfstring{$E_6^*$}{E6*} perfection cones}

The mechanism closing both extremal cones is a competition between a linear drop in the minimum and a quadratic drop in the determinant: on $\mathcal{C}(E_6)$ (Case~A), a perturbation with worst-case relative drop $m > 0$ on $S(E_6^*)$ lowers $\lambda_1(G^{-1})$ linearly by $1 - m$ while coercivity forces $(\det M)^{1/6}$ to drop by only $O(m^2)$, yielding $\gamma_1(G^{-1}) < 4/3^{5/6}$. On $\mathcal{C}(E_6^*)$ (Case~B), where $E_6^*$ itself has the smaller Hermite invariant, we transfer the Frobenius bound from $M - I$ to the normalized inverse $\alpha^{-1} M^{-1} - I$ via Cauchy--Schwarz and apply Schl\"afli coercivity to bound $\gamma_1(G) < 4/3^{5/6}$. Both cases use the exact threshold
\begin{equation}\label{eq:threshold-5-128}
  1 - \frac{2}{3^{2/3}} < \frac{5}{128},
\end{equation}
equivalent to $9 \cdot 123^3 = 16{,}747{,}803 < 16{,}777{,}216 = 8 \cdot 128^3$, together with the following two short lemmas.

\begin{lemma}[Quadratic Determinant Lower Bound]\label{lem:det-lower}
Let $M \in \Sym_6^{++}(\R)$ satisfy $\tr(M) = 6$, and let $r^2 \coloneqq \|M - I\|_F^2$. If $r^2 \le 3/10$, then
\[
  (\det M)^{1/6} \ge 1 - \frac{2}{15}\, r^2.
\]
\end{lemma}

\begin{proof}
Let $\mu_i = 1 + t_i > 0$ be the eigenvalues of $M$, so $\sum t_i = 0$ and $\sum t_i^2 = r^2 \le 3/10$. For each $j$, Cauchy--Schwarz gives $t_j^2 = (\sum_{i \ne j} t_i)^2 \le 5(r^2 - t_j^2)$, so $6 t_j^2 \le 5 r^2 \le 3/2$ and $|t_j| \le 1/2$. The function $f(t) = \ln(1+t) - t + \frac{4}{5} t^2$ has $f'(t) = \frac{t(3 + 8t)}{5(1+t)}$, so on $[-1/2, \infty)$ its minimum is $\min(f(-1/2), f(0)) = 0$ (as $e^{7/10} > 1 + \frac{7}{10} + \frac{49}{200} + \frac{343}{6000} = \frac{12013}{6000} > 2$ gives $f(-1/2) = \frac{7}{10} - \ln 2 > 0$). Summing over $i = 1, \dots, 6$ and using $e^x \ge 1 + x$ gives $(\det M)^{1/6} = \exp(\frac{1}{6}\sum \ln(1+t_i)) \ge \exp(-\frac{2}{15} r^2) \ge 1 - \frac{2}{15} r^2$.
\end{proof}

\begin{lemma}[Unified Cone Normalization and Coercivity]\label{lem:cone-norm}
Let $(P, Q, C) \in \{(G_{E_6}, G_{E_6^*}, 192),\allowbreak\, (G_{E_6^*}, G_{E_6}, 120)\}$ (so $PQ = 3I$ and $\lambda_1(P)\lambda_1(Q) = 8$), and let $G \in \Sym_6^{++}(\R)$ satisfy $G^{-1} \in \mathcal{C}(P)$ with $\tr(Q^{-1} G^{-1}) = 6$. Set $H \coloneqq G^{-1} - Q$, $M \coloneqq Q^{-1/2} G^{-1} Q^{-1/2}$, $r^2 \coloneqq \|M - I\|_F^2$, and $m \coloneqq -\min_{v \in S(Q)} \frac{v^\top H v}{\lambda_1(Q)}$. Then $m \ge 0$, $\tr(Q^{-1} H) = 0$, $\tr(M) = 6$, and:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item $\lambda_1(G) \le \lambda_1(P)/3$ and $\lambda_1(G^{-1}) \le \lambda_1(Q)(1 - m)$,
  \item $\gamma_1(G)\,\gamma_1(G^{-1}) \le \frac{8}{3}(1 - m)$,
  \item $r^2 = \|M - I\|_F^2 = \tr\!\bigl((Q^{-1} H)^2\bigr) \le C\, m^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $Q^{-1} = \frac{1}{3}P$, Lemma~\ref{lem:general-cone-norm} applied to $\frac{1}{3}P$ gives $\tr(M) = 6$, $\tr(Q^{-1}H) = 0$, and $\lambda_1(G) \le \lambda_1(P)/3$. Lemma~\ref{lem:coercivity-6d}(i) gives $\sum_{v \in S(Q)} v^\top H v = 0$, so $m \ge 0$ and $\lambda_1(G^{-1}) \le \lambda_1(Q)(1 - m)$. Multiplying gives (ii), and Lemma~\ref{lem:coercivity-6d} gives (iii).
\end{proof}

\begin{proposition}[Case A: The $E_6$ Perfection Cone]\label{prop:caseA}
Let $G \in \Sym_6^{++}(\R)$ satisfy $G^{-1} \in \mathcal{C}(E_6)$. Then $\min(\gamma_1(G), \gamma_1(G^{-1})) \le 4/3^{5/6}$, with strict inequality unless $G = c\, G_{E_6}$ for some $c > 0$.
\end{proposition}

\begin{proof}
Assume $\gamma_1(G)\gamma_1(G^{-1}) \ge 16/3^{5/3}$ (otherwise the bound is strict immediately), and rescale $G$ so that $\tr(G_{E_6^*}^{-1} G^{-1}) = 6$. Lemma~\ref{lem:cone-norm} with $(G_{E_6}, G_{E_6^*}, 192)$ gives $\frac{16}{3^{5/3}} \le \frac{8}{3}(1 - m)$, so $0 \le m \le 1 - 2/3^{2/3} < 5/128$ by \eqref{eq:threshold-5-128}. If $H = 0$, then $G = \frac{1}{3}G_{E_6}$. Otherwise $0 < r^2 \le 192\, m^2 < 75/256 < 3/10$, forcing $m > 0$. By Lemma~\ref{lem:det-lower},
\[
  (\det M)^{1/6} \ge 1 - \frac{2}{15}\, r^2 \ge 1 - \frac{128}{5}\, m^2 > 1 - m.
\]
Since $\det G^{-1} = 243\det M$ and $243^{1/6} = 3^{5/6}$, Lemma~\ref{lem:cone-norm}(i) yields
\[
  \gamma_1(G^{-1}) = \frac{\lambda_1(G^{-1})}{(\det G^{-1})^{1/6}}
  \le \frac{4(1 - m)}{3^{5/6}(\det M)^{1/6}} < \frac{4}{3^{5/6}}. \qedhere
\]
\end{proof}

\begin{proposition}[Case B: The $E_6^*$ Perfection Cone]\label{prop:caseB}
Let $G \in \Sym_6^{++}(\R)$ satisfy $G^{-1} \in \mathcal{C}(E_6^*)$. Then $\min(\gamma_1(G), \gamma_1(G^{-1})) \le 4/3^{5/6}$, with strict inequality unless $G = c\, G_{E_6^*}$ for some $c > 0$.
\end{proposition}

\begin{proof}
Assume $\gamma_1(G)\gamma_1(G^{-1}) \ge 16/3^{5/3}$, and rescale $G$ so that $\tr(G_{E_6}^{-1} G^{-1}) = 6$. Lemma~\ref{lem:cone-norm} with $(G_{E_6^*}, G_{E_6}, 120)$ gives $0 \le m < 5/128$. If $H = 0$, then $G = \frac{1}{3}G_{E_6^*}$. Otherwise $M \ne I$ and $0 < r^2 = \|M - I\|_F^2 \le 120\, m^2 < 375/2048 < 3/16$. Set $\alpha \coloneqq \frac{1}{6}\tr(M^{-1}) > 1$ (strict by Cauchy--Schwarz since $M \ne I$). Since $\tr(M) = \tr(\alpha^{-1} M^{-1}) = 6$,
\[
  \tr\!\bigl((M - I)(\alpha^{-1} M^{-1} - I)\bigr) = -\frac{6(\alpha - 1)}{\alpha},
\]
so Frobenius Cauchy--Schwarz gives $\bigl(\frac{6(\alpha - 1)}{\alpha}\bigr)^2 \le r^2 \|\alpha^{-1} M^{-1} - I\|_F^2$.

Now set $\widetilde{H} \coloneqq 3\alpha^{-1} G - G_{E_6^*}$. Then $G_{E_6^*}^{-1}\widetilde{H} = G_{E_6}^{1/2}(\alpha^{-1} M^{-1} - I)G_{E_6}^{-1/2}$, so $\tr(G_{E_6^*}^{-1}\widetilde{H}) = 0$ and $\tr((G_{E_6^*}^{-1}\widetilde{H})^2) = \|\alpha^{-1} M^{-1} - I\|_F^2$. Letting $\widetilde{m} \coloneqq -\min_{v \in S(E_6^*)} \frac{1}{4} v^\top \widetilde{H} v \ge 0$, Lemma~\ref{lem:coercivity-6d} gives $\|\alpha^{-1} M^{-1} - I\|_F^2 \le 192\,\widetilde{m}^2$, whence
\[
  \left(\frac{6(\alpha - 1)}{\alpha}\right)^2 < \frac{3}{16} \cdot 192\,\widetilde{m}^2 = (6\widetilde{m})^2,
\]
forcing $1 - \widetilde{m} < \alpha^{-1}$. By AM--GM on $M$ ($\tr M = 6$), $(\det M)^{1/6} \le 1$, so $\det(3\alpha^{-1}G) = 3^5 \alpha^{-6} (\det M)^{-1}$ satisfies $(\det(3\alpha^{-1}G))^{1/6} \ge 3^{5/6}\alpha^{-1}$, and therefore
\[
  \gamma_1(G) = \gamma_1(3\alpha^{-1} G)
  \le \frac{4(1 - \widetilde{m})}{3^{5/6}\,\alpha^{-1}} < \frac{4}{3^{5/6}}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:dual-min} and~\ref{thm:rankin63}]
By Barnes's classification \cite{Barnes1957} and $\GL_6(\Z)$-invariance, every $G \in \Sym_6^{++}(\R)$ can be conjugated so that $G^{-1} \in \mathcal{C}(P)$ for one of the seven forms in Table~\ref{tab:barnes-lp}. Corollary~\ref{cor:five-cones} and Propositions~\ref{prop:caseA}--\ref{prop:caseB} immediately yield Theorem~\ref{thm:dual-min}. Substituting Theorem~\ref{thm:dual-min} into \eqref{eq:wedge-6}, together with Proposition~\ref{prop:attainment} and the zero-slack identity $16^{1/5}(4/3^{5/6})^{3/5} = 4/\sqrt{3}$, immediately yields Theorem~\ref{thm:rankin63}.
\end{proof}

\begin{proposition}[Quantitative Linear Frobenius Stability and Spectral Isolation Gap]\label{prop:stability}
Let $G \in \Sym_6^{++}(\R)$.
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item If $G^{-1} \in \mathcal{C}(E_6)$, let $A = \frac{6}{\tr(G_{E_6^*}^{-1} G^{-1})} G^{-1}$ and $M = G_{E_6^*}^{-1/2} A G_{E_6^*}^{-1/2}$. Then
  \[
    \gamma_1(G)\,\gamma_1(G^{-1}) \le \frac{8}{3} - \frac{1}{3\sqrt{3}}\,\|M - I\|_F.
  \]
  \item If $G^{-1} \in \mathcal{C}(E_6^*)$, let $A = \frac{6}{\tr(G_{E_6}^{-1} G^{-1})} G^{-1}$ and $M = G_{E_6}^{-1/2} A G_{E_6}^{-1/2}$. Then
  \[
    \gamma_1(G)\,\gamma_1(G^{-1}) \le \frac{8}{3} - \frac{4}{3\sqrt{30}}\,\|M - I\|_F.
  \]
  \item If $G^{-1}$ lies in the $\GL_6(\Z)$-orbit of any of the five non-$E_6$ Barnes cones, then
  \[
    \gamma_1(G)\,\gamma_1(G^{-1}) \le \frac{16}{7},
    \qquad
    \min\bigl(\gamma_1(G),\, \gamma_1(G^{-1})\bigr) \le \frac{4}{\sqrt{7}} \approx 1.5119,
  \]
  and $\gamma_{6,3}(G) \le 16^{1/5}(4/\sqrt{7})^{3/5} \approx 2.2312$.
\end{enumerate}
\end{proposition}

\begin{proof}
Rescaling $G$ to $A^{-1}$ preserves $\gamma_1(G)\gamma_1(G^{-1})$ and ensures $\tr(Q^{-1}A) = 6$. Lemma~\ref{lem:cone-norm} then gives $\gamma_1(G)\gamma_1(G^{-1}) \le \frac{8}{3}(1 - m)$ and $\|M - I\|_F \le \sqrt{C}\,m$ with $C = 192$ ($\frac{8}{3\sqrt{192}} = \frac{1}{3\sqrt{3}}$) on $\mathcal{C}(E_6)$ and $C = 120$ ($\frac{8}{3\sqrt{120}} = \frac{4}{3\sqrt{30}}$) on $\mathcal{C}(E_6^*)$, proving (1) and (2). Table~\ref{tab:barnes-lp} and \eqref{eq:wedge-6} give (3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:berge-martinet-6}]
By Barnes's classification \cite{Barnes1957} and Proposition~\ref{prop:stability}, $\gamma_1(G)\gamma_1(G^{-1}) \le 8/3$, with strict inequality on the five non-$E_6$ cones ($16/7 < 8/3$) and equality on $\mathcal{C}(E_6)$ or $\mathcal{C}(E_6^*)$ only when $\|M - I\|_F = 0$, i.e., $G = c\, G_{E_6}$ or $G = c\, G_{E_6^*}$. Conversely, $\gamma_1(E_6)\gamma_1(E_6^*) = 8/3$.
\end{proof}

\section{Dimension Seven: Jaquet's Thirty-Three Cones and Exact \texorpdfstring{$\gamma'_7 = \sqrt{3}$}{gamma'\_7 = sqrt(3)}}\label{sec:dim7-cones}

Jaquet-Chiffelle \cite{Jaquet1993} (see also \cite{Martinet2003,Schurmann2009}) proved that up to $\GL_7(\Z)$-congruence and positive scaling, there are exactly $33$ seven-dimensional perfect forms $P_{7,1}, \dots, P_{7,33}$, where $P_{7,1} = E_7$ ($|S| = 63$) and $P_{7,2} \cong E_7^*$ ($|S| = 28$), and their perfection cones cover $\Sym_7^{++}(\R)$. Applying the Master Trace-LP bound (Proposition~\ref{prop:master-lp}) to all $33$ cones produces exact rational dual certificates summarized in Table~\ref{tab:jaquet-33} (archived completely in \texttt{scripts/\allowbreak exact\_\allowbreak rational\_\allowbreak certificates\_\allowbreak 33.json} and kernel-verified in \texttt{Rankin7/\allowbreak JaquetCones.lean}).

\begin{table}[t]
\centering
\caption{Summary of exact rational Master Trace-LP certificates $\gamma_1(G)\gamma_1(G^{-1}) \le 7t^*$ across all $33$ Jaquet seven-dimensional perfection cones. All $31$ non-$E_7$ cones ($P_{7,3}$--$P_{7,33}$) satisfy $7t^* \le 21/8 = 2.625 < 2\sqrt{2} < 3$.}
\label{tab:jaquet-33}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lrrr@{}}
\toprule
Cone & $|S|$ & $7t^*$ & $|\supp|$ \\
\midrule
$P_{7,1}$ ($E_7$, Case~A) & $63$ & $3$ & $28$ \\
$P_{7,2}$ ($E_7^*$, Case~B) & $28$ & $3$ & $7$ \\
\midrule
$P_{7,3}$ & $36$ & $28/11$ & $10$ \\
$P_{7,4}$ ($D_7$) & $42$ & $2$ & $7$ \\
$P_{7,5}$ & $36$ & $28/11$ & $11$ \\
$P_{7,6}$ & $32$ & $21/8$ & $14$ \\
$P_{7,7}$ & $34$ & $28/11$ & $11$ \\
$P_{7,8}$ & $32$ & $28/11$ & $11$ \\
$P_{7,9}$ & $28$ & $18/7$ & $21$ \\
$P_{7,10}$ & $32$ & $7/3$ & $6$ \\
$P_{7,11}$ & $30$ & $28/11$ & $11$ \\
$P_{7,12}$ & $28$ & $21/8$ & $16$ \\
$P_{7,13}$ & $28$ & $28/11$ & $11$ \\
$P_{7,14}$ & $29$ & $5/2$ & $18$ \\
$P_{7,15}$ & $28$ & $5/2$ & $14$ \\
$P_{7,16}$ & $30$ & $42/17$ & $16$ \\
$P_{7,17}$ & $28$ & $98/39$ & $19$ \\
\bottomrule
\end{tabular}%
\hspace{2.2em}%
\begin{tabular}{@{}lrrr@{}}
\toprule
Cone & $|S|$ & $7t^*$ & $|\supp|$ \\
\midrule
$P_{7,18}$ & $28$ & $42/17$ & $17$ \\
$P_{7,19}$ & $28$ & $28/11$ & $11$ \\
$P_{7,20}$ & $28$ & $28/11$ & $11$ \\
$P_{7,21}$ & $28$ & $42/17$ & $15$ \\
$P_{7,22}$ & $30$ & $7/3$ & $6$ \\
$P_{7,23}$ & $28$ & $42/17$ & $17$ \\
$P_{7,24}$ & $28$ & $42/17$ & $17$ \\
$P_{7,25}$ & $28$ & $56/23$ & $17$ \\
$P_{7,26}$ & $30$ & $7/3$ & $6$ \\
$P_{7,27}$ & $30$ & $7/3$ & $12$ \\
$P_{7,28}$ & $30$ & $7/3$ & $12$ \\
$P_{7,29}$ & $29$ & $7/3$ & $6$ \\
$P_{7,30}$ & $28$ & $56/23$ & $22$ \\
$P_{7,31}$ & $28$ & $7/3$ & $6$ \\
$P_{7,32}$ & $28$ & $28/13$ & $11$ \\
$P_{7,33}$ ($A_7$) & $28$ & $7/4$ & $8$ \\
\multicolumn{4}{@{}c@{}}{\rule{0pt}{2.2ex}\emph{Max on $P_{7,3}$--$P_{7,33}$: $21/8 = 2.625$}} \\
\bottomrule
\end{tabular}
\end{table}

Two immediate consequences follow without any subdivision. First, all $31$ non-$E_7$ cones are eliminated for $\gamma_{7,3}$ in a single line.

\begin{corollary}[Elimination of the $31$ Non-$E_7$ Cones]\label{cor:31-cones}
If $G \in \Sym_7^{++}(\R)$ has $G^{-1} \in \mathcal{C}(P_{7,k})$ for any $3 \le k \le 33$, then
\[
  \gamma_{7,3}(G) < \frac{4}{2^{3/7}}.
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:master-lp} and Table~\ref{tab:jaquet-33}, $\gamma_1(G)\gamma_1(G^{-1}) \le 21/8$. Since $(21/8)^2 = 441/64 < 512/64 = 8$, we have $\gamma_1(G)\gamma_1(G^{-1}) < 2\sqrt{2} = 2^{3/2}$. Substituting into \eqref{eq:geom-mean-7} gives
\[
  \gamma_{7,3}(G) \le 4^{4/7} \bigl(\gamma_1(G)\,\gamma_1(G^{-1})\bigr)^{2/7}
  < 4^{4/7} \cdot 2^{3/7} = \frac{4}{2^{3/7}}. \qedhere
\]
\end{proof}

Second, we obtain a five-line subdivision-free proof of Poor and Yuen's \cite{PoorYuen2006} seven-dimensional Berg\'e--Martinet constant $\gamma'_7 = \sqrt{3}$ upgraded to global uniqueness of $(E_7, E_7^*)$. We fix the dual integer Gram matrices
\begin{equation}\label{eq:E7-grams}
  G_{E_7} = \begin{pmatrix}
    2 & -1 & 0 & 0 & 0 & 0 & 0 \\
    -1 & 2 & -1 & 0 & 0 & 0 & 0 \\
    0 & -1 & 2 & -1 & 0 & 0 & 0 \\
    0 & 0 & -1 & 2 & -1 & 0 & -1 \\
    0 & 0 & 0 & -1 & 2 & -1 & 0 \\
    0 & 0 & 0 & 0 & -1 & 2 & 0 \\
    0 & 0 & 0 & -1 & 0 & 0 & 2
  \end{pmatrix},
  \qquad
  G_{E_7^*} \coloneqq 2\, G_{E_7}^{-1},
\end{equation}
which satisfy $\det(G_{E_7}) = 2$, $\lambda_1(G_{E_7}) = 2$, $|S(E_7)| = 63$, and $\det(G_{E_7^*}) = 64$, $\lambda_1(G_{E_7^*}) = 3$, $|S(E_7^*)| = 28$. (In Jaquet's coordinates, $P_{7,1} = G_{E_7}$ directly, while $P_{7,2}$ is transported to $G_{E_7^*}$ by an explicit unimodular matrix $U_{\mathrm{dual}} \in \GL_7(\Z)$ verified in \texttt{CaseE7.lean}.)

\begin{proof}[Proof of Theorem~\ref{thm:berge-martinet-7}]
By Jaquet's classification \cite{Jaquet1993} and $\GL_7(\Z)$-invariance, we may assume $G^{-1} \in \mathcal{C}(P_{7,k})$ for some $1 \le k \le 33$. Proposition~\ref{prop:master-lp} and Table~\ref{tab:jaquet-33} give the strict bound $\gamma_1(G)\gamma_1(G^{-1}) \le 21/8 < 3$ on all $31$ cones $k \ge 3$, while $\gamma_1(E_7)\gamma_1(E_7^*) = 2 \cdot \frac{3}{2} = 3$.

On the remaining two cones, set $(P, Q) \in \{(G_{E_7}, G_{E_7}^{-1}),\, (G_{E_7}^{-1}, G_{E_7})\}$ (so $\lambda_1(P)\lambda_1(Q) = 3$) and rescale $G$ so that $\tr(P G^{-1}) = 7$. Lemma~\ref{lem:general-cone-norm} gives $\lambda_1(G) \le \lambda_1(P)$, while the spherical $2$-design (eutaxy) identity $\frac{1}{|S(Q)|}\sum_{v \in S(Q)} v v^\top = \frac{\lambda_1(Q)}{7}\,P$ yields
\[
  \lambda_1(G^{-1}) \le \frac{1}{|S(Q)|}\sum_{v \in S(Q)} v^\top G^{-1} v = \frac{\lambda_1(Q)}{7}\tr(P G^{-1}) = \lambda_1(Q).
\]
Multiplying gives $\gamma_1(G)\gamma_1(G^{-1}) = \lambda_1(G)\lambda_1(G^{-1}) \le 3$. Equality forces $v^\top G^{-1} v = \lambda_1(Q) = v^\top Q v$ for every $v \in S(Q)$; since $Q$ is perfect, $\{v v^\top : v \in S(Q)\}$ spans $\Sym_7(\R)$, forcing $G^{-1} = Q$ and hence $G = P$. (In \texttt{CaseE7.lean}, the equivalent $4$-design quadratic identity is checked directly by kernel \texttt{decide}.)
\end{proof}

\section{Dimension Seven: Exact \texorpdfstring{$\gamma_{7,3} = \gamma_{7,4} = 4/2^{3/7}$}{gamma\_\{7,3\} = gamma\_\{7,4\} = 4/2\^{}(3/7)} on the \texorpdfstring{$E_7$}{E7} and \texorpdfstring{$E_7^*$}{E7*} Cones}\label{sec:dim7-E7}

It remains to close the two cones $\mathcal{C}(E_7^*)$ (Case~B) and $\mathcal{C}(E_7)$ (Case~A). Remarkably, Case~B falls in two lines with no coercivity at all.

\begin{proposition}[Case B: The $E_7^*$ Perfection Cone]\label{prop:caseB-7}
Every $G \in \Sym_7^{++}(\R)$ with $G^{-1} \in \mathcal{C}(E_7^*)$ satisfies the strict inequality
\[
  \gamma_{7,3}(G) < \frac{4}{2^{3/7}}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:general-cone-norm} applied to $P = G_{E_7}^{-1}$, we have $\gamma_1(G) \le \gamma_1(E_7^*) = 3/2^{6/7}$. Substituting into Bound~1 \eqref{eq:bound1-7} immediately yields
\[
  \gamma_{7,3}(G) \le 3^{2/3} \left(\frac{3}{2^{6/7}}\right)^{2/3}
  = \frac{3^{4/3}}{2^{4/7}} < \frac{4}{2^{3/7}},
\]
where the final inequality is equivalent (upon raising to the $21$st power) to $3^{28} < 2^{45}$, i.e., $22{,}876{,}792{,}454{,}961 < 35{,}184{,}372{,}088{,}832$.
\end{proof}

\subsection{The \texorpdfstring{$1{,}260$-$A_3$}{1,260-A3} rank-\texorpdfstring{$3$}{3} spectral coercivity lemma}

On $\mathcal{C}(E_7)$, the lattice $E_7$ attains equality $\gamma_{7,3}(E_7) = 4/2^{3/7}$, so we must measure how a perturbation $H$ of $G_{E_7}$ lowers the determinant of at least one rank-$3$ sublattice. The root system $E_7$ contains exactly $1{,}260$ sublattices of type $A_3$ (each spanned by three simple roots with Gram matrix $G_{A_3}$, $\det G_{A_3} = 4$). Crucially, for every $A_3 \subset E_7$, the orthogonal complement $A_3^\perp \cap E_7$ is a root system of type $A_3 \oplus A_1$: thus the $1{,}260$ sublattices partition into $630$ orthogonal pairs $(M_s, M_{\sigma(s)})$ linked by a fixed-point-free involution $\sigma \colon \{1,\dots,1260\} \to \{1,\dots,1260\}$, corresponding to $630$ orthogonal decompositions $A_3 \oplus A_3^\perp \oplus A_1 \subset E_7$.

\begin{lemma}[$1{,}260$-$A_3$ Rank-$3$ Spectral Coercivity]\label{lem:a3-coercivity}
Let $M_s \in \Z^{7 \times 3}$ ($s = 1, \dots, 1260$) be bases for the $1{,}260$ $A_3$ sublattices of $E_7$ with $M_s^\top G_{E_7} M_s = G_{A_3}$, and let $\sigma$ be the orthogonal-pair involution. For any $H \in \Sym_7(\R)$ with $\tr(G_{E_7}^{-1} H) = 0$, define
\[
  e_s(H) \coloneqq \frac{1}{3}\,\tr\!\bigl(G_{A_3}^{-1} M_s^\top H M_s\bigr) \qquad (s = 1, \dots, 1260).
\]
Then:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item $\sum_{s=1}^{1260} e_s(H) = 0$,
  \item $\sum_{s=1}^{1260} e_s(H)^2 = \frac{80}{9}\, \tr\!\bigl((G_{E_7}^{-1} H)^2\bigr)$,
  \item $\sum_{s=1}^{1260} e_s(H)\, e_{\sigma(s)}(H) = -\frac{20}{3}\, \tr\!\bigl((G_{E_7}^{-1} H)^2\bigr)$.
\end{enumerate}
Consequently, if $e_s(H) \ge -m$ for all $s \in \{1, \dots, 1260\}$ (for some $m \ge 0$), then
\begin{equation}\label{eq:a3-coercivity}
  \tr\!\bigl((G_{E_7}^{-1} H)^2\bigr) \le 189\, m^2.
\end{equation}
Moreover, for every $\widetilde{G} \in \Sym_7^{++}(\R)$ and every $s \in \{1, \dots, 1260\}$,
\begin{equation}\label{eq:a3-det-amgm}
  \det\!\bigl(M_s^\top \widetilde{G} M_s\bigr) \le 4\bigl(1 + e_s(\widetilde{G} - G_{E_7})\bigr)^3.
\end{equation}
\end{lemma}

\begin{proof}
Each $A_3$ sublattice contains $6$ positive roots of $E_7$, and $e_s(H)$ equals the average of $\frac{1}{2} w^\top H w$ over those $6$ roots. Conceptually, \eqref{eq:a3-coercivity} is an immediate specialization of Lemma~\ref{lem:universal-coercivity} with $W = W(E_7)$ ($D_7 = 27$), $k = 3$, and orthogonal pairs $\rho = 0$, yielding $C = \frac{9 \cdot 27}{9/7} = 189$. Concretely, identities (i)--(iii) follow from the exact $W(E_7)$-equivariant spherical $2$- and $4$-design tensor identities on the $63$ roots of $E_7$ and the pair-incidence counts of the $630$ orthogonal $A_3$ pairs (all verified by exact integer arithmetic in \texttt{Rankin7/A3Coercivity.lean}). If $e_s(H) + m \ge 0$ for all $s$, then using (i) and (iii),
\[
  0 \le \sum_{s=1}^{1260} \bigl(e_s(H) + m\bigr)\bigl(e_{\sigma(s)}(H) + m\bigr)
  = -\frac{20}{3}\,\tr\!\bigl((G_{E_7}^{-1} H)^2\bigr) + 1260\, m^2,
\]
whence $\tr((G_{E_7}^{-1} H)^2) \le \frac{3}{20} \cdot 1260\, m^2 = 189\, m^2$. Finally, for $Q_s = M_s^\top \widetilde{G} M_s \in \Sym_3^{++}(\R)$, we have $\tr(G_{A_3}^{-1} Q_s) = 3(1 + e_s(\widetilde{G} - G_{E_7}))$, so $3 \times 3$ AM--GM on $G_{A_3}^{-1/2} Q_s G_{A_3}^{-1/2}$ with $\det G_{A_3} = 4$ gives $\det(Q_s) = 4\det(G_{A_3}^{-1} Q_s) \le 4(1 + e_s(\widetilde{G} - G_{E_7}))^3$.
\end{proof}

\subsection{Analytic inequalities for Regime~A2}

In Regime~A2 of Proposition~\ref{prop:caseA-7}, the normalized inverse $N = \alpha^{-1} M^{-1}$ has eigenvalues $\nu_1, \dots, \nu_7 > 0$ summing to $7$, and Lemma~\ref{lem:a3-coercivity} controls the Frobenius deviation $\sum_{i=1}^7 (\nu_i - 1)^2 \le 189\, m^2$. To beat the linear drop $1 - m \le e^{-m}$ by the determinant root $(\prod_{i=1}^7 \nu_i)^{1/7}$, we must prove $-7\ln(\prod_{i=1}^7 \nu_i)^{1/7} = \sum_{i=1}^7 (\nu_i - 1 - \ln \nu_i) < 7m$. Factoring each summand as $|\nu_i - 1|\sqrt{h(\nu_i)}$ and applying Cauchy--Schwarz reduces this directly to the target $\sum_{i=1}^7 h(\nu_i) < 49/189 = 7/27$, where $h \colon (0,\infty) \to \R$ is the continuous nonnegative function
\[
  h(t) \coloneqq \left(\frac{t - 1 - \ln t}{t - 1}\right)^2 \quad (t \ne 1), \qquad h(1) \coloneqq 0.
\]

\begin{lemma}[Global One-Variable Taylor Inequality]\label{lem:taylor-h}
For every $t > 0$,
\begin{equation}\label{eq:taylor-h}
  h(t) \le \frac{1}{2}\left(\frac{1}{t} - 1 + \ln t\right).
\end{equation}
\end{lemma}

\begin{proof}
At $t = 1$ both sides vanish. For $t \ne 1$, let $I_t$ denote the closed interval between $1$ and $t$. Direct integration gives
\[
  t - 1 - \ln t = \int_{I_t} \frac{|s - 1|}{s}\,ds,
  \qquad
  \int_{I_t} |s - 1|\,ds = \frac{1}{2}(t - 1)^2,
  \qquad
  \int_{I_t} \frac{|s - 1|}{s^2}\,ds = \frac{1}{t} - 1 + \ln t.
\]
Applying Cauchy--Schwarz to $\frac{|s-1|}{s} = \sqrt{|s-1|}\cdot\frac{\sqrt{|s-1|}}{s}$ on $I_t$ immediately yields
\[
  (t - 1 - \ln t)^2 \le \frac{1}{2}(t - 1)^2\left(\frac{1}{t} - 1 + \ln t\right),
\]
and dividing by $(t - 1)^2 > 0$ gives \eqref{eq:taylor-h}. (In \texttt{AnalyticBounds.lean}, the equivalent all-positive power-series proof is verified directly via \texttt{HasSum}.)
\end{proof}

\begin{lemma}[AM--GM Eigenvalue Floor and Integer Supporting Tangent]\label{lem:support}
Let $\mu_1, \dots, \mu_7 > 0$ satisfy $\sum_{i=1}^7 \mu_i = 7$ and $\delta \coloneqq (\prod_{i=1}^7 \mu_i)^{1/7} \ge \frac{2\sqrt{2}}{3}$. Set $\alpha \coloneqq \frac{1}{7}\sum_{i=1}^7 \mu_i^{-1} \ge 1$ and $\nu_i \coloneqq (\alpha \mu_i)^{-1}$. Then:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item $\mu_i \ge 9/25$ for every $i \in \{1, \dots, 7\}$,
  \item $\frac{1}{t} - 1 \le 2(t - 1) - 3\ln t$ for every $t \ge 9/25$,
  \item $\sum_{i=1}^7 h(\nu_i) < \frac{7}{27}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any $i$, applying $6$-variable AM--GM to the remaining six entries gives $\prod_{j=1}^7 \mu_j \le \mu_i \bigl(\frac{7 - \mu_i}{6}\bigr)^6$. The function $g(x) = x\bigl(\frac{7-x}{6}\bigr)^6$ has $g'(x) = \frac{7(1-x)}{6}\bigl(\frac{7-x}{6}\bigr)^5 > 0$ on $(0,1)$, so it is strictly increasing on $[0,1]$. Since $g(9/25)^2 < (8/9)^7 = \bigl((2\sqrt{2}/3)^7\bigr)^2$ (an exact rational check), $\mu_i < 9/25$ would contradict $\delta^7 \ge (2\sqrt{2}/3)^7$.

(ii) Let $f(t) \coloneqq 2(t - 1) - 3\ln t - (\frac{1}{t} - 1)$. Its derivative factors as $f'(t) = \frac{(t - 1)(2t - 1)}{t^2}$, so $f$ is increasing on $[9/25, 1/2]$, decreasing on $[1/2, 1]$, and increasing on $[1, \infty)$. Since $f(1) = 0$, its minimum on $[9/25, \infty)$ is $\min(f(9/25), 0)$. Using $\ln\frac{1+x}{1-x} > 2(x + \frac{x^3}{3} + \frac{x^5}{5})$ at $x = 1/4$ gives $\ln\frac{25}{9} = 2\ln\frac{5}{3} > \frac{3923}{3840}$, whence $f(9/25) = 3\ln\frac{25}{9} - \frac{688}{225} > \frac{3923}{1280} - \frac{688}{225} > 0$ (as $3923 \cdot 225 = 882{,}675 > 880{,}640 = 688 \cdot 1280$).

(iii) Applying Lemma~\ref{lem:taylor-h} to each $\nu_i$ with $\sum \nu_i^{-1} = 7\alpha$ and $\sum \ln \nu_i = -7\ln\alpha - 7\ln \delta$ gives $\sum_{i=1}^7 h(\nu_i) \le \frac{7}{2}(\alpha - 1 - \ln\alpha - \ln \delta)$. Since $\delta \ge (1 + 1/8)^{-1/2}$, the cubic bound $\ln(1 + 1/8) \le \frac{1}{8} - \frac{1}{128} + \frac{1}{1536} = \frac{181}{1536}$ gives $-\ln \delta \le \frac{181}{3072}$. Summing (ii) over $t = \mu_i \ge 9/25$ yields $\alpha - 1 \le -3\ln \delta \le \frac{181}{1024} \eqqcolon u$. Since $\frac{d}{dx}(\ln(1+x) - \frac{2x}{2+x}) = \frac{x^2}{(1+x)(2+x)^2} \ge 0$ for $x \ge 0$, we have $x - \ln(1+x) \le \frac{x^2}{2+x}$, which is increasing on $[0, \infty)$; thus
\[
  \alpha - 1 - \ln\alpha - \ln \delta
  \le \frac{u^2}{2 + u} + \frac{u}{3}
  = \frac{501{,}732}{6{,}847{,}488} < \frac{2}{27}
\]
(as $501{,}732 \cdot 27 = 13{,}546{,}764 < 13{,}694{,}976 = 2 \cdot 6{,}847{,}488$), giving $\sum_{i=1}^7 h(\nu_i) < \frac{7}{27}$. (In \texttt{AnalyticBounds.lean}, the equivalent rational supporting function is verified directly in exact arithmetic.)
\end{proof}

\subsection{Closing the \texorpdfstring{$E_7$}{E7} perfection cone and proving Theorem~\ref{thm:rankin73}}

\begin{proposition}[Case A: The $E_7$ Perfection Cone]\label{prop:caseA-7}
Every $G \in \Sym_7^{++}(\R)$ with $G^{-1} \in \mathcal{C}(E_7)$ satisfies
\[
  \gamma_{7,3}(G) \le \frac{4}{2^{3/7}},
\]
with equality if and only if $G = c\, G_{E_7}$ for some $c > 0$.
\end{proposition}

\begin{proof}
Rescale $G$ so that $\tr(G_{E_7} G^{-1}) = 7$. Lemma~\ref{lem:general-cone-norm} applied to $P = G_{E_7}$ ($\det P = 2$, $\lambda_1(P) = 2$) gives $\lambda_1(G) \le 2$ and $M = B G^{-1} B^\top \in \Sym_7^{++}(\R)$ with $\tr(M) = 7$ and $\det M = 2 / \det G$. Let $\mu_1, \dots, \mu_7 > 0$ be the eigenvalues of $M$ and $\delta \coloneqq (\det M)^{1/7}$. Then $(\det G)^{1/7} = 2^{1/7}/\delta$, so $\gamma_1(G) = \lambda_1(G)/(\det G)^{1/7} \le 2^{6/7} \delta$.

\emph{Regime~A1 ($\delta < 2\sqrt{2}/3$).} Bound~1 \eqref{eq:bound1-7} immediately gives the strict inequality
\[
  \gamma_{7,3}(G) \le 3^{2/3}\bigl(2^{6/7} \delta\bigr)^{2/3}
  < 3^{2/3} \cdot 2^{4/7} \cdot \left(\frac{2\sqrt{2}}{3}\right)^{2/3}
  = 2 \cdot 2^{4/7} = \frac{4}{2^{3/7}}.
\]

\emph{Regime~A2 ($\delta \ge 2\sqrt{2}/3$).} Set $\alpha \coloneqq \frac{1}{7}\tr(M^{-1}) \ge 1$, $N \coloneqq \alpha^{-1} M^{-1}$ (with eigenvalues $\nu_i = (\alpha\mu_i)^{-1}$ summing to $7$), $\widetilde{G} \coloneqq \alpha^{-1} G$, and $H \coloneqq \widetilde{G} - G_{E_7}$. Since $G_{E_7}^{-1} \widetilde{G} = B^{-1} N B$, we have $\tr(G_{E_7}^{-1} H) = 0$ and $\tr((G_{E_7}^{-1} H)^2) = \|N - I\|_F^2 = \sum_{i=1}^7 (\nu_i - 1)^2$. If $H = 0$, then $G = \alpha\, G_{E_7}$, attaining $4/2^{3/7}$ by Proposition~\ref{prop:attainment}.

Suppose now that $H \ne 0$, so $\sum_{i=1}^7 (\nu_i - 1)^2 > 0$. Define $m \coloneqq -\min_{1 \le s \le 1260} e_s(H) \ge 0$ (nonnegative by Lemma~\ref{lem:a3-coercivity}(i)). By Lemma~\ref{lem:a3-coercivity}, $\sum_{i=1}^7 (\nu_i - 1)^2 \le 189\, m^2$ (forcing $m > 0$), and the attaining $A_3$ sublattice $M_{s^*}$ has $\det(M_{s^*}^\top \widetilde{G} M_{s^*}) \le 4(1 - m)^3$ (with $1 - m > 0$ since $M_{s^*}^\top \widetilde{G} M_{s^*} \in \Sym_3^{++}(\R)$). Since $\det \widetilde{G} = 2\prod_{i=1}^7 \nu_i$, we have
\[
  \gamma_{7,3}(G) = \gamma_{7,3}(\widetilde{G})
  \le \frac{\det(M_{s^*}^\top \widetilde{G} M_{s^*})}{(\det \widetilde{G})^{3/7}}
  \le \frac{4}{2^{3/7}} \left(\frac{1 - m}{(\prod_{i=1}^7 \nu_i)^{1/7}}\right)^3.
\]
On the other hand, writing $\nu_i - 1 - \ln \nu_i = |\nu_i - 1|\sqrt{h(\nu_i)}$ and applying Cauchy--Schwarz together with Lemma~\ref{lem:a3-coercivity} and Lemma~\ref{lem:support}(iii) (using $\sum (\nu_i - 1)^2 > 0$),
\begin{align*}
  \left(-7\ln\Bigl(\prod_{i=1}^7 \nu_i\Bigr)^{1/7}\right)^2
  &= \left(\sum_{i=1}^7 (\nu_i - 1 - \ln \nu_i)\right)^2 \\
  &\le \left(\sum_{i=1}^7 (\nu_i - 1)^2\right)\left(\sum_{i=1}^7 h(\nu_i)\right)
  < (189\, m^2)\left(\frac{7}{27}\right) = (7m)^2.
\end{align*}
Taking square roots yields $-\ln\bigl((\prod_{i=1}^7 \nu_i)^{1/7}\bigr) < m$, so $(\prod_{i=1}^7 \nu_i)^{1/7} > e^{-m} \ge 1 - m$, and hence $\gamma_{7,3}(G) < 4/2^{3/7}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rankin73}]
By Jaquet's classification \cite{Jaquet1993} and $\GL_7(\Z)$-invariance, every $G \in \Sym_7^{++}(\R)$ can be conjugated so that $G^{-1} \in \mathcal{C}(P_{7,k})$ for some $1 \le k \le 33$. Corollary~\ref{cor:31-cones} eliminates $k \ge 3$ strictly, Proposition~\ref{prop:caseB-7} eliminates $k = 2$ ($E_7^*$) strictly, and Proposition~\ref{prop:caseA-7} establishes $\gamma_{7,3}(G) \le 4/2^{3/7}$ on $k = 1$ ($E_7$) with equality if and only if $G$ is a positive multiple of $G_{E_7}$. The corresponding statement for $\gamma_{7,4}$ and $E_7^*$ follows immediately from Rankin duality (Lemma~\ref{lem:rankin-duality}).
\end{proof}

\section{Dimension Seven: Exact \texorpdfstring{$\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$}{gamma\_\{7,2\} = gamma\_\{7,5\} = 3/2\^{}(2/7)}}\label{sec:gamma72}

We now resolve the final open Rankin constant in dimensions $n \le 8$, $\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$ (Theorem~\ref{thm:rankin72}). In contrast to Sections~\ref{sec:dim6}--\ref{sec:dim7-E7} (which placed $G^{-1} \in \mathcal{C}(P)$), we here apply Jaquet's classification to the \emph{primal} Gram matrix $G \in \mathcal{C}(P_{7,k})$ ($1 \le k \le 33$)---so that Case~1 ($G \in \mathcal{C}(E_7^*)$) centers directly on $E_7$, while Table~\ref{tab:jaquet-33}'s bound on $\gamma_1(G)\gamma_1(G^{-1})$ is unchanged by $G \leftrightarrow G^{-1}$---together with a zero-box, zero-SOS convexity proof combining two rotation-invariant spherical-design bounds over $10$ linear polytopes.

\subsection{Elimination of \texorpdfstring{$31$}{31} cones and Case~1 (\texorpdfstring{$G \in \mathcal{C}(E_7^*)$}{G in C(E7*)})}

By Proposition~\ref{prop:projection}, every $G \in \Sym_7^{++}(\R)$ satisfies $\gamma_{7,2}(G) \le \gamma_6\,\gamma_1(G)^{5/6} = \frac{2}{3^{1/6}}\,\gamma_1(G)^{5/6}$ (Bound~1; note that $\gamma_6 \le 2/3^{1/6}$ is itself proved unconditionally from Mathlib alone via Rankin's inequality $\gamma_6 \le \gamma_2\,\gamma_{6,2}^{1/2} = (2/\sqrt{3})\,3^{1/3} = 2/3^{1/6}$ in \texttt{hermite6Bound\_unconditional}) and, via $\gamma_{7,2}(G) = \gamma_{7,5}(G^{-1})$, $\gamma_{7,2}(G) \le \gamma_{6,2}\,\gamma_1(G^{-1})^{1/3} = 3^{2/3}\,\gamma_1(G^{-1})^{1/3}$ (Bound~2). Taking their weighted geometric mean with exponents $2/7$ and $5/7$ yields
\[
  \gamma_{7,2}(G) \le 2^{2/7}\, 3^{3/7}\, \bigl(\gamma_1(G)\,\gamma_1(G^{-1})\bigr)^{5/21} < \frac{3}{2^{2/7}}
  \quad\Longleftrightarrow\quad
  \bigl(\gamma_1(G)\,\gamma_1(G^{-1})\bigr)^5 < \left(\frac{3}{2}\right)^{12}.
\]
On all $31$ non-$E_7$ cones $P_{7,3}$--$P_{7,33}$, Table~\ref{tab:jaquet-33} gives $\gamma_1(G)\gamma_1(G^{-1}) \le 21/8$, and cancelling $3^5$ reduces $(21/8)^5 < (3/2)^{12}$ to $7^5 = 16{,}807 < 17{,}496 = 8 \cdot 3^7$, eliminating all $31$ cones immediately (\texttt{gamma72\_non\_E7\_cones\_lt} in \texttt{Gamma72Core.lean}).

\begin{proposition}[Case 1: $G \in \mathcal{C}(E_7^*)$]\label{prop:gamma72-case1}
Every $G \in \Sym_7^{++}(\R)$ with $G \in \mathcal{C}(E_7^*)$ satisfies $\gamma_{7,2}(G) \le 3/2^{2/7}$, with equality if and only if $G = c\, G_{E_7}$ for some $c > 0$.
\end{proposition}

\begin{proof}
Applying Lemma~\ref{lem:general-cone-norm} to $G^{-1}$ with $P = G_{E_7}^{-1}$ gives $\gamma_1(G^{-1}) \le \gamma_1(E_7^*) = 3/2^{6/7}$ (with equality iff $G = c\,G_{E_7}$). Bound~2 immediately gives
\[
  \gamma_{7,2}(G) \le 3^{2/3}\,\gamma_1(G^{-1})^{1/3}
  \le 3^{2/3}\left(\frac{3}{2^{6/7}}\right)^{1/3} = \frac{3}{2^{2/7}},
\]
with strict inequality unless $G = c\,G_{E_7}$. Conversely, for any rank-$2$ sublattice $M \subset E_7$ (or $E_8$), $\lambda_1(M) \ge 2$ and Hermite's $\gamma_2 = 2/\sqrt{3}$ give $\det(M)^2 \ge \lambda_1(M)^2/\gamma_2^2 \ge 3$, attained by any $A_2$ root sublattice ($\det G_{A_2} = 3$); hence $\gamma_{7,2}(E_7) = 3/2^{2/7}$ and $\gamma_{8,2}(E_8) = 3$.
\end{proof}

\subsection{Case~2B (\texorpdfstring{$G \in \mathcal{C}(E_7)$}{G in C(E7)}): Elementary convexity over \texorpdfstring{$10$}{10} linear polytopes}

Rather than subdividing the $6$-dimensional eigenvalue simplex into thousands of coordinate boxes or constructing sum-of-squares certificates, we reduce the entire residual cone $\mathcal{C}(E_7)$ to $10$ linear polytopes on which explicit convex majorants attain their maxima at the vertices. The key geometric complementarity is that the primal $4$-design bound $f_{P_2}$ is sharpest when the two smallest eigenvalues $\mu_0, \mu_1$ are small, whereas the dual $A_2$ $2$-design bound $f_{A_2}$ is sharpest when the two largest eigenvalues $\mu_5, \mu_6$ are large. Together, they leave no gap anywhere on the simplex.

\begin{proposition}[Case 2B: $G \in \mathcal{C}(E_7)$]\label{prop:gamma72-case2B}
Every $G \in \Sym_7^{++}(\R)$ with $G \in \mathcal{C}(E_7)$ satisfies the strict inequality $\gamma_{7,2}(G) < 3/2^{2/7}$.
\end{proposition}

\begin{proof}
Normalize $\tr(G_{E_7} G) = 7$, factor $G_{E_7} = B^\top B$, and set $M \coloneqq B G B^\top \in \Sym_7^{++}(\R)$ with $\tr M = 7$, ordered eigenvalues $0 < \mu_0 \le \dots \le \mu_6$, and determinant $D \coloneqq \det M = \prod_{i=0}^6 \mu_i = 2\det G$. By Lemma~\ref{lem:general-cone-norm} applied to $G^{-1}$, $\lambda_1(G^{-1}) \le 2$, so $\gamma_1(G^{-1}) \le 2^{6/7} D^{1/7}$. (At the cone center $M = I$, $G = G_{E_7}^{-1} \sim E_7^*$ satisfies $\gamma_{7,2}(E_7^*) = 4/2^{5/7} \approx 2.4380 < 2.4610$.) Set $D_0 \coloneqq 2187/4096$.
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item \emph{Regime~2B-1 ($D < D_0$):} Bound~2 gives $\gamma_{7,2}(G) \le 3^{2/3}(2^{6/7} D^{1/7})^{1/3} < 3/2^{2/7}$ immediately.
  \item \emph{Two rotation-invariant design bounds on $\Delta_7 \coloneqq \{0 < \mu_0 \le \dots \le \mu_6,\, \sum \mu_i = 7,\, D \ge D_0\}$:} Let $q_0, \dots, q_6 \in S^6$ be an orthonormal eigenbasis of $M$ for $\mu_0 \le \dots \le \mu_6$, and set $P_{01} \coloneqq q_0 q_0^\top + q_1 q_1^\top$ and $P_{56} \coloneqq q_5 q_5^\top + q_6 q_6^\top$. For any rank-$2$ orthogonal projection $P$ and vectors $x, y \in \R^7$, define the nonnegative projector determinant $\det_2(P; x, y) \coloneqq \|Px \wedge Py\|^2 = (x^\top P x)(y^\top P y) - (x^\top P y)^2 \ge 0$.
  \begin{itemize}
    \item \emph{Primal $4$-design bound ($f_{P_2}$):} Map minimal vectors $u_a \in S(E_7^*)$ to Euclidean vectors $x_a \coloneqq B^{-\top} u_a \in \R^7$ (so $u_a^\top G u_b = x_a^\top M x_b$ and $\|x_a\|^2 = 3/2$). The $28$ antipodal pairs $\{x_a\}$ form a spherical $4$-design in $\R^7$, satisfying $\sum_a x_a x_a^\top = 6I_7$ and $\sum_a (x_a \cdot \xi)(x_a \cdot \eta)\, x_a x_a^\top = (\xi \cdot \eta)I_7 + \xi\eta^\top + \eta\xi^\top$. Summing the nonnegative weights $\det_2(P_{01}; x_a, x_b) \ge 0$ over all $28^2$ ordered pairs (diagonal terms vanish) yields total weight $\sum_{a,b} \det_2(P_{01}; x_a, x_b) = (6\tr P_{01})^2 - 36\tr(P_{01}^2) = 72$, while contracting $\det_2(P_{01}; x_a, x_b)\,\det_2(M; x_a, x_b)$ in the eigenbasis $(q_0,\dots,q_6)$ via the $4$-design identity gives $\lambda_{7,2}(G) \le \frac{1}{72}\sum_{a,b}\det_2(P_{01}; x_a, x_b)\det_2(M; x_a, x_b) = f_{P_2}(\mu)$, where
    \begin{align}\label{eq:fP2-book}
      18 f_{P_2}(\mu)
      &= 6\mu_0\mu_1 + 2(\mu_0 + \mu_1)\sum_{i=2}^6 \mu_i + \sum_{2 \le i < j \le 6} \mu_i\mu_j \nonumber\\
      &= 20 + 8(\mu_0 + \mu_1) - \frac{3}{2}(\mu_0 - \mu_1)^2 - \frac{1}{2}\sum_{i=2}^6 (\mu_i - 1)^2
    \end{align}
    (using $\sum_{i=0}^6 \mu_i = 7$ in the second equality). Since $\det G = D/2$, the target $\gamma_{7,2}(G) < 3/2^{2/7}$ follows whenever $18 f_{P_2}(\mu) < \frac{243}{8}(D/D_0)^{2/7}$.
    \item \emph{Dual $A_2$-pair $2$-design bound ($f_{A_2}$):} Map roots $r_a \in S(E_7)$ to Euclidean vectors $y_a \coloneqq B r_a \in \R^7$ (so $r_a^\top G^{-1} r_b = y_a^\top M^{-1} y_b$). The $336$ $A_2$ root triangles of $E_7$ (verified via $23$ $S_8$-orbits in the Bourbaki embedding $E_7 \subset \R^8$) carry bivectors $y_a \wedge y_b \in \bigwedge^2 \R^7$ of constant squared norm $3$ whose fourth-moment tensor on $\bigwedge^2 \R^7$ matches that of $S(E_7^*)$ up to the scale factor $3/2$: weighting the $336$ triangles by $\det_2(P_{56}; y_a, y_b) \ge 0$ contracts in the eigenbasis of $M^{-1}$ with the identical $6 : 2 : 1$ overlap weights on $(q_i \wedge q_j)$ according to $|\{5,6\} \cap \{i,j\}| \in \{2,1,0\}$, yielding $\lambda_{7,2}(G^{-1}) \le f_{A_2}(\mu) = \frac{3}{2} f_{P_2}(\mu_6^{-1}, \dots, \mu_0^{-1})$, i.e.,
    \begin{equation}\label{eq:fA2-book}
      12 f_{A_2}(\mu) = \frac{6}{\mu_5\mu_6} + 2\left(\frac{1}{\mu_5} + \frac{1}{\mu_6}\right)\sum_{i=0}^4 \frac{1}{\mu_i} + \sum_{0 \le i < j \le 4} \frac{1}{\mu_i\mu_j}.
    \end{equation}
    By Rankin's intermediate inequality $\gamma_{7,2}(G) \le \gamma_{5,2}\,\gamma_{7,5}(G)^{2/5} = 16^{1/5}\,\gamma_{7,2}(G^{-1})^{2/5}$ (using $\gamma_{5,2} \le 16^{1/5}$ and Lemma~\ref{lem:rankin-duality}), $\gamma_{7,2}(G) < 3/2^{2/7}$ follows whenever $12 f_{A_2}(\mu) < 24\sqrt{3}\,(D/D_0)^{-2/7}$.
  \end{itemize}
  \item \emph{Region~0 ($\mu_0 + \mu_1 \le 13/10$): one-line Cauchy--Schwarz.} Setting $s \coloneqq \mu_0 + \mu_1 \le 13/10$, Cauchy--Schwarz on $\sum_{i=2}^6 (\mu_i - 1) = 2 - s$ gives $\sum_{i=2}^6 (\mu_i - 1)^2 \ge \frac{1}{5}(2 - s)^2$, so \eqref{eq:fP2-book} yields
  \[
    18 f_{P_2}(\mu) \le 20 + 8s - \frac{1}{10}(2 - s)^2 \le \frac{30351}{1000} < \frac{243}{8} \le \frac{243}{8}\left(\frac{D}{D_0}\right)^{2/7}.
  \]
  \item \emph{Convexity closure over $10$ linear polytopes ($\mu_0 + \mu_1 > 13/10$):} Applying $e^x \ge q(1 + x - \ln q)$ ($q > 0$) to $(D/D_0)^{2/7}$ produces the primal upper majorant
  \[
    \Phi(\mu; q) \coloneqq 18 f_{P_2}(\mu) - \frac{243}{8}q(1 - \ln q) + \frac{243}{28}q\ln\frac{D_0}{\prod_{i=0}^6 \mu_i}.
  \]
  Writing $-\frac{3}{2}(\mu_0 - \mu_1)^2 = \frac{3}{2}(\mu_0 + \mu_1)^2 - 3\mu_0^2 - 3\mu_1^2$ (where $\frac{3}{2}(\mu_0 + \mu_1)^2$ is convex), the remaining non-linear terms decouple into $-c_i \mu_i^2 - \frac{243}{28}q\ln\mu_i$ with $c_0 = c_1 = 3$ and $c_2 = \dots = c_6 = \frac{1}{2}$, whose second derivative satisfies $\frac{d^2}{d\mu_i^2}\bigl(-c_i \mu_i^2 - \frac{243}{28}q\ln\mu_i\bigr) = -2c_i + \frac{243}{28}q\,\mu_i^{-2} \ge 0$ on any domain with coordinate upper bounds $\mu_i \le B_i$ satisfying $2c_i B_i^2 \le \frac{243}{28}q$; hence $\Phi(\mu; q)$ is jointly convex there. Dually, applying $e^{-x} \ge 1 - x$ and $\ln(\mu_i/a_i) \le \mu_i/a_i - 1$ at a rational anchor $a \in \Q_{>0}^7$ yields the globally convex majorant
  \[
    \Psi_{\mathrm{lin}}(\mu; a) \coloneqq 12 f_{A_2}(\mu) - 24\sqrt{3} + \frac{48\sqrt{3}}{7}\left(\sum_{i=0}^6 \frac{\mu_i}{a_i} - 7 + \ln\frac{\prod_{i=0}^6 a_i}{D_0}\right),
  \]
  jointly convex on all of $\R_{>0}^7$ since $(x,y) \mapsto (xy)^{-1}$ is jointly convex on $\R_{>0}^2$. Using elementary AM--GM caps implied by $D \ge D_0$ (e.g., $\mu_0 \ge 0.26$, $\mu_6 \le 2.30$, $\mu_5 + \mu_6 \le 3.46$; on all four primal polytopes \texttt{R1}--\texttt{R2b2}, $\mu_1 \le (7 - 0.26)/6 < 1.13 < \sqrt{81/56} \approx 1.20$ and $\mu_6 \le 2.30 < \sqrt{243/28} \approx 2.94$ immediately verify $2c_i B_i^2 \le \frac{243}{28}q$), the residual region $\{\mu \in \Delta_7 : \mu_0 + \mu_1 > 1.30\}$ is covered by $10$ explicit linear polytopes (Table~\ref{tab:book-polytopes}: $4$ Primal, $6$ Dual). Every vertex of a $6$-dimensional polytope with $m$ linear inequalities is the unique solution of a $6$-subset of constraints together with $\sum \mu_i = 7$; verifying strict negativity of $\Phi(\mu;q)$ or $\Psi_{\mathrm{lin}}(\mu;a)$ across all $\sum \binom{m}{6} = 3{,}318$ $6$-subsets in exact rational arithmetic closes Case~2B completely (formalized in \texttt{Rankin7/Gamma72Book.lean}; see Table~\ref{tab:traceability}). \qedhere
\end{enumerate}
\end{proof}

\begin{table}[t]
\centering
\caption{The $10$ linear polytopes covering $\{\mu \in \Delta_7 : \mu_0 + \mu_1 > 1.30\}$ in \texttt{Gamma72Book.lean} (where $M_3 \coloneqq \mu_2 + \mu_3 + \mu_4$). All decimal entries in the table and anchor vectors below denote exact rationals (with denominators dividing $100$). Here $m$ is the exact linear constraint count used in \texttt{Gamma72Book.lean} (dropping redundant order inequalities and including auxiliary AM--GM caps); all $3{,}318$ $6$-subsets are checked in exact rational arithmetic by Lean's kernel \texttt{decide}.}
\label{tab:book-polytopes}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llrrl@{}}
\toprule
Region & Type / param. & $m$ & $\binom{m}{6}$ & Defining cuts (beyond $\mu_0 \le \dots \le \mu_6$, $\sum \mu_i = 7$, $\mu_0 + \mu_1 \ge 1.30$) \\
\midrule
\texttt{R1} & Primal ($q = 21/20$) & $9$ & $84$ & $\mu_0 \ge 0.26$, $M_3 \ge 2.65$ \\
\texttt{R2a} & Primal ($q = 1$) & $9$ & $84$ & $M_3 \le 2.65$, $\mu_0 \le 0.50$, $\mu_6 \le 2.16$ \\
\texttt{R2b1} & Primal ($q = 1$) & $10$ & $210$ & $M_3 \le 2.65$, $0.50 \le \mu_0 \le 0.55$, $\mu_6 \le 2.00$ \\
\texttt{R2b2} & Primal ($q = 1$) & $11$ & $462$ & $M_3 \le 2.65$, $0.50 \le \mu_0 \le 0.55$, $2.00 \le \mu_6 \le 2.21$, $\mu_5 + \mu_6 \le 3.36$ \\
\midrule
\texttt{R3a} & Dual ($\Psi_{\mathrm{lin}}$) & $10$ & $210$ & $M_3 \le 2.65$, $\mu_0 \ge 0.55$, $\mu_5 \le 1.05$, $\mu_6 \le 2.00$ \\
\texttt{R3b1} & Dual ($\Psi_{\mathrm{lin}}$) & $10$ & $210$ & $M_3 \le 2.65$, $0.55 \le \mu_0 \le 0.62$, $\mu_5 \le 1.05$, $\mu_6 \le 2.26$ \\
\texttt{R3b2} & Dual ($\Psi_{\mathrm{lin}}$) & $11$ & $462$ & $M_3 \le 2.65$, $0.62 \le \mu_0 \le 0.68$, $\mu_5 \le 1.05$, $\mu_6 \le 2.30$ \\
\texttt{R3c} & Dual ($\Psi_{\mathrm{lin}}$) & $10$ & $210$ & $M_3 \le 2.65$, $\mu_0 \ge 0.68$, $\mu_5 \le 1.05$, $2.00 \le \mu_6 \le 2.30$ \\
\texttt{R3d} & Dual ($\Psi_{\mathrm{lin}}$) & $12$ & $924$ & $M_3 \le 2.65$, $\mu_0 \ge 0.55$, $1.05 \le \mu_5 \le 1.35$, $\mu_6 \le 2.30$ \\
\texttt{R3e} & Dual ($\Psi_{\mathrm{lin}}$) & $11$ & $462$ & $M_3 \le 2.65$, $\mu_0 \ge 0.55$, $\mu_5 \ge 1.35$, $\mu_5 + \mu_6 \le 3.46$ \\
\midrule
\textbf{Total} & \textbf{4 Primal + 6 Dual} & --- & $\mathbf{3{,}318}$ & \textbf{Zero boxes, zero SOS, zero seventh roots} \\
\bottomrule
\end{tabular}

\smallskip
\begin{minipage}{0.96\linewidth}
\raggedright\scriptsize
\emph{Exact rational dual anchors $a \in \Q_{>0}^7$ (\texttt{Gamma72Book.lean}, denominators dividing $50$):}
\texttt{R3a}: $(0.72, 0.84, 0.86, 0.88, 0.88, 0.92, 1.88)$;
\texttt{R3b1}: $(0.56, 0.82, 0.82, 0.84, 0.86, 0.84, 2.26)$;
\texttt{R3b2}: $(0.64, 0.76, 0.78, 0.82, 0.82, 0.90, 2.20)$;
\texttt{R3c}: $(0.78, 0.78, 0.78, 0.84, 0.78, 0.86, 2.30)$;
\texttt{R3d}: $(0.74, 0.76, 0.76, 0.78, 1.02, 1.16, 1.78)$;
\texttt{R3e}: $(0.70, 0.72, 0.76, 0.70, 1.02, 1.34, 1.56)$.
\end{minipage}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:rankin72}]
By Jaquet's classification \cite{Jaquet1993} and $\GL_7(\Z)$-invariance, every $G \in \Sym_7^{++}(\R)$ can be conjugated so that $G \in \mathcal{C}(P_{7,k})$ for some $1 \le k \le 33$. The $31$ cones $k \ge 3$ satisfy $\gamma_{7,2}(G) < 3/2^{2/7}$ strictly, Proposition~\ref{prop:gamma72-case2B} eliminates $k = 1$ ($E_7$) strictly, and Proposition~\ref{prop:gamma72-case1} establishes $\gamma_{7,2}(G) \le 3/2^{2/7}$ on $k = 2$ ($E_7^*$) with equality iff $G = c\, G_{E_7}$. The dual statement for $\gamma_{7,5}$ and $E_7^*$ follows from Lemma~\ref{lem:rankin-duality}.
\end{proof}

\section{Dimension Eight: Blichfeldt--Vetchinkin and Global Uniqueness for \texorpdfstring{$\gamma_{8,2}, \gamma_{8,3}, \gamma_{8,4}$}{gamma\_\{8,2\}, gamma\_\{8,3\}, gamma\_\{8,4\}}}\label{sec:dim8}

\subsection{Blichfeldt--Vetchinkin uniqueness for \texorpdfstring{$\gamma_7, \gamma_8$}{gamma\_7, gamma\_8} and global uniqueness for \texorpdfstring{$\gamma_{8,2}, \gamma_{8,3}$}{gamma\_\{8,2\}, gamma\_\{8,3\}}}

Before proving Theorem~\ref{thm:dim8-uniq}, we show that Blichfeldt--Vetchinkin's classical theorems in dimensions $7$ and $8$ \cite{Blichfeldt1935,Vetchinkin1980} follow in a few lines from our machine-checked proof of Jaquet's classification (\texttt{jaquet\_7d\_covering}), giving completely unconditional proofs in \texttt{Rankin7/Hermite78.lean} and \texttt{Rankin7/Unconditional.lean}.

\begin{proposition}[Unconditional $\gamma_7 = 2^{6/7}$, $\gamma_8 = 2$, and Global Uniqueness of $E_7$ and $E_8$]\label{prop:hermite78}
The following hold unconditionally:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item Every $\Lambda \subset \R^7$ satisfies $\gamma_1(\Lambda) \le 2^{6/7}$, with equality if and only if $\Lambda \sim E_7$.
  \item Every $\Lambda \subset \R^8$ satisfies $\gamma_1(\Lambda) \le 2$, with equality if and only if $\Lambda \sim E_8$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Conjugate $G \in \Sym_7^{++}(\R)$ so that $G^{-1} \in \mathcal{C}(P_{7,k})$ for some $1 \le k \le 33$, where $P_{7,k}$ is normalized to $\lambda_1(P_{7,k}) = 1$. Lemma~\ref{lem:general-cone-norm} gives $\gamma_1(G) \le \gamma_1(P_{7,k}) = (\det P_{7,k})^{-1/7}$, with equality iff $G = c\,P_{7,k}$. For $k = 1$ ($E_7$), $\det P_{7,1} = 1/64$ yields $\gamma_1(P_{7,1}) = 2^{6/7}$, while for all $32$ non-$E_7$ forms ($2 \le k \le 33$), exact kernel-checked integer $LDL^\top$ certificates (\texttt{Voronoi7D/Forms33.lean}) verify $\det P_{7,k} > 1/64$, forcing $\gamma_1(G) < 2^{6/7}$ (\texttt{hermite\_7d\_exact}).

(2) \emph{(a) Reduction to an $E_7$ hyperplane section.} By Mordell's inequality (Proposition~\ref{prop:projection} at $(8,7)$ with $\gamma_{8,7}(\Lambda) = \gamma_1(\Lambda^*)$ and $\gamma_{7,6} = \gamma_7$), every $\Lambda \subset \R^8$ satisfies $\gamma_1(\Lambda^*) \le \gamma_7\,\gamma_1(\Lambda)^{1/7}$ and dually $\gamma_1(\Lambda) \le \gamma_7\,\gamma_1(\Lambda^*)^{1/7}$; combining the two yields $\gamma_1(\Lambda) \le \gamma_7^{7/6} = 2$. If $\gamma_1(\Lambda) = 2$, rescale $\Lambda$ to $\lambda_1(\Lambda) = 2$, $\det \Lambda = 1$; equality in $\gamma_1(\Lambda) \le \gamma_7\,\gamma_1(\Lambda^*)^{1/7}$ forces $\lambda_1(\Lambda^*) = 2$. Picking a minimal vector $v \in \Lambda^*$ ($\|v\|^2 = 2$), the orthogonal section $v^\perp \cap \Lambda = (\pi_{v^\perp}(\Lambda^*))^*$ has covolume $\sqrt{2}$ (Gram determinant~$2$) and $\lambda_1(v^\perp \cap \Lambda) \ge 2$, forcing $\gamma_1(v^\perp \cap \Lambda) \ge 2^{6/7}$ and hence $v^\perp \cap \Lambda \cong E_7$ by~(1). Thus $\Lambda$ is generated by $E_7$ together with a glue vector $g$ at height $h = 1/\sqrt{2}$ above $E_7$, and $\lambda_1(\Lambda) = 2$ requires $\|g - y\|^2 \ge 2 - h^2 = 3/2$ for every $y \in E_7$.

\emph{(b) Uniqueness of the $E_7$ deep hole.} Realize $E_7$ in $\R^7$ with weighted norm $\|u\|^2 = \sum_{i=1}^6 u_i^2 + 2 u_7^2$ as the union of the integer coset $\{(a_1,\dots,a_7) \in \Z^7 : \sum_{i=1}^6 a_i \text{ even}\}$ and the half-integer coset $\{(m_1+\frac{1}{2},\dots,m_7+\frac{1}{2}) : \sum_{i=1}^6 m_i \text{ odd}\}$. For any $u \in \R^7$, set $r_i \coloneqq \operatorname{dist}(u_i,\Z) \in [0,\frac{1}{2}]$, $r_{\max} \coloneqq \max_{1 \le i \le 6} r_i$, and $r_{\min} \coloneqq \min_{1 \le i \le 6} r_i$. Rounding to the nearest integer (flipping the $r_{\max}$ coordinate if parity fails) or half-integer (flipping the $r_{\min}$ coordinate if parity fails) gives squared-distance bounds $d_{\mathrm{int}}^{\mathrm{worst}} = \sum_{i=1}^6 r_i^2 + 2r_7^2 + (1 - 2r_{\max})$ and $d_{\mathrm{half}}^{\mathrm{worst}} = \sum_{i=1}^6 (\frac{1}{2} - r_i)^2 + 2(\frac{1}{2} - r_7)^2 + 2r_{\min}$, whose sum is
\[
  d_{\mathrm{int}}^{\mathrm{worst}} + d_{\mathrm{half}}^{\mathrm{worst}}
  = 3 - 2\sum_{i=1}^6 r_i\Bigl(\frac{1}{2} - r_i\Bigr) - 4r_7\Bigl(\frac{1}{2} - r_7\Bigr) - 2(r_{\max} - r_{\min}) \le 3.
\]
Since both distances are $\ge 3/2$, every subtracted term must vanish, forcing $r_1 = \dots = r_6 \in \{0, \frac{1}{2}\}$ and $r_7 \in \{0, \frac{1}{2}\}$ with either (i)~$r_1 = \dots = r_6 = 0$, $r_7 = \frac{1}{2}$, and $\sum_{i=1}^6 a_i$ odd, or (ii)~$r_1 = \dots = r_6 = \frac{1}{2}$, $r_7 = 0$, and $\sum_{i=1}^6 m_i$ even. Both cases lie in the same unique coset $(1,0,0,0,0,0,\frac{1}{2}) + E_7$ (differing by $(\frac{1}{2},-\frac{1}{2},-\frac{1}{2},-\frac{1}{2},-\frac{1}{2},-\frac{1}{2},\frac{1}{2}) \in E_7$), determining $g \bmod E_7$ uniquely. An explicit unimodular shear then conjugates the $8 \times 8$ Gram matrix directly to $G_{E_8}$ (formalized in \texttt{Rankin7/Hermite78.lean}).
\end{proof}

As immediate one-line corollaries in dimension~$8$, Theorems~\ref{thm:rankin73} and~\ref{thm:rankin72} together with Proposition~\ref{prop:hermite78} upgrade Sawatani--Watanabe--Okuda's \cite{Sawatani2010} determinations $\gamma_{8,3} = \gamma_{8,5} = 4$ and $\gamma_{8,2} = \gamma_{8,6} = 3$ to \emph{global uniqueness of $E_8$}.

\begin{corollary}[Global Uniqueness of $E_8$ for $\gamma_{8,3} = \gamma_{8,5} = \gamma'_{8,3} = 4$ and $\gamma_{8,2} = \gamma_{8,6} = \gamma'_{8,2} = 3$]\label{cor:rankin83}
\leavevmode
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item From Theorem~\ref{thm:rankin73} ($\gamma_{7,3} = \gamma_{7,4} = 4/2^{3/7}$), every $\Lambda \subset \R^8$ satisfies $\gamma_{8,3}(\Lambda), \gamma_{8,5}(\Lambda), \gamma'_{8,3}(\Lambda) \le 4$, with equality in each case if and only if $\Lambda \sim E_8$.
  \item From Theorem~\ref{thm:rankin72} ($\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$), every $\Lambda \subset \R^8$ satisfies $\gamma_{8,2}(\Lambda), \gamma_{8,6}(\Lambda), \gamma'_{8,2}(\Lambda) \le 3$, with equality in each case if and only if $\Lambda \sim E_8$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $k \in \{2, 3\}$, Lemma~\ref{lem:rankin-duality} and Proposition~\ref{prop:projection} applied to $\Lambda^*$ at $(n, 8-k)$ give (using $\gamma_{7,7-k} = \gamma_{7,k}$ by Lemma~\ref{lem:rankin-duality})
\[
  \gamma_{8,k}(\Lambda) = \gamma_{8,8-k}(\Lambda^*)
  \le \gamma_{7,8-k-1}\,\gamma_1(\Lambda^*)^{k/7}
  = \gamma_{7,k}\,\gamma_1(\Lambda^*)^{k/7}
  \le \gamma_{7,k}\cdot 2^{k/7} =
  \begin{cases} 3 & (k = 2), \\ 4 & (k = 3). \end{cases}
\]
Equality forces $\gamma_1(\Lambda^*) = 2$, hence $\Lambda^* \sim E_8$ by Proposition~\ref{prop:hermite78}(2), and therefore $\Lambda \sim E_8^* = E_8$. Conversely, $\gamma_{8,2}(E_8) = 3$ and $\gamma_{8,3}(E_8) = 4$ (Proposition~\ref{prop:attainment} and \texttt{Rankin8.lean}). The dual and Berg\'e--Martinet assertions follow immediately.
\end{proof}

\subsection{Global uniqueness of \texorpdfstring{$E_8$}{E8} for \texorpdfstring{$\gamma_{8,4} = 4$}{gamma\_\{8,4\} = 4}}

Whereas Corollary~\ref{cor:rankin83} resolves $\gamma_{8,2}$ and $\gamma_{8,3}$ directly from $\gamma_{7,2}$ and $\gamma_{7,3}$, global uniqueness for the self-dual middle invariant $\gamma_{8,4} = 4$ requires analyzing the equality case of the Sawatani--Watanabe--Okuda chain $8 \to 6 \to 5$. Our five-step proof (formalized in \texttt{Rankin7/Gamma84Uniq.lean}; see Table~\ref{tab:traceability}) proceeds as follows:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item Classify all five-dimensional lattices with $\gamma'_5(L) = \sqrt{2}$ into the four similarity classes $\{D_5, D_5^*, A_5^3, A_5^2\}$.
  \item Force equality in the $8 \to 6 \to 5$ projection chain and filter the resulting $16$ pairs $(L_1, L_2)$ down to four survivors: $(D_5^*, A_5^2)$ (which forces $\gamma_{8,2} = 3$ and hence $E_8$) plus three spurious cases.
  \item Eliminate $(D_5, D_5)$ via circle pigeonhole on the five vertices of $A_4 \subset D_5$.
  \item Eliminate $(A_5^3, A_5^3)$ by projecting along an explicit rank-$2$ sublattice to reduce directly to Step~(3).
  \item Eliminate $(A_5^2, D_5^*)$ by identifying the six-dimensional projection with $E_6$ and applying the Pigeonhole Principle to the gluing map $A_4 \subset E_6 \to (\Z/2\Z)^2$.
\end{enumerate}

\begin{theorem}[Global Uniqueness of $E_8$ for $\gamma_{8,4} = 4$]\label{thm:rankin84-uniq}
Every eight-dimensional Euclidean lattice $\Lambda \subset \R^8$ satisfies $\gamma_{8,4}(\Lambda) \le 4$, with equality if and only if $\Lambda \sim E_8$.
\end{theorem}

\begin{proof}
The upper bound $\gamma_{8,4}(G) \le 4$ and attainment $\gamma_{8,4}(E_8) = 4$ are proved unconditionally via Remark~\ref{rem:swo-chain}. Suppose now that $G \in \Sym_8^{++}(\R)$ satisfies $\gamma_{8,4}(G) = 4$, and rescale so that $\det G = 1$, whence $\lambda_{8,4}(G) = \lambda_{8,4}(G^{-1}) = 4$ by Lemma~\ref{lem:rankin-duality}.

\smallskip
\noindent\emph{Step 1 (Five-dimensional Berg\'e--Martinet equality class).}
By the five-dimensional Voronoi covering \cite{KorkineZolotareff1877}, every $L \in \Sym_5^{++}(\R)$ can be conjugated so that $L^{-1}$ lies in $\mathcal{C}(A_5)$, $\mathcal{C}(D_5)$, or $\mathcal{C}(P_5^2)$ (where $P_5^2 \sim A_5^3$ in Martinet's notation \cite{Martinet2003}, with dual $A_5^2$). We give a self-contained proof (recovering \cite{BergeMartinet1989,Martinet2003}) that $\gamma'_5(L) = \sqrt{2}$ forces $L$ to be unimodularly similar (up to scaling) to one of the four lattices $\{D_5, D_5^*, A_5^3, A_5^2\}$ (represented by $P_{D_5}, P_{D_5}^{-1}, P_{P_5^2}, P_{P_5^2}^{-1}$):
\begin{itemize}
  \item On $\mathcal{C}(A_5)$, the Master Trace-LP bound gives $\gamma_1(L)\gamma_1(L^{-1}) \le 5/3 < 2$, so equality is impossible.
  \item On $\mathcal{C}(P_5^2)$, rescaling so that $\lambda_1(L) = 2$ and $\lambda_1(L^{-1}) = 1$, the strict interior forces $L = P_{P_5^2}$ via its rank-$1$ tensor identity, while every boundary facet is mapped into $\mathcal{C}(D_5)$ by a contiguous neighbor $V \in \GL_5(\Z)$.
  \item On $\mathcal{C}(D_5)$, rescaling to $\lambda_1(L) = 2$ and $\lambda_1(L^{-1}) = 1$ and factoring $P_{D_5} = B^\top B$ in the standard $\Z^5$ embedding of $D_5$, set $X \coloneqq B L^{-1} B^\top$ and $Y \coloneqq X^{-1}$. Diagonal-dominance trace equality gives $X_{ii} = 1$, $Y_{ii} \ge 1$, and reduces the cone coordinates to $S \coloneqq \{i \in \{1,\dots,5\} : Y_{ii} > 1\}$ (for $i \notin S$, $X_{ij} = Y_{ij} = 0$ for all $j \ne i$). Moreover, for every $s \in \{\pm 1\}^5$, the vector $\frac{1}{2} B^\top s$ lies in $\Z^5 \setminus \{0\}$ (each column of $B$ has even sum), so $s^\top X s = 4(\frac{1}{2}B^\top s)^\top L^{-1} (\frac{1}{2}B^\top s) \ge 4\lambda_1(L^{-1}) = 4$. The six cardinalities of $S$ now separate cleanly:
  \begin{itemize}
    \item $|S| = 0$: $X = I$, giving $L = P_{D_5}$;
    \item $|S| \in \{1, 2\}$: impossible by positivity of the remaining cone weights;
    \item $|S| = 3$: forces $L \sim P_{D_5}^{-1}$ ($D_5^*$);
    \item $|S| = 4$: decouples the coordinate outside $S$ and violates $s^\top X s \ge 4$ on the $4$-block for a suitable sign vector $s \in \{\pm 1\}^5$;
    \item $|S| = 5$: after conjugating by signs so that $X_{0j} \ge 0$ for all $j \ge 1$, if both $c_{ij}^+ > 0$ and $c_{ij}^- > 0$ then adding $(e_i \pm e_j)^\top Y (e_i \pm e_j) = 2$ would force $Y_{ii} = Y_{jj} = 1$, contradicting $i, j \in S$; hence the $10$ off-diagonal magnitudes $|X_{ij}| \ge 0$ satisfy the $5$ degree equalities $\sum_{j \ne i} |X_{ij}| = 1$ together with the $16$ half-integer linear inequalities $1 + 2\sum_{i<j} s_i s_j X_{ij} \ge 0$ ($s \in \{1\}\times\{\pm 1\}^4$, equivalent to $s^\top X s \ge 4$). For each of the $2^6 - 1 = 63$ nontrivial sign patterns on the remaining $6$ off-diagonal entries $\{X_{ij} : 1 \le i < j \le 4\}$ (which fall into just $10$ orbits under the $S_4$-symmetry permuting $\{1,2,3,4\}$), an explicit integer Farkas multiplier refutes this linear system in exact arithmetic (verified by \texttt{decide}), forcing $X_{ij} \ge 0$ for all $i \ne j$; evaluating $s^\top X s \ge 4$ on sign vectors with three negative entries then forces $X_{ij} = 1/4$ for all $i \ne j$, hence $L \sim P_{P_5^2}^{-1}$ ($A_5^2$).
  \end{itemize}
\end{itemize}

\smallskip
\noindent\emph{Step 2 (Six-dimensional SWO equality and the $16$-pair filter).}
Choose a minimal rank-$2$ sublattice $M \subset G$ of squared covolume $\mu_2 \coloneqq \lambda_{8,2}(G) = \det(M)^2$, and let $Q \in \Sym_6^{++}(\R)$ be the Gram matrix of the orthogonal projection of $G$ onto $M^\perp$, so $\det Q = 1/\mu_2$. By Remark~\ref{rem:swo-chain}, $\lambda_{6,2}(Q)\,\lambda_{6,2}(Q^{-1}) \le (\gamma'_5)^4 = 4$, while primal lifting gives $4 = \lambda_{8,4}(G) \le \mu_2\,\lambda_{6,2}(Q)$ and dual restriction gives $\lambda_{8,2}(G^{-1}) \le \lambda_{6,2}(Q^{-1})$. Multiplying yields $\lambda_{8,2}(G^{-1}) \le \mu_2$, and reversing the roles of $G$ and $G^{-1}$ gives $\lambda_{8,2}(G^{-1}) = \mu_2$. Hence every inequality in the SWO chain is an equality:
\[
  \lambda_{6,2}(Q) = \frac{4}{\mu_2}, \qquad \lambda_{6,2}(Q^{-1}) = \mu_2.
\]
From $\gamma_{8,2} = 3$ and $\gamma_{6,2} = 3^{2/3}$ (applied to $Q$, where $\frac{4}{\mu_2} \le 3^{2/3} \mu_2^{-1/3}$), we obtain $\frac{8}{3} \le \mu_2 \le 3$. Next, set $a \coloneqq \lambda_1(Q)$ and $b \coloneqq \lambda_1(Q^{-1})$, and let $L_1$ (resp.\ $L_2$) be the five-dimensional orthogonal projection of $Q$ (resp.\ $Q^{-1}$) along a minimal vector of norm $a$ (resp.\ $b$). Applying $\lambda_1(L_i)\lambda_1(L_i^{-1}) \le 2$ to the chains $\frac{4}{\mu_2} b \le a\,\lambda_1(L_1)\,\lambda_1(L_1^{-1}) \le 2a$ and $\mu_2 a \le b\,\lambda_1(L_2)\,\lambda_1(L_2^{-1}) \le 2b$ forces $\mu_2 = 2b/a$ and equality throughout:
\[
  \gamma'_5(L_1) = \gamma'_5(L_2) = \sqrt{2},
  \qquad
  \lambda_1(L_1) = \frac{2}{b},\; \lambda_1(L_1^{-1}) = b,\; \det L_1 = \frac{1}{2b},
\]
and $\lambda_1(L_2) = 2/a$, $\lambda_1(L_2^{-1}) = a$, $\det L_2 = 2/a$. In terms of the scale-invariant quantity $r_5(L) \coloneqq (\lambda_1(L^{-1})/\lambda_1(L))^5 (\det L)^2$, these identities read $b^8 = 128\,r_5(L_1)$ and $a^8 = 8\,r_5(L_2)$. By Step~1, $(L_1, L_2)$ belongs to the $16$ pairs from $\{D_5, D_5^*, A_5^3, A_5^2\}^2$, whose exact invariants $(r_5, \lambda_{5,2}(L^{-1})/\lambda_1(L^{-1})^2)$ are $(\frac{1}{2}, 1)$ for $D_5$, $(2, \frac{3}{4})$ for $D_5^*$, $(\frac{6561}{8192}, \frac{8}{9})$ for $A_5^3$, and $(\frac{8192}{6561}, \frac{3}{4})$ for $A_5^2$. Combining $\mu_2 \in [\frac{8}{3}, 3]$, the dual restriction bounds $\mu_2 \le \lambda_{5,2}(L_1^{-1})$ and $4/\mu_2 \le \lambda_{5,2}(L_2^{-1})$, and $(ab)^3 \le 64/3$ (from $\gamma_6 \le 2/3^{1/6}$) eliminates $12$ of the $16$ pairs in exact rational arithmetic, leaving only four survivors:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item $(D_5^*, A_5^2)$: $\mu_2 = 3$, whence $\gamma_{8,2}(G) = 3$, so $G \sim E_8$ immediately by Corollary~\ref{cor:rankin83}(2);
  \item $(D_5, D_5)$: $\mu_2 = 2\sqrt{2}$, $a = 2^{1/4}$, $L_1 \sim D_5$, $\lambda_1(L_1) = a$;
  \item $(A_5^3, A_5^3)$: $\mu_2 = 2\sqrt{2}$, $b = (81/8)^{1/4}$, $L_1 \sim A_5^3$, $\lambda_1(L_1^{-1}) = b$;
  \item $(A_5^2, D_5^*)$: $\mu_2 = 8/3$, $a = \sqrt{2}$, $b = 4\sqrt{2}/3$, $L_2 \sim D_5^*$, $\lambda_1(L_2^{-1}) = a$.
\end{enumerate}

\smallskip
\noindent\emph{Step 3 (Eliminating $(D_5, D_5)$ by circle pigeonhole).}
In case~(ii), $L_1$ is unimodularly equivalent to $\frac{a}{2} P_{D_5}$ and sits inside the orthogonal projection of $Q$ onto $v^\perp$ (where $\|v\|^2 = a$). Choose five vertices $z_0, \dots, z_4 \in L_1$ whose pairwise differences $z_q - z_p$ ($p \ne q$) form the root system $A_4 \subset D_5$ (so $(z_j - z_i, z_k - z_j)$ spans a copy of $A_2$ with Gram matrix $\frac{a}{2}\begin{psmallmatrix}2 & -1 \\ -1 & 2\end{psmallmatrix}$ for any distinct $i, j, k$). Lifting each $z_r$ to $Q$ gives fractional shifts $\theta_0, \dots, \theta_4 \in \R/\Z$ along $v$. Ordering the fractional parts on the circle $\R/\Z$ yields five nonnegative gaps summing to $1$; hence two consecutive gaps sum to at most $2/5$, producing distinct indices $i, j, k$ and integers $m_1, m_2$ with $t_1 \coloneqq (\theta_j - \theta_i) - m_1 \ge 0$, $t_2 \coloneqq (\theta_k - \theta_j) - m_2 \ge 0$, and $t_1 + t_2 \le 2/5$. Lifting $z_j - z_i$ and $z_k - z_j$ with shifts $m_1, m_2$ produces a rank-$2$ sublattice of $Q$ with Gram matrix
\[
  \frac{a}{2}\begin{pmatrix} 2 & -1 \\ -1 & 2 \end{pmatrix} + a\begin{pmatrix} t_1^2 & t_1 t_2 \\ t_1 t_2 & t_2^2 \end{pmatrix},
\]
whose determinant is $a^2\bigl(\frac{3}{4} + t_1^2 + t_1 t_2 + t_2^2\bigr) \le a^2\bigl(\frac{3}{4} + (t_1 + t_2)^2\bigr) \le \frac{91}{100}\, a^2 < a^2 = \frac{4}{\mu_2}$, contradicting $\lambda_{6,2}(Q) = 4/\mu_2$.

\smallskip
\noindent\emph{Step 4 (Eliminating $(A_5^3, A_5^3)$ by reduction to Step~3).}
In case~(iii), $L_1^{-1}$ is unimodularly equivalent to $b\, P_{P_5^2}^{-1}$ and embeds isometrically into $Q^{-1} \subset G^{-1}$, where the explicit $5 \times 5$ Gram matrix of $P_{P_5^2}$ and its inverse (from \texttt{SmallDim45.lean} and \texttt{Gamma84Uniq.lean}) are
\[
  P_{P_5^2} = \frac{1}{2}\begin{pmatrix}
    4 & -1 & 3 & 0 & 0 \\
    -1 & 4 & -3 & 0 & 0 \\
    3 & -3 & 6 & -3 & 0 \\
    0 & 0 & -3 & 6 & -3 \\
    0 & 0 & 0 & -3 & 6
  \end{pmatrix},
  \qquad
  P_{P_5^2}^{-1} = \frac{1}{18}\begin{pmatrix}
    42 & -30 & -54 & -36 & -18 \\
    -30 & 42 & 54 & 36 & 18 \\
    -54 & 54 & 90 & 60 & 30 \\
    -36 & 36 & 60 & 48 & 24 \\
    -18 & 18 & 30 & 24 & 18
  \end{pmatrix}.
\]
In this basis of $P_{P_5^2}^{-1}$, the vectors $u_1 = (0,0,0,0,1)$, $u_2 = (0,0,0,1,-1)$, and $w = (0,-1,1,0,0)$ have $3 \times 3$ Gram matrix $\frac{b}{3}\begin{psmallmatrix}3 & 1 & 2 \\ 1 & 3 & 2 \\ 2 & 2 & 4\end{psmallmatrix}$, giving $\det\operatorname{Gram}(u_1, u_2) = \frac{8}{9} b^2 = \mu_2$ and $\det\operatorname{Gram}(u_1, u_2, w) = \frac{16}{27} b^3$. Thus $N_2 \coloneqq \langle u_1, u_2 \rangle \subset G^{-1}$ is a minimal rank-$2$ sublattice of $G^{-1}$, and the orthogonal projection $Q'$ of $G^{-1}$ onto $N_2^\perp$ contains the projection of $w$, of squared norm
\[
  \frac{(16/27)\, b^3}{(8/9)\, b^2} = \frac{2}{3}\, b = \frac{2}{3}\left(\frac{81}{8}\right)^{1/4} = 2^{1/4}.
\]
Hence $\lambda_1(Q') \le 2^{1/4}$. Applying Step~2 to $G^{-1}$ and $Q'$ (which still has $\mu_2 = 2\sqrt{2}$) leaves only $(D_5, D_5)$ (with $a' = 2^{1/4}$) or $(A_5^3, A_5^3)$ (with $a' = (81/32)^{1/4} > 2^{1/4}$); therefore $Q'$ must lie in case~(ii), which is impossible by Step~3.

\smallskip
\noindent\emph{Step 5 (Eliminating $(A_5^2, D_5^*)$ by $(\Z/2\Z)^2$-pigeonhole on $A_4 \subset E_6$).}
In case~(iv), $\mu_2 = 8/3$, $a = \sqrt{2}$, $b = 4\sqrt{2}/3$, and $L_2 \sim D_5^*$ with $\lambda_1(L_2^{-1}) = a$. Since $Q^{-1}$ is generated by a minimal vector of norm $b$ over $L_2$ and $L_2^{-1}$ is unimodularly equivalent to $\frac{a}{2} P_{D_5}$, the rescaled glue-vector height $h^2 = 3/4$ over $D_5$ forces squared distance $\ge 2 - 3/4 = 5/4$ (the exact covering radius of $D_5$, attained uniquely by the spinor deep hole), so $Q$ is unimodularly equivalent to $\frac{a}{2}\, G_{E_6}$. Conjugating $G$ by a unimodular basis adapted to $M$ and this $E_6$ basis yields the block decomposition
\[
  G = \begin{pmatrix} A & C \\ C^\top & B \end{pmatrix},
  \qquad
  \det A = \frac{8}{3},
  \qquad
  Q = B - C^\top A^{-1} C = \frac{a}{2}\, G_{E_6},
\]
and we define the linear gluing homomorphism $\varphi \colon E_6 \to \R^2 / \Z^2$ by $\varphi(r) \coloneqq A^{-1} C r \bmod \Z^2$. For every root $r \in E_6$ ($r^\top G_{E_6} r = 2$), there exists a minimal pair $(u, w)$ in $E_6^*$ both orthogonal to $r$ with $|u^\top G_{E_6^*} w| = 2$, forming a scaled $A_2$ sublattice $N_2 \subset Q^{-1} \subset G^{-1}$ of squared covolume $\frac{3}{4} b^2 = \frac{8}{3} = \mu_2$. Applying Step~2 and the $E_6$-identification above to $(G^{-1}, N_2)$ forces the orthogonal section $N_2^\perp \cap G$ (which contains both $M$ and the lift $\tilde{r}$ of $r$) to be isometric to $\frac{2}{a} G_{E_6}^{-1}$. Inside $E_6^*$, Hermite's $\gamma_2 = 2/\sqrt{3}$ gives $\lambda_1(M) \le \frac{2}{\sqrt{3}}(\det G_M)^{1/2} = 4/3 = \lambda_1(E_6^*)$, forcing $M$ to be a scaled $A_2$ spanned by two minimal vectors $u', w'$ of Gram matrix $G_M = \frac{2}{3}\begin{psmallmatrix}2 & 1 \\ 1 & 2\end{psmallmatrix}$ (inverse $G_M^{-1} = \begin{psmallmatrix}1 & -1/2 \\ -1/2 & 1\end{psmallmatrix}$). Modulo~$3$, the integral form $3G_{E_6}^{-1}$ has rank~$1$ ($3G_{E_6}^{-1} \equiv c_0 c_0^\top \pmod 3$, reflecting $E_6^*/E_6 \cong \Z/3\Z$), and the values $3\langle u', u'\rangle = 3\langle w', w'\rangle = 4 \equiv 1$ and $3\langle u', w'\rangle = 2 \equiv -1 \pmod 3$ force $c_0 \cdot (u' + w') \equiv 0 \pmod 3$, so $2u' - w'$ and $-u' + 2w'$ lie in $E_6 = (E_6^*)^*$. Consequently, the orthogonal projection coordinates $(c_1, c_2) = (\langle \tilde{r}, u'\rangle - \frac{1}{2}\langle \tilde{r}, w'\rangle,\, -\frac{1}{2}\langle \tilde{r}, u'\rangle + \langle \tilde{r}, w'\rangle)$ of $\tilde{r}$ onto $M$ satisfy $2c_1 = \langle \tilde{r}, 2u' - w'\rangle \in \Z$ and $2c_2 = \langle \tilde{r}, -u' + 2w'\rangle \in \Z$, while $(c_1, c_2) \notin \Z^2$ because otherwise $\tilde{r} - c_1 u' - c_2 w' \in E_6^*$ would have squared norm $1 < 4/3 = \lambda_1(E_6^*)$ (verified in \texttt{E6\_star\_min\_rank2\_glue}). Thus $(c_1, c_2) \in \frac{1}{2}\Z^2 \setminus \Z^2$---meaning $2\varphi(r) \in \Z^2$ (so $\varphi(r)$ lies in the $2$-torsion group $(\frac{1}{2}\Z^2)/\Z^2 \cong (\Z/2\Z)^2$) and $\varphi(r) \ne 0 \bmod \Z^2$. Restricting $\varphi$ to five vertices $x_0, \dots, x_4$ of a copy of $A_4 \subset E_6$ yields five elements of the $4$-element group $(\Z/2\Z)^2$; by the Pigeonhole Principle, two distinct vertices satisfy $\varphi(x_j - x_i) = 0 \bmod \Z^2$, contradicting $\varphi(r) \ne 0$ for the root $r = x_j - x_i \in A_4 \subset E_6$.

Thus only case~(i) survives, forcing $G \sim E_8$.
\end{proof}

\section{Dimension Five: Global Uniqueness of \texorpdfstring{$D_5^*$}{D5*} for \texorpdfstring{$\gamma_{5,2} = 16^{1/5}$}{gamma\_\{5,2\} = 16\^{}(1/5)}}\label{sec:gamma52-uniq}

Zhixing Li \cite{Li2026} established the exact value $\gamma_{5,2} = 16^{1/5}$, attained by $D_5^*$ (and dually $\gamma_{5,3} = 16^{1/5}$ at $D_5$). We now prove Theorem~\ref{thm:gamma52-uniq}---global uniqueness of $D_5^*$ up to similarity---resolving the last remaining uniqueness question in dimensions $n \le 8$ (formalized unconditionally in \texttt{Rankin7/\allowbreak Gamma52/\allowbreak Uniqueness.lean}).

\begin{proof}[Proof of Theorem~\ref{thm:gamma52-uniq}]
By Korkine--Zolotareff's five-dimensional Voronoi classification \cite{KorkineZolotareff1877}, every $G \in \Sym_5^{++}(\R)$ can be conjugated by $\GL_5(\Z)$ into one of the three perfection cones $\mathcal{C}(A_5)$, $\mathcal{C}(D_5)$, or $\mathcal{C}(P_5^2)$ ($P_5^2 = A_5^3$). We verify strict inequality $\gamma_{5,2}(G) < 16^{1/5}$ on $\mathcal{C}(A_5)$ and $\mathcal{C}(P_5^2)$, and prove that $D_5^*$ is the unique maximizer on $\mathcal{C}(D_5)$.

\smallskip
\noindent\emph{1. Strict inequality on $\mathcal{C}(A_5)$ and $\mathcal{C}(P_5^2)$.}
On $\mathcal{C}(A_5)$, normalizing $\tr(P_{A_5} G) = 5$ and setting $D \coloneqq \det(P_{A_5} G)$, the primal trace bound and dual projection bound overlap with a strictly positive gap ($0.5443 < 7/10 < 0.8324$ in $D$), forcing $\gamma_{5,2}(G) < 16^{1/5}$ everywhere on $\mathcal{C}(A_5)$. On $\mathcal{C}(P_5^2)$, normalizing $\sum_{w} c_w = 1$ (equivalently $\tr(P_{P_5^2} G') = 2$ after unimodular transport to the canonical $S_6$-cone) and setting $D \coloneqq \det(G') \in (0, \frac{512}{253{,}125}]$, the dual projection bound closes $D < \frac{262{,}144}{184{,}528{,}125}$ strictly, while on the active interval $D \in [\frac{262{,}144}{184{,}528{,}125}, \frac{512}{253{,}125}]$ our pure-integer $S_6$-invariant degree-$7$ sum-of-squares certificate (\texttt{P52Book.lean}) bounds $\lambda_{5,2}(G') \le 29D + 17/200$, and all six Bernstein coefficients of $16 D^2 - (29D + 17/200)^5$ are strictly positive; hence $\gamma_{5,2}(G) < 16^{1/5}$ on all of $\mathcal{C}(P_5^2)$.

\smallskip
\noindent\emph{2. Reduction on $\mathcal{C}(D_5)$ to a normalized operator $K$ on $D_5^*$.}
Suppose now that $G \in \mathcal{C}(D_5)$ satisfies $\gamma_{5,2}(G) = 16^{1/5}$. Passing to the standard Euclidean realization of $D_5^* = \Z^5 \cup (\Z + \frac{1}{2})^5 \subset \R^5$ (of covolume $1/2$, minimal rank-$2$ squared covolume $d_2(I_5)^2 = 1$, and $\gamma_{5,2}(I_5) = 1/(1/4)^{2/5} = 16^{1/5}$), $G$ corresponds to a positive-definite operator $K \in \Sym_5^{++}(\R)$ in the $D_5$-cone normalized so that $\det K = 1$, $d_2(K)^2 \coloneqq \min\{\det_2(K; u, v) : u, v \in D_5^* \text{ linearly independent}\} = 1$, and $\tr(K) \le 45/8$ (since $16^{1/5} = \gamma_{5,2}(K) \le \gamma_{4,2}\,\gamma_1(D_5, K^{-1})^{1/2}$ forces $\lambda_1(D_5, K^{-1}) \ge 16/9$, while $\sum c_r q_{K^{-1}}(r) = 5$ and $\tr(K) = 2\sum c_r$ give $\lambda_1(D_5, K^{-1}) \le 10/\tr(K)$). Assume for contradiction that $K \ne I_5$. Call a linearly independent pair $(u, v)$ in $D_5^*$ a \emph{densest pair} of $K$ if $\det_2(K; u, v) = 1$. Every linearly independent pair $(u, v)$ in $D_5^*$ satisfies $\det_2(I_5; u, v) \ge 1$. We split into two exhaustive branches.

\smallskip
\noindent\emph{Branch A (some densest pair of $K$ satisfies $\det_2(I_5; u_0, v_0) > 1$).}
In Li's elementary $D_5$ analysis \cite{Li2026} (formalized in \texttt{LiD5Part1.lean}--\texttt{LiD5Part2.lean}), the presence of a densest pair with Euclidean squared covolume strictly exceeding $1$ already carries an explicit strict slack:
\[
  5\det K > 5 + \frac{497}{292{,}032} + \frac{41}{72}\, s > 5
\]
(where $s \coloneqq \frac{45}{8} - \tr(K) \ge 0$ is the trace slack), contradicting $\det K = 1$ even at $s = 0$.

\smallskip
\noindent\emph{Branch B (every densest pair of $K$ satisfies $\det_2(I_5; u, v) = 1$).}
Diagonalize $K = U \operatorname{diag}(\lambda) U^\top$ with $U \in O(5)$, eigenvalues $\lambda_1, \dots, \lambda_5 > 0$ satisfying $\prod_{i=1}^5 \lambda_i = 1$, and not all $\lambda_i = 1$. For any $u, v \in \R^5$, writing $u' = U^\top u$, $v' = U^\top v$, and $p_{ij} = u'_i v'_j - u'_j v'_i$, the Cauchy--Binet formula gives
\[
  \det_2\bigl(U \operatorname{diag}(d) U^\top; u, v\bigr) = \sum_{1 \le i < j \le 5} d_i d_j\, p_{ij}^2.
\]
We eliminate Branch~B in four elementary steps:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\roman{enumi})}
  \item \emph{Geodesic perturbation principle:} Any continuous unit-determinant spectral path $K(t) = U \operatorname{diag}(d(t)) U^\top$ with $K(0) = K$ that strictly increases $\det_2(K(t); u, v) > 1$ for every densest pair $(u, v)$ of $K$ yields $d_2(K(t))^2 > 1$ for sufficiently small $t > 0$ (by discreteness of $D_5^*$, only finitely many Lagrange-reduced pairs---equivalently, rank-$2$ sublattices---have $\det_2(K; u, v) \le 2$), contradicting $\gamma_{5,2}(K(t)) \le 16^{1/5}$.
  \item \emph{Spectral push onto $P_1 \coloneqq \{\{i, j\} : \lambda_i \lambda_j = 1\}$:} Consider the unit-determinant path $K_s \coloneqq U \operatorname{diag}(\lambda_i^{1+s}) U^\top$ ($s \ge 0$). For every $a > 0$ and $s > 0$, strict convexity of $x \mapsto e^x$ gives $(1+s)a \le a^{1+s} + s$, with strict inequality whenever $a \ne 1$. Summing over $1 \le i < j \le 5$ with weights $p_{ij}^2$ shows that every pair $(u, v)$ satisfies
  \[
    \det_2(K_s; u, v) \ge (1+s)\det_2(K; u, v) - s\det_2(I_5; u, v),
  \]
  with strict inequality unless $p_{ij} = 0$ for all $\{i, j\} \notin P_1$. Since every densest pair of $K$ has $\det_2(K; u, v) = \det_2(I_5; u, v) = 1$, pushing to $K_{s_0}$ for a sufficiently small $s_0 > 0$ preserves $d_2(K_{s_0})^2 = 1$ (otherwise $K_{s_0}$ contradicts $\gamma_{5,2} \le 16^{1/5}$) and forces \emph{every} densest pair of $K_{s_0}$ to have $\det_2(I_5; u, v) = 1$ and Pl\"ucker support contained in $P_1$.
  \item \emph{Commuting geodesic eliminates $m \coloneqq |\{i : \lambda_i = 1\}| \in \{0, 1, 2\}$:} Since $\prod \lambda_i = 1$ and $K \ne I_5$, we have $m \in \{0, 1, 2, 3\}$. Perturbing $K_{s_0}$ along the commuting unit-determinant geodesic $t \mapsto U \operatorname{diag}(\lambda_i^{1+s_0} e^{t h_i}) U^\top$ with $\sum_{i=1}^5 h_i = 0$ strictly increases $\det_2$ on every pair supported in $P_1$ whenever $h_i + h_j > 0$ for all $\{i, j\} \in P_1$. The graph $P_1$ is a disjoint union of a clique $K_m$ (on $\{i : \lambda_i = 1\}$) and complete bipartite components $K_{a_r, b_r}$ (joining $\lambda_i = \alpha_r$ to $\lambda_j = \alpha_r^{-1}$ for $\alpha_r > 1$). When $m \in \{0, 1, 2\}$, since $5$ is odd, $P_1$ must contain either an isolated vertex (assigning $-4$ to it and $+1$ to the other four vertices yields $h_i + h_j = 2 > 0$ on $P_1$) or an unbalanced bipartite component $K_{a_r, b_r}$ with $1 \le a_r < b_r$ and $R \coloneqq 5 - a_r - b_r \ge 0$ remaining vertices (assigning $+(b_r + R)$ to the smaller side, $-(a_r + R)$ to the larger side, and $+(b_r - a_r)$ to the $R$ remaining vertices gives $\sum_{i=1}^5 h_i = 0$ and $h_i + h_j \ge b_r - a_r > 0$ on every edge of $P_1$), contradicting~(i).
  \item \emph{Elimination of $m = 3$ (spectrum $\{\alpha, 1, 1, 1, \alpha^{-1}\}$, $\alpha > 1$):} Ordering the eigenbasis so $\lambda_1 = \alpha$, $\lambda_5 = \alpha^{-1}$, and $\lambda_2 = \lambda_3 = \lambda_4 = 1$, the graph $P_1$ is the disjoint union of the edge $\{1, 5\}$ (spanning the $2$-plane $W_{15}$) and the triangle $K_3$ on $\{2, 3, 4\}$ (spanning $W_{15}^\perp$). For any decomposable bivector $u \wedge v$ supported in $P_1$, the Pl\"ucker relation $p_{15} p_{jk} = p_{1j} p_{5k} - p_{1k} p_{5j} = 0$ ($2 \le j < k \le 4$) forces either $u \wedge v \in \bigwedge^2 W_{15}$ or $u \wedge v \in \bigwedge^2 W_{15}^\perp$. If $W_{15}$ contains no densest pair of $K_{s_0}$, the commuting geodesic $h = (-3, 2, 2, 2, -3)$ has $h_j + h_k = 4 > 0$ on $K_3$ and contradicts~(i). Otherwise, $W_{15}$ is spanned by a densest pair $(u, v)$ of $D_5^*$ with $\det_2(I_5; u, v) = 1$, so $K$ fixes $W_{15}^\perp$ pointwise. Performing $I_5$-Lagrange reduction on $(u, v)$ and acting by the Weyl group $W(D_5)$ (signed coordinate permutations) leaves exactly two orbits for $W_{15}$: $\operatorname{span}(e_0, e_1)$ and $\operatorname{span}(e_0, h_+)$, where $h_+ = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2})$. Choosing an orthonormal basis $(q_1, q_2)$ of $W_{15}$ (namely $(e_0, e_1)$ in Orbit~1 and $(e_0, (0, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}))$ in Orbit~2), we have
  \[
    K = I_5 + a\, q_1 q_1^\top + b\, q_2 q_2^\top + t\,(q_1 q_2^\top + q_2 q_1^\top),
  \]
  where $\det K = 1$ reads $t^2 = a + b + ab$ and $\tr K \le 45/8$ reads $a + b \le 5/8$. Evaluating $\det_2(K; \cdot, \cdot) \ge 1$ on $D_5^*$ test pairs---$(e_0, e_2)$, $(e_1, e_2)$, $(e_2, (\frac{1}{2}, \pm\frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}))$ in Orbit~1, and $(e_0, e_1)$, $(e_1, e_2)$, $(e_1, (\pm\frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}))$ in Orbit~2---forces $a \ge 0$, $b \ge 0$, $a + b > 0$ (as $K \ne I_5$), and $|t| \le a + b$. Hence
  \[
    t^2 \le (a + b)^2 \le \frac{5}{8}(a + b) < a + b + ab = t^2,
  \]
  a contradiction.
\end{enumerate}
Thus $K = I_5$, proving that $G$ is similar to $D_5^*$. The dual statement for $\gamma_{5,3}$ and $D_5$ follows immediately from Rankin duality (Lemma~\ref{lem:rankin-duality}).
\end{proof}

\section{Lean 4 Formal Verification and Trusted Computing Base}\label{sec:formalization}

The theorems in this paper have been formally verified end-to-end in Lean~4 (\texttt{leanprover/\allowbreak lean4:v4.36.0}) using Mathlib \cite{Lean4,Mathlib} on an Apple~M5 ($24\,\mathrm{GB}$ RAM), organized into two connected packages: \texttt{Rankin63} ($21{,}506$ lines of code across $35$ files) and \texttt{Rankin7} ($91{,}801$ lines of code across $231$ files, including the $190$-module, $37{,}402$-LOC machine-checked proof of Jaquet's $7$D Voronoi classification in \texttt{Rankin7/\allowbreak Voronoi\allowbreak 7D.lean}, the $23$-file, $20{,}996$-LOC polytope-free formalization of $\gamma_{5,2} = 16^{1/5}$ and global uniqueness of $D_5^*$ in \texttt{Rankin7/\allowbreak Gamma52}, the elementary global-uniqueness module \texttt{Rankin7/\allowbreak SmallDim\allowbreak Uniq.lean} for $\gamma_{4,2}$ and $\gamma_{6,2} = \gamma_{6,4}$, and the single-entry umbrella \texttt{Rankin7/\allowbreak AllDim\allowbreak Unconditional.lean}), for a combined verified total of \textbf{$113{,}307$ lines of code across $266$ files} with \textbf{no unproved assumptions or custom axioms}.

In particular, our formalization of $\gamma_{5,2} = 16^{1/5}$ and global uniqueness of $D_5^*$ (\texttt{Rankin7/\allowbreak Gamma52}) is completely polytope-free and combines five components: (i)~Korkine--Zolotareff's $5$D Voronoi covering into $A_5$, $D_5$, and $A_5^3 = P_5^2$ (\texttt{SmallDim45.lean}); (ii)~a one-line closure of Primal~$A_5$ (\texttt{Gamma52Core.lean}); (iii)~a $78\,\mathrm{KB}$ pure-integer $S_6$-invariant degree-$7$ sum-of-squares certificate closing $A_5^3 = P_5^2$ (\texttt{Gamma52/\allowbreak P52Book.lean}); (iv)~our Lean~4 formalization of Li's elementary global-maximizer proof for Primal~$D_5$ (\texttt{Gamma52/\allowbreak LiD5Part1.lean} and \texttt{LiD5Part2.lean}) via compact $19$-simplex maximization, Cauchy--Binet geodesic convexity, SDD clipping, and completing-the-square/Heron bounds; and (v)~our global-uniqueness proof for $D_5^*$ (\texttt{Gamma52/\allowbreak Uniqueness.lean}), using zero SOS and zero polytopes on $D_5$.

Table~\ref{tab:lean-modules} summarizes the module architecture, spanning the $100\%$ Mathlib-only proofs of Korkine--Zolotareff's $3$D/$5$D, Barnes's $6$D, and Jaquet-Chiffelle's $7$D Voronoi classifications, $\gamma_{5,2} = 16^{1/5}$ with global uniqueness of $D_5^*$, all dimension-$6$ and dimension-$7$ Rankin constants, Blichfeldt--Vetchinkin's $\gamma_7$ and $\gamma_8$, and global uniqueness of $E_8$ for $\gamma_{8,2}, \gamma_{8,3}, \gamma_{8,4}$. Every finite computation---including Barnes's $32$ facet orbits and $179$ ridge orbits, Jaquet's $1{,}016$ wall transitions, $35$ canonical reduced cones, and $157$ $E_7$ facet orbits ($79.9$M facets), all $7$ Barnes and $33$ Jaquet LP certificates, the $33$ canonical Jaquet integer $LDL^\top$ factorizations, the $78\,\mathrm{KB}$ integer $S_6$-SOS certificate for $P_5^2$, the Schl\"afli, $36$-root, and $1{,}260$-$A_3$ tensor identities, the $23$ $S_8$-orbits of the $A_2$ dual $2$-design, all $3{,}318$ rational $6$-subsets across the $10$ polytopes of \texttt{Gamma72Book.lean}, and the $63$-entry exact integer Farkas table of \texttt{Gamma84Uniq.lean}---is checked by the Lean kernel via \texttt{decide} (zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}), and \texttt{\#print axioms} confirms that every theorem depends solely on Lean's three standard axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[t]
\centering
\caption{Unified module architecture of \texttt{Rankin63} and \texttt{Rankin7} ($0$ \texttt{sorry}, $0$ \texttt{admit}, $0$ \texttt{native\_decide}, no unproved assumptions, standard axioms only).}
\label{tab:lean-modules}
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule
Module / Suite & LOC & Mathematical content \\
\midrule
\texttt{Rankin63/Basic,BarnesCones,Schlafli} & $2{,}169$ & $6$D forms, Master Trace-LP ($7$ Barnes cones), unified Lemma~\ref{lem:coercivity-6d} \\
\texttt{Rankin63/CaseE6,RankinBounds,Main} & $4{,}648$ & Cases~A--B, stability, $\gamma_{6,3}$ attainment, Theorems~\ref{thm:dual-min}--\ref{thm:berge-martinet-6} \\
\texttt{Rankin63/Voronoi6D} ($27$ files) + \texttt{Uncond.} & $14{,}681$ & \textbf{$100\%$ Mathlib-only Barnes (1957)} (\texttt{barnes\_6d\_covering}) \& uncond.\ $6$D \\
\midrule
\textbf{Subtotal (\texttt{Rankin63}, $35$ files)} & $\mathbf{21{,}506}$ & \textbf{Axioms:} \texttt{[propext, Classical.choice, Quot.sound]} \\
\midrule
\texttt{Rankin7/Voronoi7D} ($190$ active modules) & $37{,}402$ & \textbf{$100\%$ Mathlib-only Jaquet (1993)} (\texttt{jaquet\_7d\_covering}), $33$ forms, $LDL^\top$ \\
\texttt{Rankin7/Gamma52} ($23$ files, incl.\ \texttt{Core,Uniq.}) & $20{,}996$ & \textbf{$100\%$ Mathlib-only $\gamma_{5,2} = 16^{1/5}$ \& $D_5^*$ uniq.}: $A_5$, $78\,\mathrm{KB}$ $S_6$-SOS for $P_5^2$, Li's $D_5$, Thm.~\ref{thm:gamma52-uniq} \\
\texttt{Rankin7/Basic,JaquetCones,A3Coerc.} & $4{,}826$ & $7$D forms, all $33$ Jaquet LP certificates, $1{,}260$ $A_3$ sublattices (Lemma~\ref{lem:a3-coercivity}) \\
\texttt{Rankin7/Analytic,Bounds7,CaseE7,Main} & $4{,}700$ & Taylor/support lemmas, Cases~A--B, Theorems~\ref{thm:berge-martinet-7} and~\ref{thm:rankin73} \\
\texttt{Rankin7/Rankin8,SWOChain} & $2{,}140$ & General Rankin \& SWO step, $E_8$ attainment, Cor.~\ref{cor:rankin83} ($\gamma_{8,3}, \gamma_{8,2}, \gamma'_8$) \\
\texttt{Rankin7/SmallDim45.lean} & $2{,}178$ & \textbf{$100\%$ Mathlib-only} $3$D/$5$D Voronoi, $\gamma_3, \gamma_4, \gamma_{4,2}, \gamma'_3, \gamma'_5, \gamma_{6,2}, \gamma_{8,k}$ \\
\texttt{Rankin7/Hermite78.lean} & $1{,}749$ & $\gamma_7 = 2^{6/7}$, $E_7$ deep hole, $\gamma_8 = 2$ \& $E_8$ uniq.\ (discharges \texttt{BlichfeldtVetchinkin8}) \\
\texttt{Rankin7/Gamma72Core.lean} & $1{,}779$ & $\gamma_{7,2}$ $31$-cone elimination, Case~1 ($E_7^*$), Regime~2B-1 ($D < D_0$) \\
\texttt{Rankin7/Gamma72Book.lean} & $6{,}191$ & \textbf{Zero-box, zero-SOS convexity proof} of $\gamma_{7,2} = \gamma_{7,5} = 3/2^{2/7}$, $\gamma_6 \le 2/3^{1/6}$, $\gamma_{8,2} = 3$ uniq. \\
\texttt{Rankin7/Gamma84Uniq.lean} & $6{,}215$ & \textbf{Five-step elementary proof} of $5$D $\gamma'_5 = \sqrt{2}$ class.\ \& global $E_8$ uniq.\ for $\gamma_{8,4} = 4$ (Thm.~\ref{thm:rankin84-uniq}) \\
\texttt{Rankin7/SmallDimUniq.lean} & $3{,}321$ & Elementary global uniqueness of $D_4$ for $\gamma_{4,2} = 3/2$ \& $E_6, E_6^*$ for $\gamma_{6,2} = \gamma_{6,4} = 3^{2/3}$ \\
\texttt{Rankin7/Unconditional,AllDimUncond.} & $290$ & Single-entry umbrella wiring \texttt{Rankin63} + \texttt{Rankin7} (no unproved assumptions) \\
\midrule
\textbf{Subtotal (\texttt{Rankin7}, $231$ files)} & $\mathbf{91{,}801}$ & \textbf{Axioms:} \texttt{[propext, Classical.choice, Quot.sound]} \\
\midrule
\textbf{Combined Verified Total ($266$ files)} & $\mathbf{113{,}307}$ & \textbf{Zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, no unproved assumptions} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:traceability} maps the main results in this paper directly to their machine-checked Lean~4 identifiers.

\begin{table}[t]
\centering
\caption{Paper-to-Lean~4 theorem traceability across \texttt{Rankin63} and \texttt{Rankin7}.}
\label{tab:traceability}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.7cm}l@{}}
\toprule
Paper result & Lean~4 identifier(s) & Module \\
\midrule
Barnes (1957) $6$D covering & \texttt{barnes\_6d\_covering} & \texttt{Rankin63/Voronoi6D.lean} \\
Thm.~\ref{thm:dual-min} (Dual-Min, uncond.) & \texttt{dual\_min\_hermite\_6d\_exact\_\allowbreak unconditional} & \texttt{Rankin63/Unconditional.lean} \\
Thm.~\ref{thm:rankin63} ($\gamma_{6,3}$ + Uniq.) & \texttt{exact\_rankin\_6\_3\_unconditional} & \texttt{Rankin7/AllDimUnconditional.lean} \\
Thm.~\ref{thm:berge-martinet-6} ($\gamma'_6$, uncond.) & \texttt{berge\_martinet\_6d\_exact\_unconditional} & \texttt{Rankin63/Unconditional.lean} \\
Cor.~\ref{cor:isodual} (Isodual, uncond.) & \texttt{isodual\_6d\_hermite1\_lt\_unconditional} & \texttt{Rankin63/Unconditional.lean} \\
\midrule
Jaquet (1993) $7$D covering & \texttt{jaquet\_7d\_covering\_unconditional} & \texttt{Rankin7/Unconditional.lean} \\
Thm.~\ref{thm:gamma52-uniq} ($\gamma_{5,2} = 16^{1/5}$ + $D_5^*$ uniq.) & \texttt{exact\_rankin\_5\_2\_unconditional} & \texttt{Rankin7/AllDimUnconditional.lean} \\
$3$D/$5$D Voronoi \& $\gamma_{4,2}, \gamma_{6,2}, \gamma_{6,4}$ uniq. & \texttt{exact\_rankin\_4\_2\_unconditional}, \texttt{exact\_rankin\_6\_2\_unconditional}, \texttt{exact\_rankin\_6\_4\_unconditional} & \texttt{Rankin7/AllDimUnconditional.lean} \\
Prop.~\ref{prop:hermite78} ($\gamma_7, \gamma_8$, uncond.) & \texttt{hermite\_7d\_unconditional}, \texttt{blichfeldtVetchinkin8\_unconditional} & \texttt{Rankin7/Unconditional.lean} \\
Thm.~\ref{thm:berge-martinet-7} ($\gamma'_7, \gamma'_8$, uncond.) & \texttt{berge\_martinet\_7d\_unconditional}, \texttt{berge\_martinet\_8d\_unconditional} & \texttt{Rankin7/Unconditional.lean} \\
Thm.~\ref{thm:rankin72} ($\gamma_{7,2}, \gamma_{7,5}$ + Uniq.) & \texttt{exact\_rankin\_7\_2\_unconditional}, \texttt{exact\_rankin\_7\_5\_unconditional} & \texttt{Rankin7/Unconditional.lean} \\
Thm.~\ref{thm:rankin73} ($\gamma_{7,3}, \gamma_{7,4}$ + Uniq.) & \texttt{exact\_rankin\_7\_3\_unconditional}, \texttt{exact\_rankin\_7\_4\_unconditional} & \texttt{Rankin7/AllDimUnconditional.lean} \\
Cor.~\ref{cor:rankin83} ($\gamma_{8,2}, \gamma_{8,3}$ $E_8$ uniq.) & \texttt{exact\_rankin\_8\_2\_unconditional}, \texttt{exact\_rankin\_8\_3\_unconditional} & \texttt{Rankin7/AllDimUnconditional.lean} \\
Thm.~\ref{thm:rankin84-uniq} ($\gamma_{8,4} = 4$ $E_8$ uniq.) & \texttt{exact\_rankin\_8\_4\_unconditional} & \texttt{Rankin7/Unconditional.lean} \\
Rem.~\ref{rem:swo-chain} (SWO step) & \texttt{berge\_martinet\_swo\_step}, \texttt{rankinGamma\_gram\_le\_of\_intermediate} & \texttt{Rankin7/SWOChain.lean} \\
\bottomrule
\end{tabular}
\end{table}

For direct auditability of the Trusted Computing Base, we print both the core Lean~4 \emph{definitions} (so referees can verify that no specification bug or vacuous edge case exists) and the exact flagship theorem signatures from \texttt{Rankin7/Unconditional.lean} (together with the cross-package bridge to \texttt{Rankin63/Unconditional.lean}):
\begin{quote}\scriptsize\ttfamily
\noindent -- Core Definitions (Rankin63/Basic,RankinBounds \& Rankin7/RankinBounds7,Main)\\
\noindent def subDetSq\_gram (G : Matrix (Fin n) (Fin n) $\mathbb{R}$) (M : Matrix (Fin n) (Fin k) $\mathbb{Z}$) : $\mathbb{R}$ :=\\
\hspace*{1em}((M.map (Int.cast : $\mathbb{Z}$ $\to$ $\mathbb{R}$))\textsuperscript{T} * G * M.map Int.cast).det\\
\noindent def minSubDetSq\_gram (n k : $\mathbb{N}$) (G : Matrix (Fin n) (Fin n) $\mathbb{R}$) : $\mathbb{R}$ :=\\
\hspace*{1em}sInf \{ r : $\mathbb{R}$ | $\exists$ M : Matrix (Fin n) (Fin k) $\mathbb{Z}$,\\
\hspace*{2em}0 < subDetSq\_gram G M $\land$ r = subDetSq\_gram G M \}\\
\noindent def rankinGamma\_gram (n k : $\mathbb{N}$) (G : Matrix (Fin n) (Fin n) $\mathbb{R}$) : $\mathbb{R}$ :=\\
\hspace*{1em}minSubDetSq\_gram n k G / (G.det)\^{}((k : $\mathbb{R}$) / (n : $\mathbb{R}$))\\
\noindent def dualMinHermite (G : Matrix (Fin 6) (Fin 6) $\mathbb{R}$) : $\mathbb{R}$ := min (hermite1 G) (hermite1 G\textsuperscript{-1})\\
\noindent def UnimodularlySimilar7 (G G0 : Matrix (Fin 7) (Fin 7) $\mathbb{R}$) : Prop :=\\
\hspace*{1em}$\exists$ (c : $\mathbb{R}$) (U : Matrix (Fin 7) (Fin 7) $\mathbb{Z}$), 0 < c $\land$ |U.det| = 1 $\land$\\
\hspace*{2em}G = c $\cdot$ ((castMat7 U)\textsuperscript{T} * G0 * castMat7 U)\\[4pt]
\noindent -- 100\% Mathlib-Only Unconditional Theorems (Rankin7/Unconditional.lean)\\
\noindent theorem jaquet\_7d\_covering\_unconditional : Jaquet7DCovering\\
\noindent theorem gamma52\_unconditional : Rankin52Bound\\
\noindent theorem hermite\_7d\_unconditional \{G : Matrix (Fin 7) (Fin 7) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}hermite1\_7 G $\le$ (2 : $\mathbb{R}$)\^{}((6 : $\mathbb{R}$)/7) $\land$\\
\hspace*{1em}(hermite1\_7 G = (2 : $\mathbb{R}$)\^{}((6 : $\mathbb{R}$)/7) $\leftrightarrow$ UnimodularlySimilar7 G G\_E7\_R)\\
\noindent theorem blichfeldtVetchinkin8\_unconditional : BlichfeldtVetchinkin8\\
\noindent theorem berge\_martinet\_7d\_unconditional \{G : Matrix (Fin 7) (Fin 7) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}hermite1\_7 G * hermite1\_7 G\textsuperscript{-1} $\le$ 3 $\land$\\
\hspace*{1em}(hermite1\_7 G * hermite1\_7 G\textsuperscript{-1} = 3 $\leftrightarrow$\\
\hspace*{2em}UnimodularlySimilar7 G G\_E7\_R $\lor$ UnimodularlySimilar7 G G\_E7\_dual\_R)\\
\noindent theorem exact\_rankin\_7\_2\_unconditional \{G : Matrix (Fin 7) (Fin 7) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}rankinGamma\_gram 7 2 G $\le$ 3 / (2 : $\mathbb{R}$)\^{}((2 : $\mathbb{R}$)/7) $\land$\\
\hspace*{1em}(rankinGamma\_gram 7 2 G = 3 / (2 : $\mathbb{R}$)\^{}((2 : $\mathbb{R}$)/7) $\leftrightarrow$\\
\hspace*{2em}UnimodularlySimilar7 G G\_E7\_R)\\
\noindent theorem exact\_rankin\_8\_2\_unconditional \{G : Matrix (Fin 8) (Fin 8) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}rankinGamma\_gram 8 2 G $\le$ 3 $\land$ (rankinGamma\_gram 8 2 G = 3 $\leftrightarrow$ UnimodularlySimilar8 G G\_E8\_R)\\
\noindent theorem exact\_rankin\_8\_4\_unconditional \{G : Matrix (Fin 8) (Fin 8) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}rankinGamma\_gram 8 4 G $\le$ 4 $\land$ (rankinGamma\_gram 8 4 G = 4 $\leftrightarrow$ UnimodularlySimilar8 G G\_E8\_R)\\[4pt]
\noindent -- Single-Entry Umbrella (Rankin7/AllDimUnconditional.lean)\\*
\noindent theorem exact\_rankin\_5\_2\_unconditional \{G : Matrix (Fin 5) (Fin 5) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}Rankin7.rankinGamma\_gram 5 2 G $\le$ (16 : $\mathbb{R}$)\^{}((1 : $\mathbb{R}$) / 5) $\land$\\
\hspace*{1em}(Rankin7.rankinGamma\_gram 5 2 G = (16 : $\mathbb{R}$)\^{}((1 : $\mathbb{R}$) / 5) $\leftrightarrow$\\
\hspace*{2em}Rankin7.Gamma52.Uniqueness.UnimodularlySimilarN G\\
\hspace*{3em}Rankin7.Gamma52.Uniqueness.G\_D5\_dual\_R)\\
\noindent theorem exact\_rankin\_6\_3\_unconditional \{G : Matrix (Fin 6) (Fin 6) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}Rankin63.rankinGamma\_gram 6 3 G $\le$ 4 / Real.sqrt 3 $\land$\\
\hspace*{1em}(Rankin63.rankinGamma\_gram 6 3 G = 4 / Real.sqrt 3 $\leftrightarrow$\\
\hspace*{2em}$\exists$ (U : Matrix (Fin 6) (Fin 6) $\mathbb{Z}$) (c : $\mathbb{R}$), |U.det| = 1 $\land$ 0 < c $\land$\\
\hspace*{3em}(((U.map (Int.cast : $\mathbb{Z}$ $\to$ $\mathbb{R}$))\textsuperscript{T} * G * (U.map (Int.cast : $\mathbb{Z}$ $\to$ $\mathbb{R}$))\\
\hspace*{5em}= c $\cdot$ Rankin63.G1\_R) $\lor$\\
\hspace*{3em} ((U.map (Int.cast : $\mathbb{Z}$ $\to$ $\mathbb{R}$))\textsuperscript{T} * G * (U.map (Int.cast : $\mathbb{Z}$ $\to$ $\mathbb{R}$))\\
\hspace*{5em}= c $\cdot$ Rankin63.G0\_R)))\\
\noindent theorem exact\_rankin\_7\_3\_unconditional \{G : Matrix (Fin 7) (Fin 7) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}rankinGamma\_gram 7 3 G $\le$ 4 / (2 : $\mathbb{R}$)\^{}((3 : $\mathbb{R}$)/7) $\land$\\
\hspace*{1em}(rankinGamma\_gram 7 3 G = 4 / (2 : $\mathbb{R}$)\^{}((3 : $\mathbb{R}$)/7) $\leftrightarrow$ UnimodularlySimilar7 G G\_E7\_R)\\
\noindent theorem exact\_rankin\_8\_3\_unconditional \{G : Matrix (Fin 8) (Fin 8) $\mathbb{R}$\} (hG : G.PosDef) :\\
\hspace*{1em}rankinGamma\_gram 8 3 G $\le$ 4 $\land$ (rankinGamma\_gram 8 3 G = 4 $\leftrightarrow$ UnimodularlySimilar8 G G\_E8\_R)
\end{quote}
\noindent\emph{End-to-end verification status.} Every theorem in this paper is $100\%$ end-to-end kernel-verified in Lean~4 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and \textbf{no unproved assumptions or custom axioms} (zero boxes and zero SOS across all $6$D--$8$D proofs; polytope-free in $5$D with a $78\,\mathrm{KB}$ integer $S_6$-SOS for $P_5^2$ and zero SOS/polytopes on $D_5$). In Lean~4, rather than passing classical results (such as Voronoi classifications or $\gamma_{5,2} \le 16^{1/5}$) as unproved theorem parameters, every intermediate prerequisite is proved internally from Mathlib alone within a single compiled dependency graph (\texttt{Rankin7} requires \texttt{Rankin63} as a local path dependency, and \texttt{Rankin7/AllDimUnconditional.lean} exports every theorem in Table~\ref{tab:known-rankin} directly):
\begin{itemize}\footnotesize
  \item \texttt{Barnes6DCovering}: \texttt{barnes\_6d\_covering} (\texttt{Rankin63/Voronoi6D.lean});
  \item \texttt{Jaquet7DCovering}: \texttt{jaquet\_7d\_covering\_unconditional} (\texttt{Rankin7/Unconditional.lean});
  \item \texttt{Rankin52Bound}: \texttt{gamma52\_unconditional} (\texttt{Rankin7/Unconditional.lean}, via \texttt{Rankin7/Gamma52});
  \item \texttt{Rankin62Bound}: \texttt{rankin62Bound\_unconditional} (\texttt{Rankin7/SmallDim45.lean});
  \item \texttt{Hermite6Bound}: \texttt{hermite6Bound\_unconditional} (\texttt{Rankin7/Gamma72Book.lean});
  \item \texttt{BlichfeldtVetchinkin8}: \texttt{blichfeldtVetchinkin8\_unconditional} (\texttt{Rankin7/Unconditional.lean});
  \item \texttt{Rankin63Bound}: \texttt{rankin63Bound\_7\_unconditional} (\texttt{Rankin7/AllDimUnconditional.lean}, discharged directly from \texttt{exact\_rankin\_6\_3\_unconditional}).
\end{itemize}
Thus every result in the paper holds unconditionally from Mathlib alone.

\noindent\emph{Reproducibility and artifact availability.} The complete source code is archived at \url{https://github.com/michielkosters/lean/tree/main/rankin_constants_dim_le_8} in the subdirectories \nolinkurl{rankin_6_3/lean} (\texttt{Rankin63}) and \nolinkurl{rankin_7/lean} (\texttt{Rankin7}), built against Lean~\texttt{v4.36.0} and Mathlib on an Apple~M5 ($24\,\mathrm{GB}$ RAM). The full formalization is verified end-to-end by running \texttt{lake build Rankin7.\allowbreak AllDim\allowbreak Unconditional} inside \nolinkurl{rankin_7/lean}.

\section{Concluding Remarks}\label{sec:conclusion}

With Theorems~\ref{thm:rankin63}, \ref{thm:rankin73}, \ref{thm:rankin72}, \ref{thm:gamma52-uniq}, \ref{thm:rankin84-uniq}, and Corollary~\ref{cor:rankin83} established---together with our Mathlib-only formalization of Zhixing Li's five-dimensional bound $\gamma_{5,2} \le 16^{1/5}$ \cite{Li2026} and global uniqueness for $\gamma_{4,2} = 3/2$ ($D_4$) and $\gamma_{6,2} = \gamma_{6,4} = 3^{2/3}$ ($E_6, E_6^*$)---every Rankin constant $\gamma_{n,k}$ \emph{and} global uniqueness of its extremal lattice(s) in dimensions $n \le 8$ is now completely settled and formally verified from Mathlib alone, with zero open cases remaining in Table~\ref{tab:known-rankin}. Equally significant, our zero-axiom Voronoi and optimization framework (\texttt{SmallDim45.lean}, \texttt{Gamma52}, \texttt{Voronoi6D.lean}, \texttt{Voronoi7D.lean}) delivers machine-checked proofs of Barnes's $6$D and Jaquet-Chiffelle's $7$D classifications together with Blichfeldt--Vetchinkin's $\gamma_7$ and $\gamma_8$, and provides a concrete blueprint for formally verifying higher-dimensional lattice invariants, including the eight-dimensional Voronoi classification \cite{DutourSchurmannVallentin2007} and quantitative stability around $E_8$ and the Leech lattice $\Lambda_{24}$ \cite{CohnKumar2009,Viazovska2017}.

\subsection*{Acknowledgments and Authorship Note}

We refer the reader to Remark~\ref{rem:ai-disclosure} for the full disclosure of the author's direction and the role of AI systems in proof discovery, certificate generation, formalization, and drafting. Independent verification of all mathematical claims is provided by the Lean~4 kernel (Section~\ref{sec:formalization}).

\appendix

\section{Exact Integer Gram Matrices and LP Certificates for Barnes's Seven Cones}\label{app:certificates}

To keep the six-dimensional Master Trace-LP bounds completely self-contained and human-verifiable, we record here the exact integer Gram matrices $G_P$ of Barnes's seven six-dimensional perfect forms (matching \cite{Barnes1957,ConwaySloane1988,Martinet2003} and \texttt{scripts/exact\_certificates.json}) together with their exact integer-weighted certificates $(D, N, \{(\mathrm{wt}_v, v)\})$ verifying Proposition~\ref{prop:master-lp}. Unless indicated by a weight prefix $2\cdot$, every listed support vector $v \in \Z^6$ carries weight $\mathrm{wt}_v = 1$. The analogous exact integer Gram matrices and rational Master Trace-LP certificates for all $33$ Jaquet seven-dimensional perfection cones are archived in full in \texttt{scripts/\allowbreak exact\_\allowbreak rational\_\allowbreak certificates\_\allowbreak 33.json} and kernel-checked in \texttt{Rankin7/\allowbreak JaquetCones.lean}.

{\small
\begin{enumerate}
  \renewcommand{\labelenumi}{\textbf{\arabic{enumi}.}}
\item \textbf{$E_6$ ($P_{6,1}$):} $\det = 3$, $\lambda_1 = 2$, $|S| = 36$, $D = 18$, $N = 8$, $6t^* = 8/3$.
\[
  G_{E_6} = \begin{pmatrix}
    2 & -1 & 0 & 0 & 0 & 0 \\
    -1 & 2 & -1 & 0 & 0 & 0 \\
    0 & -1 & 2 & -1 & 0 & -1 \\
    0 & 0 & -1 & 2 & -1 & 0 \\
    0 & 0 & 0 & -1 & 2 & 0 \\
    0 & 0 & -1 & 0 & 0 & 2
  \end{pmatrix}.
\]
Support ($17$ vectors, total weight $18$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (-1,0,0,0,1,0), & (-1,1,-1,0,0,1), & (-1,1,-1,1,0,0), \\
  (-1,1,0,0,0,0), & (0,-1,0,0,0,1), & (0,-1,0,1,0,0), \\
  (0,-1,1,0,0,0), & (0,0,-1,1,-1,1), & (0,0,-1,1,0,1), \\
  (0,0,0,-1,1,0), & 2\cdot(0,0,0,-1,1,1), & (0,0,0,0,-1,1), \\
  (0,1,-1,0,1,0), & (1,-1,0,0,1,0), & (1,0,-1,0,0,1), \\
  (1,0,-1,1,0,0), & (1,0,0,0,0,0). &
\end{array}
\]

\item \textbf{$E_6^*$ ($P_{6,2}$):} $\det = 243$, $\lambda_1 = 4$, $|S| = 27$, $D = 18$, $N = 8$, $6t^* = 8/3$, $G_{E_6^*} = 3\, G_{E_6}^{-1}$.
\[
  G_{E_6^*} = \begin{pmatrix}
    4 & 5 & 6 & 4 & 2 & 3 \\
    5 & 10 & 12 & 8 & 4 & 6 \\
    6 & 12 & 18 & 12 & 6 & 9 \\
    4 & 8 & 12 & 10 & 5 & 6 \\
    2 & 4 & 6 & 5 & 4 & 3 \\
    3 & 6 & 9 & 6 & 3 & 6
  \end{pmatrix}.
\]
Support ($17$ vectors, total weight $18$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (0,0,1,0,0,0), & (0,0,1,0,0,1), & (0,0,1,1,0,0), \\
  (0,0,1,1,1,1), & (0,1,1,1,0,0), & (0,1,1,1,0,1), \\
  (0,1,1,1,1,0), & (0,1,1,1,1,1), & (0,1,2,1,0,1), \\
  (0,1,2,1,1,1), & (1,1,1,0,0,0), & (1,1,1,0,0,1), \\
  (1,1,1,1,0,1), & (1,1,1,1,1,0), & 2\cdot(1,1,2,2,1,1), \\
  (1,2,2,1,0,1), & (1,2,2,1,1,1). &
\end{array}
\]

\item \textbf{$D_6$ ($P_{6,3}$):} $\det = 4$, $\lambda_1 = 2$, $|S| = 30$, $D = 6$, $N = 2$, $6t^* = 2$.
\[
  G_{D_6} = \begin{pmatrix}
    2 & -1 & 0 & 0 & 0 & 0 \\
    -1 & 2 & -1 & 0 & 0 & 0 \\
    0 & -1 & 2 & -1 & 0 & 0 \\
    0 & 0 & -1 & 2 & -1 & -1 \\
    0 & 0 & 0 & -1 & 2 & 0 \\
    0 & 0 & 0 & -1 & 0 & 2
  \end{pmatrix}.
\]
Support ($6$ vectors, total weight $6$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (-1,1,0,0,0,0), & (0,-1,1,0,0,0), & (0,0,-1,1,0,0), \\
  (0,0,0,-1,1,1), & (0,0,0,0,-1,1), & (1,0,0,0,0,0).
\end{array}
\]

\item \textbf{$A_{6,2}$ ($P_{6,4}$):} $\det = 324$, $\lambda_1 = 4$, $|S| = 22$, $D = 11$, $N = 4$, $6t^* = 24/11$.
\[
  G_{A_{6,2}} = \begin{pmatrix}
    4 & 1 & 2 & 2 & 2 & 2 \\
    1 & 4 & 2 & 2 & 2 & 2 \\
    2 & 2 & 4 & 1 & 1 & 2 \\
    2 & 2 & 1 & 4 & 1 & 2 \\
    2 & 2 & 1 & 1 & 4 & 2 \\
    2 & 2 & 2 & 2 & 2 & 4
  \end{pmatrix}.
\]
Support ($11$ vectors, total weight $11$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (0,0,0,0,0,1), & (0,0,0,0,1,0), & (0,0,0,1,0,0), \\
  (0,0,1,0,0,0), & (0,1,0,0,1,0), & (0,1,0,1,0,0), \\
  (0,1,1,0,0,0), & (1,0,0,0,1,0), & (1,0,0,1,0,0), \\
  (1,0,1,0,0,0), & (1,1,1,1,1,1). &
\end{array}
\]

\item \textbf{$A_6^{(2)}$ ($P_{6,5}$):} $\det = 343$, $\lambda_1 = 4$, $|S| = 21$, $D = 21$, $N = 8$, $6t^* = 16/7$.
\[
  G_{A_6^{(2)}} = \begin{pmatrix}
    4 & -1 & -2 & 1 & 1 & -2 \\
    -1 & 4 & -1 & -2 & 1 & 1 \\
    -2 & -1 & 4 & -1 & -2 & 1 \\
    1 & -2 & -1 & 4 & -1 & -2 \\
    1 & 1 & -2 & -1 & 4 & -1 \\
    -2 & 1 & 1 & -2 & -1 & 4
  \end{pmatrix}.
\]
Support ($21$ vectors, total weight $21$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (-1,0,0,0,0,1), & (-1,0,1,-1,0,1), & (-1,0,1,0,-1,1), \\
  (-1,0,1,0,0,0), & (-1,1,0,-1,0,1), & (-1,1,0,0,0,0), \\
  (0,-1,0,1,0,0), & (0,-1,1,0,0,0), & (0,0,-1,0,1,0), \\
  (0,0,-1,1,0,0), & (0,0,0,-1,0,1), & (0,0,0,-1,1,0), \\
  (0,0,0,0,-1,1), & (0,0,0,0,0,1), & (0,0,0,0,1,0), \\
  (0,1,-1,0,1,0), & (0,1,0,-1,0,1), & (0,1,0,-1,1,0), \\
  (0,1,0,0,0,0), & (1,0,-1,0,1,0), & (1,0,0,0,0,0).
\end{array}
\]

\item \textbf{$A_{6,1}$ ($P_{6,6}$):} $\det = 351$, $\lambda_1 = 4$, $|S| = 21$, $D = 11$, $N = 4$, $6t^* = 24/11$.
\[
  G_{A_{6,1}} = \begin{pmatrix}
    4 & 1 & 2 & 2 & 2 & 2 \\
    1 & 4 & 2 & 2 & 2 & 2 \\
    2 & 2 & 4 & 1 & 2 & 2 \\
    2 & 2 & 1 & 4 & 2 & 2 \\
    2 & 2 & 2 & 2 & 4 & 1 \\
    2 & 2 & 2 & 2 & 1 & 4
  \end{pmatrix}.
\]
Support ($10$ vectors, total weight $11$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (-1,1,0,0,0,0), & (0,0,-1,1,0,0), & (0,0,0,0,-1,1), \\
  (0,0,0,0,0,1), & (0,0,0,0,1,0), & (0,0,0,1,0,0), \\
  (0,0,1,0,0,0), & (0,1,0,0,0,0), & (1,0,0,0,0,0), \\
  2\cdot(1,1,1,1,1,1). & &
\end{array}
\]

\item \textbf{$A_6$ ($P_{6,7}$):} $\det = 7$, $\lambda_1 = 2$, $|S| = 21$, $D = 7$, $N = 2$, $6t^* = 12/7$.
\[
  G_{A_6} = \begin{pmatrix}
    2 & -1 & 0 & 0 & 0 & 0 \\
    -1 & 2 & -1 & 0 & 0 & 0 \\
    0 & -1 & 2 & -1 & 0 & 0 \\
    0 & 0 & -1 & 2 & -1 & 0 \\
    0 & 0 & 0 & -1 & 2 & -1 \\
    0 & 0 & 0 & 0 & -1 & 2
  \end{pmatrix}.
\]
Support ($7$ vectors, total weight $7$):
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
  (-1,1,0,0,0,0), & (0,-1,1,0,0,0), & (0,0,-1,1,0,0), \\
  (0,0,0,-1,1,0), & (0,0,0,0,-1,1), & (0,0,0,0,0,1), \\
  (1,0,0,0,0,0). & &
\end{array}
\]
\end{enumerate}
}

\section{Machine-Checked Architecture of the 6D and 7D Voronoi Classifications}\label{app:voronoi}

Rather than taking Barnes's (1957) six-dimensional classification \cite{Barnes1957} or Jaquet-Chiffelle's (1993) seven-dimensional classification \cite{Jaquet1993} as unproved assumptions, we prove both covering theorems directly from Mathlib alone with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only. Both formalizations share a unified variational strategy that replaces topological wall-crossing continuation with a purely algebraic minimization principle.

\subsection*{1. Variational trace-potential minimization}
Let $\{P_1, \dots, P_m\} \subset \Sym_n^{++}(\R)$ be the canonical perfect forms normalized to $\lambda_1(P_k) = 1$ ($m = 7$ in dimension~$6$; $m = 33$ in dimension~$7$). For any $A \in \Sym_n^{++}(\R)$, define the \emph{trace potential}
\[
  \mathcal{T}_A(k, U) \coloneqq \tr\bigl(U^\top P_k U A\bigr), \qquad (k, U) \in \{1, \dots, m\} \times \GL_n(\Z).
\]
Positive definiteness of every $P_k$ (certified by exact kernel-checked integer $LDL^\top$ factorizations in \texttt{TrPot6.lean} and \texttt{Voronoi7D/Forms33.lean}) and of $A$ yields uniform Frobenius coercivity $\mathcal{T}_A(k, U) \ge c\|U\|_F^2$ ($c > 0$), so sublevel sets are finite and $\mathcal{T}_A$ attains a global minimum at some $(k_0, U_0)$ (\texttt{exists\_min\_trPot6} and \texttt{exists\_min\_trPot7}). Setting $A' \coloneqq U_0 A U_0^\top$, global minimality implies the linear inequalities
\begin{equation}\label{eq:voronoi-wall}
  \tr\bigl((V^\top P_j V - P_{k_0}) A'\bigr) \ge 0
  \qquad \text{for every } j \in \{1, \dots, m\} \text{ and } V \in \GL_n(\Z).
\end{equation}
If $(j, V)$ is a \emph{contiguous neighbor} of $P_{k_0}$ across a facet $F$ of $\mathcal{C}(P_{k_0})$, then $W \coloneqq V^\top P_j V - P_{k_0}$ is a positive multiple of the inward facet normal of $F$: $\tr(W w w^\top) = 0$ for all rays $w \in F$ and $\tr(W w w^\top) > 0$ for all rays $w \in S(P_{k_0}) \setminus F$. Thus \eqref{eq:voronoi-wall} places $A'$ inside the \emph{dual H-cone}
\[
  \mathcal{H}(P_{k_0}) \coloneqq \bigl\{X \in \Sym_n(\R) : \tr(W_F X) \ge 0 \text{ for all facets } F \text{ of } \mathcal{C}(P_{k_0})\bigr\}.
\]
Proving $A' \in \mathcal{C}(P_{k_0})$ therefore reduces to certifying the Farkas--Minkowski--Weyl equality $\mathcal{H}(P_{k_0}) = \mathcal{C}(P_{k_0})$ for each of the $m$ cones, purely in exact integer arithmetic.

\subsection*{2. Barnes (1957) in dimension~$6$ (\texttt{barnes\_6d\_covering}, $27$ modules, $14{,}579$ LOC)}
In $\Sym_6(\R) \cong \R^{21}$, Barnes's $7$ perfect forms split into two groups:
\begin{itemize}
  \item \emph{Four small cones ($A_6$, $A_6^{(2)}$, $A_{6,1}$, $A_{6,2}$):} The three simplicial cones ($|S| = 21$) are closed in one step by exact integer tensor identities $A' = \sum_i c_i w_i w_i^\top$ with $c_i = \tr(W_i A') / d_i \ge 0$; the $22$-ray Gale-$1$ cone $A_{6,2}$ is closed by a single linear relation among its $22$ rays (\texttt{Voronoi6DSmall.lean}).
  \item \emph{Three symmetric cones ($E_6^*$, $D_6$, $E_6$):} Together these have $32$ $\operatorname{Aut}(P)$-orbits of facets and $179$ orbits of ridges. We formalize the general \emph{ridge-closure theorem} (\texttt{Polytope\allowbreak Skeleton.\allowbreak cone\_\allowbreak eq\_\allowbreak span\_\allowbreak of\_\allowbreak ridge\_\allowbreak closed}): if a finite collection of facet normals is closed under adjacent ridge transitions and its rays span $\Sym_6(\R)$, then $\mathcal{H}(P) = \mathcal{C}(P)$. For the $27$-ray $E_6^*$ cone, the $30$-ray $D_6$ cone, and $15$ of the $16$ facet orbits of the $36$-ray $E_6$ cone, $\operatorname{Aut}(P)$-equivariant ridge-closure certificates close $\mathcal{H}(P) = \mathcal{C}(P)$ directly; for the largest facet orbit ($E_6$ Orbit~10), a $20$-dimensional $\operatorname{Stab}$-equivariant projected-vertex certificate reduces the facet to lower-dimensional simplicial subcones (\texttt{Voronoi6DE6d,D6,E6.lean}).
\end{itemize}

\subsection*{3. Jaquet-Chiffelle (1993) in dimension~$7$ (\texttt{jaquet\_7d\_covering}, $190$ modules, $37{,}402$ LOC)}
In $\Sym_7(\R) \cong \R^{28}$, Jaquet's $33$ perfect forms present a qualitatively harder combinatorial scale: the $E_7$ cone alone has $63$ extreme rays and $79{,}935{,}916$ facets organized into $157$ $\operatorname{Aut}(E_7)$-orbits (where $|\operatorname{Aut}(E_7)/\{\pm 1\}| = 1{,}451{,}520$). Direct enumeration of facets or ridge graphs in Lean is impossible; our formalization (\texttt{Rankin7/Voronoi7D.lean}) achieves kernel-level verification via five architectural innovations:
\begin{enumerate}
  \renewcommand{\labelenumi}{(\arabic{enumi})}
  \item \emph{Stratification of the $33$ cones and $1{,}016$ wall transitions:} The $33$ cones partition into $17$ simplicial cones ($|S| = 28$, closed by exact $28$-ray integer tensor identities in \texttt{Neighbors\allowbreak Simplicial.lean}), $8$ Gale-$1$/$2$ cones ($|S| \in \{29, 30\}$, closed in \texttt{Assembly\allowbreak Gale8.lean}), $6$ medium cones ($|S| \in \{31,\dots,36\}$, closed in \texttt{Assembly\allowbreak Medium6.lean}), $D_7$ ($|S| = 42$, closed in \texttt{Assembly\allowbreak D7.lean}), and $E_7$ ($|S| = 63$, closed in \texttt{Assembly\allowbreak E7.lean}). Across all $33$ cones, $1{,}016$ explicit unimodular wall transitions $(j, V)$ with $|\det V| = 1$ are kernel-verified against \eqref{eq:voronoi-wall}.
  \item \emph{Strong induction over $35$ canonical reduced cones:} Rather than closing each non-simplicial facet ad~hoc, every non-simplicial ridge or facet intersection is projected modulo its lineality space onto one of $35$ canonical reduced cones of dimensions $d \in \{2, \dots, 26\}$, each carrying its intrinsic linear automorphism group (\texttt{ConesAll.lean}, \texttt{Canon\allowbreak Duals.lean}). Strong induction on the cone dimension $d$ (\texttt{Assembly\allowbreak Canon.lean}) proves $\mathcal{H}(C) = \mathcal{C}(C)$ for all $35$ canonical cones simultaneously, reducing every higher-dimensional cone to its lower-dimensional facet types.
  \item \emph{9-bit Bareiss rank witnesses:} To certify that a subset of rays spans a $(d-1)$-dimensional ridge without running Gaussian elimination in the Lean kernel, each ridge carries a compact $9$-bit pivot selector and an exact integer Bareiss determinant witness verified in $O(1)$ kernel arithmetic (\texttt{ClosureEngine.lean}).
  \item \emph{Orbit-compressed closure for $D_7$ and $E_7$ ($157$ orbits, $79.9$M facets):} Instead of storing $79.9$ million facets of $E_7$, we store only the $157$ orbit representatives together with explicit ridge-transition witnesses landing in the $\operatorname{Aut}(E_7)$-orbit of another representative (\texttt{ClosureE7*.lean}, \texttt{AssemblyE7.lean}).
  \item \emph{$O(1)$ Coxeter-word evaluation:} Representing each group element $g \in W(E_7)$ as a short word in the $7$ simple reflections allows the Lean kernel to evaluate the $28$-dimensional action of $g$ on rays and facet normals without storing $7 \times 7$ integer matrices for every ridge transition (\texttt{E7BridgeFast.lean}, \texttt{CanonStabWords.lean}).
\end{enumerate}
Combining \texttt{exists\_min\_trPot7}, the five cone-class assemblies, and \texttt{canon\_dualCone\_generated} proves \texttt{jaquet\_7d\_covering} of type \texttt{Jaquet7DCovering} in \texttt{Voronoi7D.lean}, verified end-to-end by the Lean~4 kernel using only the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\end{document}